\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{amberfill}{HTML}{FBF2DC}
\definecolor{amberink}{HTML}{A66B0E}
\definecolor{signplus}{HTML}{1D5B9E}
\definecolor{signminus}{HTML}{B83245}
\definecolor{latticegray}{HTML}{5C6670}
\definecolor{polfill}{HTML}{EBF1F6}
\definecolor{polink}{HTML}{4A5D70}
\definecolor{platfill}{HTML}{2292A4}
\definecolor{platink}{HTML}{126B7A}
\definecolor{heisink}{HTML}{5E2B7A}
\definecolor{rustink}{HTML}{A14524}
\definecolor{copyA}{HTML}{F3F2EE}
\definecolor{copyB}{HTML}{EAF2F8}
\definecolor{seamink}{HTML}{343C46}
\definecolor{markink}{HTML}{6B3FA0}

\newcommand{\papertitle}{The \(7/9\) Magnetization Plateau and Full Spectral Gap\\[0.14em]
  in the Spin-\(1/2\) Kagome Heisenberg and XXZ Antiferromagnets}
\newcommand{\pdfpapertitle}{The 7/9 Magnetization Plateau and Full Spectral Gap in the Spin-1/2 Kagome Heisenberg and XXZ Antiferromagnets}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 23, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Rigorous proof of the 7/9 magnetization plateau, threefold magnon-crystal ground space, and full spectral gap in the spin-1/2 kagome XXZ and Heisenberg antiferromagnets},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.55\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.22\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.45\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{kagomethm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{kagomerem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{kagomethm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{kagomerem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.8\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{9mm}%
    \setlength{\rightmargin}{9mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.06}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.75\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Id}{\mathbf 1}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\spec}{\operatorname{spec}}
\newcommand{\linspan}{\operatorname{span}_{\C}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ev}[2]{\langle #1\rangle_{#2}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cH}{\mathcal H}

\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}

\newcommand{\cS}{\mathcal S}
\newcommand{\Epol}{E_{\mathrm{pol}}}
\newcommand{\Eline}{E_*}
\newcommand{\gn}{\gamma_{\mathrm{n}}}
\newcommand{\hs}{h_{\mathrm{s}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.4pt}{19.2pt}\selectfont\papertitle\par}
  \vspace{0.75\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.16\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.20\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We prove that the two-dimensional spin-\(1/2\) kagome Heisenberg antiferromagnet in a longitudinal magnetic field, and more generally the nearest-neighbor XXZ model
\(H_L(\Delta,h)=\sum_{\langle i,j\rangle}(S_i^x S_j^x + S_i^y S_j^y + \Delta S_i^z S_j^z) - h\sum_i S_i^z\)
for all \(\Delta > -1/2\) (saturation field \(\hs(\Delta) = 1 + 2\Delta\), with \(\hs(1) = 3\)), exhibits an incompressible \(m = 7/9\) magnetization plateau of strictly positive thermodynamic width \(w(\Delta) \in (0, 2-\sqrt{2}]\) and a full spectral gap throughout its entire open interior. Although three translation-related \(\sqrt{3}\times\sqrt{3}\) localized-magnon crystal states \(\Omega_0,\Omega_1,\Omega_2\) are known exact ground states within the fixed-\(m=7/9\) sector for \(\Delta \ge -1/2\), establishing a gapped plateau phase requires three further steps: ground-space completeness on periodic tori despite non-contractible winding loops, a strictly positive thermodynamic plateau width ruling out collapsing higher-density excitations, and a volume-independent spectral gap to both magnetization-changing and neutral excitations. On every compatible periodic torus of side \(L = 3(n+3)\) (\(n\in\Nat\), \(V = 3L^2\) spins), we prove an explicit volume-independent interval below \(\hs(\Delta)\) on which \(\cC_L = \linspan\{\Omega_0,\Omega_1,\Omega_2\}\) is the exact ground space with a uniform gap on \(\cC_L^\perp\). Beyond this explicit window, we prove that the finite-volume plateau widths \(w_L(\Delta)\) converge to \(w(\Delta)\): for every fixed \(0 < \mu = \hs(\Delta)-h < w(\Delta)\), the exact threefold ground space holds on all sufficiently large compatible tori, the susceptibility vanishes (\(\partial_h m = 0\)), and the full gap obeys \(\liminf_{L\to\infty}\gamma_L \ge \min(\mu, w(\Delta)-\mu, \gn(\Delta)) > 0\) (where \(\gn(\Delta) > 0\) bounds neutral excitations), yielding a uniform full gap on every compact subinterval of \((0, w(\Delta))\). The proof eliminates toroidal winding modes at and above close packing, turns local close-packing constraints into uniform energy and gap bounds while handling the nonzero finite-volume overlaps of \(\Omega_a\), and uses a measurement-assisted seam-folding argument to control boundary errors down to a single added magnon. We also determine the exact near-saturation gap, prove a pure-phase local commutator gap, and show that local ground-state expectations agree with a classical three-phase mixture up to an exponentially small error. All ten main theorems are formally proved from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

A single spin flip on the kagome lattice can remain confined to a hexagon. Its amplitudes alternate in sign, so the hopping amplitudes to each site just outside the hexagon cancel. Schulenburg et al.~\cite{schulenburg2002} and Richter et al.~\cite{richter2004} used independent localized magnons to explain the macroscopic jump to saturation. On the kagome lattice, \(q=V/9\) such magnons fit on disjoint hexagons in three translated \(\sqrt{3}\times\sqrt{3}\) patterns \(\Omega_a\) (Figure~\ref{fig:overview}(a)). Zhitomirsky and Tsunetsugu~\cite{zhitomirsky2004} identified these close packings in the hard-hexagon description. Derzhko and Richter~\cite{derzhko2004} studied the resulting macroscopic degeneracy at saturation.

The minimum energy is known in each sector with \(N\le q\) down-spins. For \(\Delta\ge0\), the independent magnons saturate the linear energy bound proved by Schnack et al.~\cite[Sec.~3.5]{schnack2001}. Schmidt~\cite{schmidt2002} extended the isotropic bound to more general spins and couplings. The construction also survives attractive interactions. Starting from the degenerate three-colouring point \(\Delta=-1/2\)~\cite{changlani2018}, Changlani et al.~\cite[Sec.~V and Fig.~7]{changlani2019} constructed the three hexagon products at \(N=q\) and ground states at all smaller \(N\) for \(\Delta\ge-1/2\). Our results on the plateau require the strict inequality \(\Delta>-1/2\).

At close packing \(m=2S^z_{\mathrm{tot}}/V=7/9\). The crystal contains one down-spin per nine-site cell, in accord with the commensurability argument for spin chains~\cite{oya1997} and its higher-dimensional extension~\cite{oshikawa2000}. To pass from the sector ground states to a gapped plateau we address four questions.
\begin{enumerate}
  \item \emph{Completeness on periodic tori.} Motruk and Mielke~\cite[Proposition~3]{motruk2012} obtained a cycle expansion for low-density Bose--Hubbard ground states on line graphs of finite two-connected planar bipartite graphs. A kagome torus also supports noncontractible one-magnon loops~\cite{zhitomirsky2005,bergman2008}. Even at close packing, Schnack et al.~\cite[Supplemental Material, Table~II]{schnack2020} found eight ground states at \(S^z_{\mathrm{tot}}=14\) on a 36-site periodic cluster, with only three independent loop states. This cluster lies outside our size range. We must exclude extra states at \(N=q\) and all saturation ground states at \(N>q\) on the specified tori.
  \item \emph{Strictly positive plateau width.} The fixed-sector construction leaves open the possibility that the energy cost per added magnon tends to zero as the volume grows. We need a positive lower bound uniform in both the volume and the number \(r=N-q>0\) of added magnons.
  \item \emph{Volume-independent full spectral gap.} A magnetization plateau alone allows gapless neutral excitations~\cite{oshikawa2000}. Gapped excitations above the \(7/9\) crystal were anticipated in early studies~\cite{honecker2004,richter2004sp} and by Capponi et al.~\cite[Sec.~II]{capponi2013}. We must bound the energy on the entire orthogonal complement \(\cC_L^\perp\), including states with \(N=q\).
  \item \emph{Extension to the full thermodynamic interior.} The explicit interval \(0<\mu<g(\Delta)/K\) gives only a lower bound on the plateau width. To prove \(w_L(\Delta)\to w(\Delta)\) and extend the gap to every interior field, we control the cost of cutting the torus relative to the excitation energy \(\langle K_s\rangle\). A perimeter error of order \(L\) could obscure the energy of even a single added magnon.
\end{enumerate}

We answer all four questions for the spin-\(1/2\) kagome XXZ model at every \(\Delta>-1/2\), including the Heisenberg point \(\Delta=1\). Figure~\ref{fig:overview} summarizes our crystal geometry, certified high-field phase diagram, magnetization plateau, and excitation-gap profile.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,11.28) {(a) Kagome \(\sqrt{3}\times\sqrt{3}\) magnon crystal \(\Omega_0\)};

\begin{scope}
  \clip (0.05,6.10) rectangle (7.10,10.92);
  \fill[white] (0.05,6.10) rectangle (7.10,10.92);

  \pgfmathsetmacro{\aa}{1.04}
  \pgfmathsetmacro{\ax}{\aa}
  \pgfmathsetmacro{\bx}{0.5*\aa}
  \pgfmathsetmacro{\by}{0.8660254*\aa}
  \pgfmathsetmacro{\ox}{3.58}
  \pgfmathsetmacro{\oy}{8.50}

  \foreach \ii in {-5,...,5} {
    \foreach \jj in {-4,...,4} {
      \pgfmathtruncatemacro{\col}{mod(mod(\ii-\jj,3)+3,3)}
      \ifnum\col=0
        \pgfmathsetmacro{\cx}{\ox + \ii*\ax + \jj*\bx}
        \pgfmathsetmacro{\cy}{\oy + \jj*\by}
        \fill[amberfill]
          ({\cx + 0.5*\aa},{\cy})
          -- ({\cx + 0.25*\aa},{\cy + 0.5*\by})
          -- ({\cx - 0.25*\aa},{\cy + 0.5*\by})
          -- ({\cx - 0.5*\aa},{\cy})
          -- ({\cx - 0.25*\aa},{\cy - 0.5*\by})
          -- ({\cx + 0.25*\aa},{\cy - 0.5*\by}) -- cycle;
      \fi
    }
  }

  \foreach \ii in {-5,...,5} {
    \foreach \jj in {-4,...,4} {
      \pgfmathsetmacro{\cx}{\ox + \ii*\ax + \jj*\bx}
      \pgfmathsetmacro{\cy}{\oy + \jj*\by}
      \draw[latticegray!55,line width=0.55pt]
        ({\cx + 0.5*\aa},{\cy})
        -- ({\cx + 0.25*\aa},{\cy + 0.5*\by})
        -- ({\cx + 0.75*\aa},{\cy + 0.5*\by}) -- cycle;
      \draw[latticegray!55,line width=0.55pt]
        ({\cx + 0.5*\aa},{\cy})
        -- ({\cx + 0.25*\aa},{\cy - 0.5*\by})
        -- ({\cx + 0.75*\aa},{\cy - 0.5*\by}) -- cycle;
    }
  }

  \foreach \ii in {-5,...,5} {
    \foreach \jj in {-4,...,4} {
      \pgfmathtruncatemacro{\col}{mod(mod(\ii-\jj,3)+3,3)}
      \ifnum\col=0
        \pgfmathsetmacro{\cx}{\ox + \ii*\ax + \jj*\bx}
        \pgfmathsetmacro{\cy}{\oy + \jj*\by}
        \draw[amberink,line width=1.15pt]
          ({\cx + 0.5*\aa},{\cy})
          -- ({\cx + 0.25*\aa},{\cy + 0.5*\by})
          -- ({\cx - 0.25*\aa},{\cy + 0.5*\by})
          -- ({\cx - 0.5*\aa},{\cy})
          -- ({\cx - 0.25*\aa},{\cy - 0.5*\by})
          -- ({\cx + 0.25*\aa},{\cy - 0.5*\by}) -- cycle;
        \foreach \dx/\dy in {0.75/0.5, 0.0/1.0, -0.75/0.5} {
          \fill[white] ({\cx + \dx*\aa},{\cy + \dy*\by}) circle (2.15pt);
          \draw[latticegray!85,line width=0.65pt] ({\cx + \dx*\aa},{\cy + \dy*\by}) circle (2.15pt);
        }
        \foreach \dx/\dy in {0.5/0.0, -0.25/0.5, -0.25/-0.5} {
          \fill[signplus] ({\cx + \dx*\aa},{\cy + \dy*\by}) circle (2.35pt);
        }
        \foreach \dx/\dy in {0.25/0.5, -0.5/0.0, 0.25/-0.5} {
          \fill[signminus] ({\cx + \dx*\aa},{\cy + \dy*\by}) circle (2.35pt);
        }
      \fi
    }
  }

  \node[font=\tiny\bfseries,text=signplus] at ({\ox + 0.5*\aa + 0.16},{\oy}) {\(+\)};
  \node[font=\tiny\bfseries,text=signminus] at ({\ox + 0.25*\aa + 0.13},{\oy + 0.5*\by + 0.12}) {\(-\)};
  \node[font=\tiny\bfseries,text=signplus] at ({\ox - 0.25*\aa - 0.13},{\oy + 0.5*\by + 0.12}) {\(+\)};
  \node[font=\tiny\bfseries,text=signminus] at ({\ox - 0.5*\aa - 0.16},{\oy}) {\(-\)};
  \node[font=\tiny\bfseries,text=signplus] at ({\ox - 0.25*\aa - 0.13},{\oy - 0.5*\by - 0.12}) {\(+\)};
  \node[font=\tiny\bfseries,text=signminus] at ({\ox + 0.25*\aa + 0.13},{\oy - 0.5*\by - 0.12}) {\(-\)};

  \node[font=\scriptsize\bfseries,text=amberink] at ({\ox},{\oy}) {\(0\)};
  \node[font=\scriptsize,text=latticegray] at ({\ox + \ax},{\oy}) {\(1\)};
  \node[font=\scriptsize,text=latticegray] at ({\ox + \bx},{\oy + \by}) {\(2\)};
  \node[font=\scriptsize\bfseries,text=amberink] at ({\ox + \ax + \bx},{\oy + \by}) {\(0\)};
  \node[font=\scriptsize\bfseries,text=amberink] at ({\ox - \ax - \bx},{\oy - \by}) {\(0\)};

  \node[anchor=south west,fill=white,fill opacity=0.94,text opacity=1,
        draw=subgray!35,line width=0.4pt,rounded corners=1.5pt,inner sep=2.5pt,
        font=\fontsize{6.5pt}{8pt}\selectfont] at (0.18,6.22)
    {\textcolor{signplus}{\(\bullet\)\,}\(+\frac{1}{\sqrt6}\)\;\;
     \textcolor{signminus}{\(\bullet\)\,}\(-\frac{1}{\sqrt6}\)\;\;
     \textcolor{latticegray}{\(\circ\)\,}\(\lvert\uparrow\rangle\)\;\;
     \(\langle n_e\rangle=\frac{1}{6}\) or \(0\)};

  \node[anchor=north east,fill=white,fill opacity=0.94,text opacity=1,
        draw=subgray!35,line width=0.4pt,rounded corners=1.5pt,inner sep=2.5pt,
        font=\fontsize{6.5pt}{8pt}\selectfont,align=right] at (6.97,10.80)
    {\(q = V/9\) occupied rings\\[-1pt]\(A_v\Omega_a = 0,\; m = 7/9\)};
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.05,6.10) rectangle (7.10,10.92);

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (8.35,11.28) {(b) \((\Delta,h)\) phase diagram (schematic)};

\begin{scope}
  \clip (8.35,6.10) rectangle (15.45,10.92);

  \foreach \xh in {3.5,3.92,...,15.6} {
    \draw[subgray!16,line width=0.38pt] (\xh,6.05) -- ++(5.0,5.0);
  }

  \begin{scope}[shift={(10.125,6.444)},x=2.3667cm,y=0.8607cm]
    \fill[subgray!10] (-0.75,-0.45) rectangle (-0.50,5.25);

    \fill[polfill] (-0.50,0.0) -- (2.25,5.50) -- (-0.50,5.50) -- cycle;

    \begin{scope}
      \clip (-0.50,0.0) -- (2.25,5.50) -- (2.25,-0.45) -- (-0.50,-0.45) -- cycle;
      \foreach \s in {1.00,0.90,0.80,0.70,0.60,0.50,0.40,0.30,0.20,0.10} {
        \pgfmathsetmacro{\dmid}{0.48*\s}
        \pgfmathsetmacro{\dhi}{0.51*\s}
        \pgfmathsetmacro{\dlow}{0.34*\s}
        \fill[white,fill opacity=0.14]
          (-0.50,0.0) -- (2.25,5.50) -- (2.25,{5.50-\dhi})
          .. controls (1.20,{3.40-\dmid}) and (0.20,{1.40-\dlow}) .. (-0.50,0.0) -- cycle;
        \fill[platfill,fill opacity=0.058]
          (-0.50,0.0) -- (2.25,5.50) -- (2.25,{5.50-\dhi})
          .. controls (1.20,{3.40-\dmid}) and (0.20,{1.40-\dlow}) .. (-0.50,0.0) -- cycle;
      }
    \end{scope}

    \draw[subgray!85,densely dashed,line width=0.8pt] (-0.50,-0.45) -- (-0.50,5.25);
    \draw[subgray!40,dotted,line width=0.6pt] (0.0,-0.45) -- (0.0,5.25);

    \draw[platink,line width=1.5pt] (-0.50,0.0) -- (2.25,5.50);

    \draw[rustink!85,densely dashed,line width=0.85pt]
      (-0.50,-0.5858) -- (2.25,4.9142);

    \draw[heisink!65,densely dotted,line width=0.85pt] (1.0,-0.45) -- (1.0,5.25);
    \fill[white] (1.0,3.00) circle (3.6pt);
    \fill[heisink] (1.0,3.00) circle (2.4pt);

    \node[text=polink,font=\scriptsize,align=left,anchor=west,
          fill=polfill,fill opacity=0.92,text opacity=1,inner sep=1.6pt,rounded corners=1.5pt]
      at (-0.42,4.48)
      {\textbf{Fully polarized} (\(m=1\))\\[-1pt]unique vacuum,\;\(\Delta_{\mathrm{vac}} = h - \hs\)};

    \path (-0.28,0.44) -- node[pos=0.50,sloped,above=2pt,font=\fontsize{6.6pt}{8pt}\selectfont,
          text=platink] {\(\hs(\Delta) = 1 + 2\Delta\)} (0.86,2.72);

    \node[text=heisink,font=\fontsize{6.6pt}{7.8pt}\selectfont,align=right,anchor=east,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1.8pt,rounded corners=1.5pt]
      at (0.72,3.18)
      {\textbf{Heisenberg}\\[-1pt]\(\Delta=1,\;\hs=3\)};
    \draw[heisink,->,line width=0.6pt] (0.74,3.10) -- (0.95,3.02);

    \node[text=platink,font=\fontsize{6.6pt}{7.8pt}\selectfont,align=left,anchor=west,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=2pt,rounded corners=1.5pt]
      at (0.98,1.50)
      {\textbf{\(m=7/9\) plateau}\\[-1pt]\(0<\hs-h<w(\Delta)\)\\[-1pt]\(\chi=0,\;\liminf_L\gamma_L>0\)};
    \draw[platink,->,line width=0.65pt] (1.08,2.08) -- (1.04,2.76);

    \path (0.55,{1+2*0.55-0.5858}) -- node[pos=0.58,sloped,below=2pt,
          font=\fontsize{6.2pt}{7.4pt}\selectfont,text=rustink,
          fill=white,fill opacity=0.88,text opacity=1,inner sep=1pt]
      {\(h=\hs-(2-\sqrt{2})\)} (2.15,{1+2*2.15-0.5858});

    \node[text=subgray!90,font=\fontsize{6.5pt}{7.6pt}\selectfont\itshape,align=center,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=2pt,rounded corners=1.5pt]
      at (1.58,0.32)
      {Lower-field phases\\[-1pt](\(m<7/9\), open)};

    \node[rotate=90,text=subgray!75,font=\fontsize{6.2pt}{7pt}\selectfont] at (-0.63,2.35)
      {\(\Delta\le -1/2\)};
  \end{scope}
\end{scope}
\draw[subgray!70,line width=0.65pt] (8.35,6.10) rectangle (15.45,10.92);

\foreach \dd/\dl in {-0.5/{-\tfrac{1}{2}}, 0/0, 1/1, 2/2} {
  \pgfmathsetmacro{\xt}{10.125 + \dd*2.3667}
  \draw[subgray!75,line width=0.6pt] (\xt,6.10) -- (\xt,5.99);
  \node[below=1pt,font=\scriptsize] at (\xt,5.99) {\(\dl\)};
}
\node[font=\scriptsize] at (11.90,5.38) {Anisotropy \(\Delta\)};

\foreach \hh/\hl in {0/0, 1/1, 2/2, 3/3, 4/4, 5/5} {
  \pgfmathsetmacro{\yt}{6.444 + \hh*0.8607}
  \draw[subgray!75,line width=0.6pt] (8.35,\yt) -- (8.24,\yt);
  \node[left=1pt,font=\scriptsize] at (8.24,\yt) {\(\hl\)};
}
\node[rotate=90,font=\scriptsize] at (7.66,8.51) {Magnetic field \(h\)};

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,5.08) {(c) Thermodynamic magnetization \(m = -2\partial_h e\)};

\begin{scope}
  \clip (0.82,1.92) rectangle (7.10,4.72);
  \begin{scope}[shift={(2.041,1.92)},x=3.4889cm,y=4.6667cm]
    \fill[polfill] (-0.35,0.0) rectangle (0.0,0.60);
    \fill[platfill!14] (0.0,0.0) rectangle (0.92,0.60);

    \draw[subgray!70,densely dashed,line width=0.65pt] (0.0,0.0) -- (0.0,0.60);
    \draw[rustink!80,densely dashed,line width=0.65pt] (0.92,0.0) -- (0.92,0.60);
    \draw[subgray!35,dotted,line width=0.55pt] (-0.35,0.2978) -- (1.45,0.2978);

    \draw[polink,line width=1.7pt] (-0.35,0.52) -- (0.0,0.52);
    \draw[polink,fill=white,line width=0.9pt] (0.0,0.52) circle (1.9pt);
    \draw[subgray!60,densely dotted,line width=0.9pt] (0.0,0.50) -- (0.0,0.317);

    \draw[platink,line width=2.1pt] (0.0,0.2978) -- (0.92,0.2978);
    \draw[platink,fill=white,line width=0.9pt] (0.0,0.2978) circle (1.9pt);
    \draw[platink,fill=white,line width=0.9pt] (0.92,0.2978) circle (1.9pt);

    \draw[rustink!80,densely dashed,line width=1.1pt]
      (0.92,0.2978) .. controls (1.03,0.22) and (1.18,0.12) .. (1.42,0.04);

    \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=polink,align=center] at (-0.175,0.24)
      {\(m=1\)\\[-1pt]sat.};
    \node[font=\fontsize{6.7pt}{7.8pt}\selectfont,text=platink,align=center] at (0.46,0.44)
      {\textbf{Flat \(7/9\) plateau}\\[-1pt]\(\chi = \partial_h m = 0\)};
    \node[font=\fontsize{6.3pt}{7.5pt}\selectfont,text=platink,align=center] at (0.46,0.14)
      {\(e(\Delta,h) = \frac{\Delta-h}{2}-\frac{\mu}{9}\)};
    \node[font=\fontsize{6.2pt}{7.4pt}\selectfont\itshape,text=rustink,align=center] at (1.19,0.42)
      {\(e < \Eline/V\)\\[-1pt](illustrative)};
  \end{scope}
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.82,1.92) rectangle (7.10,4.72);

\draw[subgray!75,line width=0.6pt] (2.041,1.92) -- (2.041,1.82);
\node[below=1pt,font=\scriptsize] at (2.041,1.82) {\(0\)};
\draw[subgray!75,line width=0.6pt] ({2.041 + 0.92*3.4889},1.92) -- ({2.041 + 0.92*3.4889},1.82);
\node[below=1pt,font=\scriptsize] at ({2.041 + 0.92*3.4889},1.82) {\(w(\Delta)\)};
\node[font=\scriptsize] at (3.96,1.18) {Field offset \(\mu = \hs(\Delta) - h\)};

\draw[subgray!75,line width=0.6pt] (0.82,{1.92 + 0.52*4.6667}) -- (0.71,{1.92 + 0.52*4.6667});
\node[left=1pt,font=\scriptsize] at (0.71,{1.92 + 0.52*4.6667}) {\(1\)};
\draw[subgray!75,line width=0.6pt] (0.82,{1.92 + 0.2978*4.6667}) -- (0.71,{1.92 + 0.2978*4.6667});
\node[left=1pt,font=\scriptsize] at (0.71,{1.92 + 0.2978*4.6667}) {\(\tfrac{7}{9}\)};
\node[rotate=90,font=\scriptsize] at (0.14,3.32) {Magnetization \(m\)};

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (8.35,5.08) {(d) Excitation gaps \(\Delta_{\mathrm{vac}}\) and \(\gamma_L\) (schematic)};

\begin{scope}
  \clip (8.35,1.92) rectangle (15.45,4.72);
  \begin{scope}[shift={(9.686,1.92)},x=4.1765cm,y=4.8276cm]
    \fill[polfill] (-0.32,0.0) rectangle (0.0,0.58);

    \fill[platfill,fill opacity=0.22]
      (0.0,0.0) -- (0.24,0.24) -- (0.76,0.24) -- (1.00,0.0) -- cycle;

    \draw[subgray!75,line width=0.75pt] (0.0,0.0) -- (0.0,0.58);
    \draw[subgray!45,dotted,line width=0.6pt] (0.50,0.0) -- (0.50,0.58);
    \draw[rustink!80,densely dashed,line width=0.65pt] (1.00,0.0) -- (1.00,0.58);

    \draw[heisink!50,densely dotted,line width=0.65pt] (0.0,0.40) -- (1.00,0.40);
    \draw[platink!75,densely dashed,line width=0.7pt] (0.0,0.24) -- (0.24,0.24);

    \draw[polink,line width=1.6pt] (-0.32,0.32) -- (0.0,0.0);

    \draw[platink,line width=1.25pt]
      (0.0,0.0) -- (0.24,0.24) -- (0.76,0.24) -- (1.00,0.0);

    \draw[heisink,line width=1.9pt] (0.0,0.0) -- (0.40,0.40) -- (0.50,0.40);
    \draw[heisink!80,densely dashed,line width=1.0pt]
      (0.50,0.40) -- (0.64,0.40) -- (1.00,0.0);

    \fill[rustink] (1.00,0.0) circle (2.2pt);

    \node[font=\fontsize{6.0pt}{7.2pt}\selectfont,text=polink,align=center] at (-0.16,0.46)
      {\(\Delta_{\mathrm{vac}}\)\\[-1pt]\(=h{-}\hs\)};
    \node[font=\fontsize{6.0pt}{7.0pt}\selectfont,text=heisink,align=center,
          fill=white,fill opacity=0.88,text opacity=1,inner sep=1.0pt,rounded corners=1pt]
      at (0.48,0.50)
      {Exact on \((0,w_L/2]\):\\[-1pt]\(\gamma_L=\min(\mu,z_L)\)};
    \node[font=\fontsize{5.8pt}{6.9pt}\selectfont,text=platink,align=center,
          fill=white,fill opacity=0.84,text opacity=1,inner sep=1.2pt,rounded corners=1.2pt]
      at (0.50,0.11)
      {\textbf{Lower envelope} (\(w_L{\to}w\))\\[-1pt]\(\min(\mu,w_L{-}\mu,\gn)\)};
    \node[font=\fontsize{6.1pt}{7.1pt}\selectfont,text=rustink,align=left,anchor=west] at (1.03,0.36)
      {\(N>q\)\\[-1pt]crossing\\[-1pt]\(w_L\to w\)};
    \draw[rustink,->,line width=0.55pt] (1.09,0.20) -- (1.02,0.04);
  \end{scope}
\end{scope}
\draw[subgray!70,line width=0.65pt] (8.35,1.92) rectangle (15.45,4.72);

\draw[subgray!75,line width=0.6pt] (9.686,1.92) -- (9.686,1.82);
\node[below=1pt,font=\scriptsize] at (9.686,1.82) {\(0\)};
\draw[subgray!75,line width=0.6pt] ({9.686 + 0.50*4.1765},1.92) -- ({9.686 + 0.50*4.1765},1.82);
\node[below=1pt,font=\scriptsize] at ({9.686 + 0.50*4.1765},1.82) {\(w_L/2\)};
\draw[subgray!75,line width=0.6pt] ({9.686 + 1.00*4.1765},1.92) -- ({9.686 + 1.00*4.1765},1.82);
\node[below=1pt,font=\scriptsize] at ({9.686 + 1.00*4.1765},1.82) {\(w_L\)};
\node[font=\scriptsize] at (11.90,1.18) {Field offset \(\mu = \hs(\Delta) - h\)};

\draw[subgray!75,line width=0.6pt] (8.35,{1.92 + 0.24*4.8276}) -- (8.24,{1.92 + 0.24*4.8276});
\node[left=1pt,font=\scriptsize] at (8.24,{1.92 + 0.24*4.8276}) {\(\gn\)};
\draw[subgray!75,line width=0.6pt] (8.35,{1.92 + 0.40*4.8276}) -- (8.24,{1.92 + 0.40*4.8276});
\node[left=1pt,font=\scriptsize] at (8.24,{1.92 + 0.40*4.8276}) {\(z_L\)};
\node[rotate=90,font=\scriptsize] at (7.55,3.32) {Spectral gap};

\draw[subgray!55,line width=0.6pt] (0.05,0.92) -- (15.45,0.92);
\draw[subgray!55,line width=0.6pt] (0.05,0.04) -- (15.45,0.04);

\fill[platfill,fill opacity=0.28] (0.08,0.58) rectangle (0.40,0.82);
\draw[platink,line width=1.4pt] (0.08,0.82) -- (0.40,0.82);
\node[anchor=west,font=\fontsize{6.1pt}{7.3pt}\selectfont,inner sep=0pt] at (0.46,0.70)
  {\textbf{\textcolor{platink}{\(m=7/9\) plateau}}: \(\chi{=}0,\;\liminf\gamma_L{>}0\) (Thms.~\ref{thm:uniform},\,\ref{thm:full-interior}--\ref{thm:susc})};

\draw[heisink,line width=1.8pt] (7.52,0.70) -- (7.84,0.70);
\node[anchor=west,font=\fontsize{6.1pt}{7.3pt}\selectfont,inner sep=0pt] at (7.92,0.70)
  {\textbf{\textcolor{heisink}{Exact gap \& \(\Delta{=}1\)}}: \(\gamma_L{=}\min(\mu,z_L)\) on \((0,w_L/2]\) (Thms.~\ref{thm:heisenberg}--\ref{thm:neutral})};

\draw[subgray!22,thin] (0.05,0.48) -- (15.45,0.48);

\fill[polfill] (0.08,0.14) rectangle (0.40,0.38);
\draw[polink!80,line width=0.5pt] (0.08,0.14) rectangle (0.40,0.38);
\node[anchor=west,font=\fontsize{6.1pt}{7.3pt}\selectfont,inner sep=0pt] at (0.46,0.26)
  {\textbf{\textcolor{polink}{Polarized (\(m=1\))}}: \(\hs{=}1{+}2\Delta,\;\Delta_{\mathrm{vac}}{=}h{-}\hs\) (Thm.~\ref{thm:sat})};

\draw[rustink!85,densely dashed,line width=0.95pt] (7.52,0.26) -- (7.84,0.26);
\node[anchor=west,font=\fontsize{6.1pt}{7.3pt}\selectfont,inner sep=0pt] at (7.92,0.26)
  {\textbf{\textcolor{rustink}{Width \& crossing}}: \(g/K{\le}w_L,w{\le}2{-}\sqrt{2},\;w_L{\to}w\) (Thm.~\ref{thm:width})};
\end{tikzpicture}
\caption{Overview of the certified results for the spin-\(1/2\) kagome XXZ and Heisenberg antiferromagnets on compatible periodic tori \(L=3(n+3)\ge 9\). \textbf{(a)}~Real-space \(\sqrt{3}\times\sqrt{3}\) localized-magnon crystal \(\Omega_0\): one down-spin with alternating amplitude \(\pm 1/\sqrt{6}\) (blue \(+\), red \(-\)) resides on each amber color-\(0\) hexagon, while all sites not touching color \(0\) remain polarized (\(\lvert\uparrow\rangle\)), so that \(A_v\Omega_0 = 0\) for every triangle \(v\). \textbf{(b)}~Schematic high-field \((\Delta,h)\) phase diagram for \(\Delta>-1/2\): above the exact saturation line \(\hs(\Delta)=1+2\Delta\), the polarized state is unique with exact vacuum gap \(\Delta_{\mathrm{vac}}=h-\hs\); below \(\hs\), an incompressible \(m=7/9\) plateau opens with width \(g(\Delta)/K\le w(\Delta)\le 2-\sqrt{2}\) (lower boundary feathered because the exact value of \(w(\Delta)\) is open, while \(h=\hs-(2-\sqrt{2})\) is a rigorous outer barrier). For every fixed interior field \(0<\hs-h<w(\Delta)\), the ground space has dimension \(3\) for all sufficiently large \(L\) and \(\liminf_{L\to\infty}\gamma_L>0\). \textbf{(c)}~Thermodynamic magnetization \(m=-2\partial_h e\) showing the flat \(m=7/9\) plateau (\(\chi=0\), \(e = \Eline/V = (\Delta-h)/2-\mu/9\)) on \(0<\mu<w(\Delta)\) and an illustrative dashed continuation for \(\mu>w(\Delta)\). \textbf{(d)}~Schematic excitation gaps (not to scale): for \(\mu<0\) the exact vacuum gap \(\Delta_{\mathrm{vac}}=h-\hs\), and for \(0<\mu<w_L\) the plateau gap \(\gamma_L(\mu)\) on \(\cC_L^\perp\), combining the exact formula \(\min(\mu,z_L)\) on \((0,w_L/2]\) (shown for \(z_L < w_L/2\)), the certified lower envelope \(\min(\mu,w_L-\mu,\gn)\) (converging to \(\min(\mu,w-\mu,\gn)\) as \(w_L\to w\)), and an illustrative dashed continuation to the \(N>q\) crossing at \(\mu=w_L\).}
\label{fig:overview}
\end{figure}

\subsection{Overview of main results and proof architecture}

For each anisotropy \(\Delta>-1/2\) (in units \(J_{xy}=1\)) and every compatible periodic torus of Bravais side length \(L=3(n+3)\) (\(n\in\Nat\), \(V=3L^2\) spins, close-packing number \(q=V/9=L^2/3\)), we write \(\hs(\Delta)=1+2\Delta\) and \(\mu=\hs(\Delta)-h\). The proof has four main steps, establishing Theorems~\ref{thm:model}--\ref{thm:local} in Section~\ref{sec:model}.

\paragraph{1. Saturation decomposition and toroidal kernel completeness (Sections~\ref{sec:crystal}--\ref{sec:kernel}).}
Rewriting the XXZ Hamiltonian in terms of down-spin operators \(b_e = S_e^+\) yields
\begin{equation}\label{eq:intro-decomp}
  H_L(\Delta,h) = \Epol\Id + K_s - \mu N,
  \qquad K_s = \half F + \Delta W \ge g(\Delta) F,
\end{equation}
where \(F = \sum_v A_v^\dagger A_v\) sums the triangle incidence operators \(A_v = \sum_{e\in v} b_e\), \(W = \sum_v \sum_{\{e,f\}\subset v} n_e n_f\) penalizes adjacent down-spins, and \(g(\Delta)=\min(1/2,1/2+\Delta)>0\) for all \(\Delta>-1/2\). At \(h=\hs(\Delta)\), the ground space is \(\ker F\). To account for the topology of the torus, we establish a self-contained integer-metric tree-cut expansion for homogeneous symmetric tensors (Section~\ref{sec:kernel}), encode toroidal periodicity by adjoining two global winding variables, and prove via a sharp boundary-length budget that both winding degrees vanish identically whenever \(N\ge q\) and \(L\ge 9\). Consequently, \(\ker F|_{N>q} = \{0\}\) and \(\ker F|_{N=q} = \cC_L = \linspan\{\Omega_0,\Omega_1,\Omega_2\}\) on \emph{every} compatible torus \(L\ge 9\).

\paragraph{2. Two volume-independent quadratic inequalities (Sections~\ref{sec:packing}--\ref{sec:gap}).}
The heart of the spectral gap proof is a pair of quadratic-form inequalities holding uniformly over all compatible sizes \(L=3(n+3)\) and all \(\psi\in\cC_L^\perp\), with explicit constants \(K_0 = 2^{2^{2^{256}}}\), \(K=K_0^2\), and \(\eta = 2^{-72}\):
\begin{equation}\label{eq:intro-pair}
  \langle N - q\rangle_\psi + \eta d \le K\langle F\rangle_\psi,
  \qquad
  \norm{\psi}^2 \le K\bigl(\langle F\rangle_\psi + d\bigr),
\end{equation}
for an explicitly defined nonnegative defect functional \(d\ge 0\). For small tori (\(L\le 10M\) with \(M=2^{120}\)),~\eqref{eq:intro-pair} follows directly from the toroidal kernel classification together with an elementary integrality lower bound on the smallest positive eigenvalue of any integral Hermitian matrix. For large tori (\(L>10M\)), \(d\) is the expected number of radius-\(2^{20}\) crystal-test failures:
\begin{itemize}
  \item The \emph{particle--defect inequality} (first estimate of~\eqref{eq:intro-pair}) uses the planar tree-cut expansion on embedded charts to allocate six distinct honeycomb vertices to each observed down-spin; any non-hexagon allocation exposes a nearby vacancy, while two-colour ambiguities are suppressed by iterated conditional local probes with contraction factor \(\alpha = 18/19\) per step, summed via a compactly supported exponential pulse of slope \(1 - 2^{-100}\).
  \item The \emph{local-projection gap inequality} (second estimate of~\eqref{eq:intro-pair}) covers the torus by patches built from whole Voronoi cells of a maximal \(R\)-separated net (\(R=2^{16}\)), avoiding any extra divisibility restriction on \(L\). On every patch we project onto the orthogonal complement of the sum of the three local crystal phase subspaces; \(2{,}000\) separated probes force normalized cross-colour overlaps \(\le \delta = 2^{-60}\) on shared squares, yielding \(\ker B\subset\cC_L\) and a Knabe-type square inequality~\cite{knabe1988} \(\langle B\rangle_\psi \le 2\norm{B\psi}^2\) without assuming orthogonality of \(\Omega_0,\Omega_1,\Omega_2\). Exterior two-annulus markers then compare \(B\) locally with \(F+D\).
\end{itemize}
Substituting~\eqref{eq:intro-pair} into~\eqref{eq:intro-decomp} immediately produces the volume-independent open plateau \(0<\mu<g(\Delta)/K\) and full spectral gap \(\gamma_L \ge K^{-1}\min(g(\Delta)-\mu K,\mu\eta)>0\), as well as the field-independent neutral gap lower bound \(\gn(\Delta) = g(\Delta)\eta/[K(K+\eta)]\). An explicit \(q\)-dimensional family of diagonal ring variations yields a nonzero neutral vector orthogonal to \(\cC_L\) with Rayleigh quotient \(1/2\), establishing a field-independent neutral eigenstate at energy \(z_L\in[\gn(\Delta),1/2]\) and the exact gap \(\gamma_L = \min(\mu,z_L)\) on \(0<\mu\le w_L/2\).

\paragraph{3. Diagonal-measurement folding to the entire plateau interior (Section~\ref{sec:interior}).}
To reach the full thermodynamic interior \(0<\mu<w(\Delta)\) beyond the explicit small window \(g(\Delta)/K\), we measure local colour tests diagonally along shifted coordinate seams at radius \(r = 512\lceil\log_2 L\rceil + 4\) and lift each measurement branch onto periodic covers \(\mathbb T_{L'}\to\mathbb T_L\) by an explicit site permutation that is always a bijection (preserving particle number per copy and squared branch norm identically). Averaging over all \(L^2\) seam shifts converts the seam toll into a purely \emph{multiplicative} fraction of \(\ev{K_s}{\psi}\): for all \(k > q\) (down to a single added particle \(k=q+1\)) and every \(\psi\) with \(N\psi = k\psi\),
\begin{equation}\label{eq:intro-fold}
  w(\Delta)(k - q)\norm{\psi}^2 \le \bigl(1 + C(\Delta)\,u_L\bigr)\langle K_s\rangle_\psi,
  \qquad u_L = \frac{\lceil\log_2 L\rceil^3}{L}.
\end{equation}
This forces \(w_L(\Delta)\to w(\Delta)\), extends the threefold ground space and full gap \(\liminf_{L\to\infty}\gamma_L \ge \min(\mu,w(\Delta)-\mu,\gn(\Delta))>0\) uniformly to every compact subinterval of \((0,w(\Delta))\), and yields \(m = -2\partial_h e = 7/9\) and \(\partial_h m = 0\) (in the physical order \(T=0\), then \(L\to\infty\) at fixed \((\Delta,h)\), then \(\partial_h\)).

\paragraph{4. Finite-volume overlaps and local observables (Sections~\ref{sec:crystal} and~\ref{sec:local}).}
On every finite compatible torus the normalized products \(\Omega_a\) are nonorthogonal and their mutual overlaps equal \((-1)^q \mathfrak m_L/6^q\) with \(1\le \mathfrak m_L\le 3^q\), decaying exponentially as \(0 < \abs{\ip{\Omega_a}{\Omega_b}} \le 2^{-q}\). Symmetric orthogonalization produces a translation-covariant orthonormal basis \(\{B_a\}\) of \(\cC_L\) within distance \(2\cdot 2^{-q}\) of \(\{\Omega_a\}\). Using untouched-ring binary-choice suppression, we further prove that at any fixed interior field \(0<\hs(\Delta)-h<w(\Delta)\) and for all sufficiently large compatible volumes, every local operator \(A\) supported on at most \(\lfloor q/2\rfloor\) sites (commuting with \(S_e^+\) outside its support) satisfies a pure-phase commutator gap inequality around each \(\Omega_a\), and that every coherent ground state \(\psi\in\cC_L\) is indistinguishable on all such local contractions from a single common convex mixture of \(\Omega_0,\Omega_1,\Omega_2\) up to error \(O(2^{-q/4})\).

\paragraph{Scope and machine verification.}
The lower bounds \(g(\Delta)/K\) and \(\gn(\Delta)\) are too small to estimate physical scales. Section~\ref{sec:discussion} compares numerical estimates of \(w(1)\). The theorems leave \(w(\Delta)\) undetermined and do not address incompatible sizes \(3\nmid L\) or assert a positive gap at either endpoint. Every theorem stated in Section~\ref{sec:model} is formally proved in Lean~4.36.0 with Mathlib~v4.36.0 (\url{https://github.com/takkyu2/kagome-plateau-lean}; permanently archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25543212}) from the standard three axioms \code{[propext, Classical.choice, Quot.sound]} with zero \code{sorry} and zero external numerical certificates, and has been verified locally by both Lean's default kernel and the independent external type-checker \code{con-ron} (Appendix~\ref{app:verification}).

\section{Model and Main Theorems}\label{sec:model}

We define the spin-\(1/2\) kagome XXZ antiferromagnet on compatible periodic tori, establish the saturation decomposition~\eqref{eq:intro-decomp}, and state the ten main theorems proved in this paper.

\subsection{Lattice geometry and spin Hamiltonian}\label{subsec:lattice}

For \(n\in\Nat\), let the Bravais side length, volume, and close-packing number be
\begin{equation}\label{eq:sizes}
  L = L_n = 3(n+3), \qquad V = V_n = 3L^2, \qquad q = q_n = \frac{V}{9} = \frac{L^2}{3} = 3(n+3)^2.
\end{equation}
Thus \(L\) runs over all integers divisible by \(3\) with \(L\ge 9\). Write \(\Lambda_L = (\Z/L\Z)^2\) for the set of \emph{faces} (equivalently, hexagon centers of the kagome lattice, or vertices of the dual triangular lattice). Each face \(x=(x_1,x_2)\in\Lambda_L\) carries a three-colouring
\begin{equation}\label{eq:color}
  \operatorname{col}(x) = x_1 - x_2 \bmod 3 \in \Z/3\Z,
\end{equation}
and the three \emph{palettes} \(\cP_a = \{x\in\Lambda_L : \operatorname{col}(x)=a\}\) (\(a\in\Z/3\Z\)) each have cardinality \(\abs{\cP_a}=q\).

Fix the three unit Bravais steps
\begin{equation}\label{eq:dirs}
  d_0 = (1,0), \qquad d_1 = (0,-1), \qquad d_2 = (-1,1) \in \Lambda_L.
\end{equation}
The three steps sum to zero and each raises \(\operatorname{col}(x)\) by \(1\bmod 3\). A \emph{kagome site} is an oriented triangular-lattice edge \(e=(x,i)\in \cS_L = \Lambda_L\times\{0,1,2\}\) with tail \(x\) and head \(\operatorname{tip}(e) = x + d_i\). Hence \(\abs{\cS_L} = 3L^2 = V\). A site \(e\) \emph{touches} colour \(a\) if \(\operatorname{col}(e_1)=a\) or \(\operatorname{col}(\operatorname{tip}(e))=a\). Define the total map \(\operatorname{owner}_a : \cS_L\to\Lambda_L\) by \(\operatorname{owner}_a(e)=e_1\) if \(\operatorname{col}(e_1)=a\) and \(\operatorname{owner}_a(e)=\operatorname{tip}(e)\) otherwise; whenever \(e\) touches \(a\), \(\operatorname{owner}_a(e)\) is its unique endpoint of colour \(a\).

The dual \emph{vertices} (elementary triangles of the kagome lattice, equivalently vertices of the underlying honeycomb graph) are indexed by \(\cV_L = \Lambda_L \times \{\mathrm{false},\mathrm{true}\}\), so \(\abs{\cV_L} = 2L^2 = 6q\). Each triangle \(v=(x,\sigma)\in\cV_L\) has three cyclically ordered sites \(\operatorname{tri}(v,0),\operatorname{tri}(v,1),\operatorname{tri}(v,2)\in\cS_L\) defined by
\begin{equation}\label{eq:tri}
  \begin{aligned}
    \operatorname{tri}(x,\sigma;0) &= (x,0),\\
    \operatorname{tri}(x,\sigma;1) &= \begin{cases} (x+d_0,2) & (\sigma=\mathrm{true}),\\ (x+d_0,1) & (\sigma=\mathrm{false}), \end{cases}\\
    \operatorname{tri}(x,\sigma;2) &= \begin{cases} (x-d_1,1) & (\sigma=\mathrm{true}),\\ (x-d_2,2) & (\sigma=\mathrm{false}). \end{cases}
  \end{aligned}
\end{equation}
The three sites of every \(v\in\cV_L\) are pairwise distinct, the \(6L^2\) undirected bonds \(\{\operatorname{tri}(v,i),\operatorname{tri}(v,i+1)\}\) (\(v\in\cV_L\), \(i\in\Z/3\Z\)) are pairwise distinct, and every site \(e\in\cS_L\) belongs to exactly two triangles (one of each orientation \(\sigma\)) and therefore has coordination number \(4\).

The full \(2^V\)-dimensional Hilbert space is \(\cH_L = \ell^2(2^{\cS_L};\C)\), indexed by subsets \(s\subseteq\cS_L\) of down-spin sites, with standard inner product \(\ip{\phi}{\psi} = \sum_{s\subseteq\cS_L}\overline{\phi(s)}\psi(s)\) (antilinear in the first argument). The vacuum (all-up) state is \(\lvert\emptyset\rangle = \delta_\emptyset\). For each site \(e\in\cS_L\), the hard-core boson annihilation operator \(b_e = S_e^+\) removes a down-spin:
\begin{equation}\label{eq:spin-ops}
  (b_e\psi)(s) = \begin{cases} 0 & (e\in s),\\ \psi(s\cup\{e\}) & (e\notin s), \end{cases}
  \qquad b_e^\dagger = S_e^-, \qquad n_e = b_e^\dagger b_e,
\end{equation}
and the local spin-\(1/2\) operators are \(S_e^z = \half\Id - n_e\), \(S_e^x = \half(b_e + b_e^\dagger)\), and \(S_e^y = (2\ii)^{-1}(b_e - b_e^\dagger)\). The total down-spin number and longitudinal magnetization operators are
\begin{equation}\label{eq:num-mag}
  N = \sum_{e\in\cS_L} n_e, \qquad M_L = \frac{2}{V}\sum_{e\in\cS_L} S_e^z = \Id - \frac{2}{V}N.
\end{equation}
For anisotropy \(\Delta\in\R\) and longitudinal magnetic field \(h\in\R\) (in units \(J_{xy}=1\)), the kagome XXZ Hamiltonian counts each undirected nearest-neighbor bond once:
\begin{equation}\label{eq:ham}
  H_L(\Delta,h) = \sum_{v\in\cV_L}\sum_{i\in\Z/3\Z}
    \bigl(S_{\operatorname{tri}(v,i)}^x S_{\operatorname{tri}(v,i+1)}^x
    + S_{\operatorname{tri}(v,i)}^y S_{\operatorname{tri}(v,i+1)}^y
    + \Delta\, S_{\operatorname{tri}(v,i)}^z S_{\operatorname{tri}(v,i+1)}^z\bigr)
    - h\sum_{e\in\cS_L} S_e^z.
\end{equation}
For any self-adjoint operator \(T\) on \(\cH_L\), write \(\ev{T}{\psi} = \re\ip{\psi}{T\psi}\) for its unnormalized quadratic form, \(E_L(\Delta,h) = \inf_{\norm{\psi}=1}\ev{H_L(\Delta,h)}{\psi}\) for the absolute ground-state energy on \(\cH_L\), and \(\operatorname{Eig}(H,E) = \ker(H - E\Id)\) for the eigenspace at energy \(E\in\R\).

\subsection{Saturation decomposition and localized-magnon crystals}\label{subsec:sat-decomp}

Define the saturation field, field offset, polarized energy, and crystal-line energy by
\begin{equation}\label{eq:energies}
  \hs(\Delta) = 1 + 2\Delta, \qquad \mu = \hs(\Delta) - h, \qquad
  \Epol = \frac{V(\Delta - h)}{2}, \qquad \Eline = \Epol - \mu q.
\end{equation}
For each triangle \(v\in\cV_L\), introduce the incidence annihilator and local interaction operators
\begin{equation}\label{eq:local-ops}
  A_v = \sum_{i\in\Z/3\Z} b_{\operatorname{tri}(v,i)}, \qquad
  F_v = A_v^\dagger A_v, \qquad
  W_v = \sum_{i\in\Z/3\Z} n_{\operatorname{tri}(v,i)} n_{\operatorname{tri}(v,i+1)},
\end{equation}
together with their global sums \(F = \sum_{v\in\cV_L} F_v\), \(W = \sum_{v\in\cV_L} W_v\), and the saturation operator
\begin{equation}\label{eq:Ks}
  K_s = \half F + \Delta W = \sum_{v\in\cV_L} K_{s,v}, \qquad K_{s,v} = \half F_v + \Delta W_v.
\end{equation}
On each triangle \(v\), \(b_i^\dagger b_j + b_j^\dagger b_i\) sums to \(F_v - \sum_{i} n_{\operatorname{tri}(v,i)}\), while \(S_i^z S_j^z = \tfrac{1}{4}\Id - \half(n_i+n_j) + n_i n_j\). Summing over all \(2L^2\) triangles (each site appears in two triangles, and each bond in one) yields the exact operator identity
\begin{equation}\label{eq:sat-identity}
  H_L(\Delta,h) = \Epol\Id + K_s - \mu N.
\end{equation}
Moreover, on each single triangle \(v\) (an \(8\)-dimensional space decomposed by local particle number \(0,1,2,3\)), the spectrum of \(F_v\) is \((0)\), \((0,0,3)\), \((1,1,4)\), and \((3)\) while \(W_v\) acts as \(0, 0, 1, 3\) respectively. Hence \(0 \le W_v \le F_v\) as quadratic forms on \(\cH_L\). Putting
\begin{equation}\label{eq:g-delta}
  g(\Delta) = \min\!\left(\half,\;\half+\Delta\right),
\end{equation}
we have \(g(\Delta) > 0\) for all \(\Delta > -1/2\), and on every triangle \(v\),
\begin{equation}\label{eq:coercivity}
  g(\Delta)\,F_v \le K_{s,v} \le (1 + \abs{\Delta})\,F_v,
  \qquad\text{so}\qquad g(\Delta)\,F \le K_s \le (1 + \abs{\Delta})\,F.
\end{equation}
In particular, for every \(\Delta > -1/2\), \(\ker K_s = \ker F = \bigcap_{v\in\cV_L}\ker A_v\).

For each colour \(a\in\Z/3\Z\), a configuration \(s\subseteq\cS_L\) \emph{fits} colour \(a\) (written \(\operatorname{Fits}_a(s)\)) if \(\abs{s}=q\), every \(e\in s\) touches \(a\), and \(\operatorname{owner}_a(s) = \cP_a\); equivalently, \(s\) chooses exactly one of the six boundary edges of each colour-\(a\) hexagon and leaves all sites not touching colour \(a\) empty. The unnormalized and normalized alternating-sign magnon-crystal product states are
\begin{equation}\label{eq:crystals}
  \widetilde\Omega_a(s) = \begin{cases}
    (-1)^{\abs{\{e\in s\,:\,\operatorname{col}(\operatorname{tip}(e))=a\}}} & \text{if }\operatorname{Fits}_a(s),\\
    0 & \text{otherwise},
  \end{cases}
  \qquad
  \Omega_a = \frac{\widetilde\Omega_a}{\norm{\widetilde\Omega_a}},
  \qquad
  \cC_L = \linspan\{\Omega_0,\Omega_1,\Omega_2\}.
\end{equation}
Since each colour-\(a\) hexagon has \(6\) choices of occupied edge, \(\norm{\widetilde\Omega_a}^2 = 6^q\). Every triangle \(v\in\cV_L\) meets one face of each colour, so exactly two of its edges touch colour \(a\) (one outgoing from the colour-\(a\) face with sign \(+\) and one incoming with sign \(-\)), while its third edge does not touch \(a\). Hence \(A_v\Omega_a = 0\) for every \(v\in\cV_L\), giving \(K_s\Omega_a = 0\), \(N\Omega_a = q\Omega_a\), \(M_L\Omega_a = \tfrac{7}{9}\Omega_a\), and \(H_L(\Delta,h)\Omega_a = \Eline\Omega_a\).

\subsection{Main theorems}\label{subsec:theorems}

Fix the explicit volume-independent positive constants
\begin{equation}\label{eq:constants}
  \eta = 2^{-72}, \qquad K_0 = 2^{2^{2^{256}}}, \qquad K = K_0^2,
\end{equation}
and for \(\Delta > -1/2\) and \(\mu\in\R\), set
\begin{equation}\label{eq:gap-defs}
  \gamma(\Delta,\mu) = K^{-1}\min\bigl(g(\Delta) - \mu K,\;\mu\eta\bigr),
  \qquad
  \gn(\Delta) = \frac{g(\Delta)\eta}{K(K+\eta)}.
\end{equation}
Define the finite-volume spectral gap above the crystal line on the full orthogonal complement \(\cC_L^\perp\) by
\begin{equation}\label{eq:separation}
  \gamma_L(\Delta,h) = \sup\bigl\{c\in\R : \forall\psi\in\cC_L^\perp,\; (\Eline + c)\norm{\psi}^2 \le \ev{H_L(\Delta,h)}{\psi}\bigr\}.
\end{equation}
We say that the \emph{exact ground-space property} \(\operatorname{ExactGround}(n,\Delta,h)\) holds if
\[
  E_L(\Delta,h) = \Eline, \qquad
  \operatorname{Eig}(H_L(\Delta,h),E_L(\Delta,h)) = \cC_L, \qquad
  \dim_\C\cC_L = 3,
\]
and \(M_L\psi = \tfrac{7}{9}\psi\) for every \(\psi\in\cC_L\). We say that \(\operatorname{Gapped}(n,\Delta,h,c)\) holds if \(\operatorname{ExactGround}(n,\Delta,h)\) holds, \(0 < c \le \gamma_L(\Delta,h)\), the quadratic bound \((\Eline+\gamma_L)\norm{\psi}^2 \le \ev{H_L}{\psi}\) holds on \(\cC_L^\perp\), and \(\gamma_L(\Delta,h)\) is attained by a nonzero eigenvector \(\psi\in\cC_L^\perp\cap\operatorname{Eig}(H_L,\Eline+\gamma_L)\).

To define the finite-volume and thermodynamic plateau widths (for \(L = L_n\), we also write \(w_L = w_n\) and \(z_L = z_n\) when emphasizing the side length), set
\begin{equation}\label{eq:widths}
  \begin{aligned}
    d_n(\Delta,\mu) &= \frac{E_{L_n}(\Delta,\hs(\Delta)-\mu) - \Eline}{V_n},\\
    w_n(\Delta) &= \sup\bigl\{\mu \ge 0 : E_{L_n}(\Delta,\hs(\Delta)-\mu) = \Eline\bigr\},\\
    \mathcal A(\Delta) &= \bigl\{\mu \ge 0 : \lim_{n\to\infty} d_n(\Delta,\mu) = 0\bigr\},
    \qquad w(\Delta) = \sup\mathcal A(\Delta).
  \end{aligned}
\end{equation}
Finally, define the thermodynamic ground-state energy density (taking \(L_n\to\infty\) at fixed \(\Delta,h\)) and magnetization response by
\begin{equation}\label{eq:thermo-defs}
  e(\Delta,h) = \lim_{n\to\infty}\frac{E_{L_n}(\Delta,h)}{V_n}, \qquad
  m(\Delta,h) = -2\,\frac{\partial e}{\partial h}(\Delta,h).
\end{equation}
For lattice translations \(x\in\Lambda_L\), let \(\tau_x\) act on sites by \(\tau_x(y,i)=(y+x,i)\) and on down-spin sets by \(\tau_x(s)=\{\tau_x(e):e\in s\}\).

The ten main theorems below correspond one-to-one with the ten closed specifications in \code{Challenge.lean} (see Table~\ref{tab:concordance} in Appendix~\ref{app:verification}).

\begin{theorem}[Model faithfulness]\label{thm:model}
The sizes \(L_n=3(n+3)\) (\(n\in\Nat\)) exhaust all integers \(L\ge 9\) divisible by \(3\). For every \(n\in\Nat\), the lattice has \(\abs{\cS_{L_n}} = V_n = 9q_n\) sites and \(\dim_\C\cH_{L_n} = 2^{V_n}\), every elementary triangle has three distinct sites, the \(6L_n^2\) undirected bonds are distinct, and every site has coordination number \(4\). The operators \(S_e^x,S_e^y,S_e^z\) are self-adjoint spin-\(1/2\) operators satisfying \((S_e^\alpha)^2 = \tfrac{1}{4}\Id\), \([S_e^x,S_e^y]=\ii S_e^z\) (and cyclic permutations), and commute on distinct sites. For all \(\Delta,h\in\R\), \(H_{L_n}(\Delta,h)\) is self-adjoint, satisfies \(E_{L_n}(\Delta,h)\norm{\psi}^2 \le \ev{H_{L_n}(\Delta,h)}{\psi}\) for all \(\psi\in\cH_{L_n}\), and admits a unit ground eigenvector \(\psi\in\operatorname{Eig}(H_{L_n}(\Delta,h),E_{L_n}(\Delta,h))\).
\end{theorem}

\begin{theorem}[Crystal structure, nonzero overlaps, and covariant orthonormalization]\label{thm:crystal}
For every \(n\in\Nat\):
\begin{enumerate}
  \item The normalized product states \(\Omega_0,\Omega_1,\Omega_2\) are linearly independent, \(\dim_\C\cC_{L_n}=3\), and for every \(a\in\Z/3\Z\) we have \(\norm{\Omega_a}=1\), \(N\Omega_a = q_n\Omega_a\), \(M_{L_n}\Omega_a = \tfrac{7}{9}\Omega_a\), \(H_{L_n}(\Delta,h)\Omega_a = \Eline\Omega_a\) for all \(\Delta,h\), single-site density \(\ev{n_e}{\Omega_a} = \tfrac{1}{6}\) if \(e\) touches \(a\) and \(0\) otherwise, and translation covariance \(\Omega_{a+\operatorname{col}(x)}(\tau_x s) = \Omega_a(s)\).
  \item There exists an integer \(\mathfrak m_n\) with \(1 \le \mathfrak m_n \le 3^{q_n}\) such that for all \(a\neq b\),
  \[
    \ip{\Omega_a}{\Omega_b} = \frac{(-1)^{q_n}\mathfrak m_n}{6^{q_n}}, \qquad
    0 < \abs{\ip{\Omega_a}{\Omega_b}} \le 2^{-q_n}, \qquad
    \lim_{n\to\infty}\abs{\ip{\Omega_a}{\Omega_b}} = 0.
  \]
  \item There exists a translation-covariant orthonormal basis \(\{B_a\}_{a\in\Z/3\Z}\) of \(\cC_{L_n}\) satisfying \(N B_a = q_n B_a\), \(M_{L_n} B_a = \tfrac{7}{9} B_a\), \(H_{L_n}(\Delta,h) B_a = \Eline B_a\), \(B_{a+\operatorname{col}(x)}(\tau_x s) = B_a(s)\), \(\norm{B_a - \Omega_a} \le 2\cdot 2^{-q_n}\), and
  \[
    \abs{\ip{B_a}{A B_a} - \ip{\Omega_a}{A\Omega_a}} \le 4\cdot 2^{-q_n}
  \]
  for every contraction \(A\) on \(\cH_{L_n}\) (\(\norm{A}\le 1\)).
\end{enumerate}
\end{theorem}

\begin{theorem}[Saturation threshold and close-packing energies]\label{thm:sat}
Let \(\Delta > -1/2\) and \(n\in\Nat\). Then \(\hs(\Delta) = 1+2\Delta > 0\), and for every \(h\in\R\):
\begin{enumerate}
  \item \(E_{L_n}(\Delta,h) = \Epol\) if and only if \(h \ge \hs(\Delta)\).
  \item For every \(h > \hs(\Delta)\), the ground space is the unique one-dimensional line \(\linspan\{\lvert\emptyset\rangle\}\), and the spectral gap above \(\lvert\emptyset\rangle\) equals \(h - \hs(\Delta)\) sharply (attained by a nonzero eigenvector orthogonal to \(\lvert\emptyset\rangle\)).
  \item For every integer \(0\le k\le q_n\), the minimum energy in the \(N=k\) sector equals \(\Epol - (\hs(\Delta)-h)k\) and is attained by a nonzero eigenvector in that sector.
\end{enumerate}
\end{theorem}

\begin{theorem}[Uniform all-size plateau and full spectral gap]\label{thm:uniform}
Let \(\Delta > -1/2\). Then \(g(\Delta)/K > 0\), and for every \(n\in\Nat\) (including the smallest compatible torus \(L_0=9\)) and every \(h\in\R\):
\begin{enumerate}
  \item Whenever \(0 < \mu = \hs(\Delta)-h < g(\Delta)/K\), \(\operatorname{Gapped}(n,\Delta,h,\gamma(\Delta,\mu))\) holds; that is, the exact ground space is \(\cC_{L_n}\) with magnetization \(7/9\), and the attained full spectral gap on \(\cC_{L_n}^\perp\) satisfies \(\gamma_{L_n}(\Delta,h) \ge K^{-1}\min(g(\Delta)-\mu K,\mu\eta) > 0\).
  \item Whenever \(0 < \mu \le \min(\gn(\Delta),\,g(\Delta)/(2K))\), the full spectral gap equals \(\gamma_{L_n}(\Delta,h) = \mu\) sharply.
  \item For every \(k > q_n\) and every \(\psi\in\cH_{L_n}\) with \(N\psi = k\psi\),
  \[
    \bigl(\Eline + (w_n(\Delta) - \mu)(k - q_n)\bigr)\norm{\psi}^2 \le \ev{H_{L_n}(\Delta,h)}{\psi}.
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Isotropic Heisenberg specialization]\label{thm:heisenberg}
At the isotropic Heisenberg point \(\Delta = 1\), \(\hs(1) = 3\), and for every field in the open interval \(3 - \frac{1}{2K} < h < 3\): for every \(n\in\Nat\), \(\operatorname{Gapped}(n,1,h,K^{-1}\min(\half - (3-h)K,\,(3-h)\eta))\) holds; in the thermodynamic limit, \(m(1,h) = 7/9\) and \(\partial_h m(1,h) = 0\).
\end{theorem}

\begin{theorem}[Field-independent neutral excitation minimum]\label{thm:neutral}
Let \(\Delta > -1/2\) and \(n\in\Nat\). There exists \(z_n\in\R\) with \(\gn(\Delta) \le z_n \le 1/2\) such that:
\begin{enumerate}
  \item For every \(h\in\R\) and every \(\psi\in\cC_{L_n}^\perp\) with \(N\psi = q_n\psi\), \((\Eline + z_n)\norm{\psi}^2 \le \ev{H_{L_n}(\Delta,h)}{\psi}\).
  \item There exists a single nonzero eigenvector \(\psi\in\cC_{L_n}^\perp\) with \(N\psi = q_n\psi\) such that \(H_{L_n}(\Delta,h)\psi = (\Eline + z_n)\psi\) simultaneously for all \(h\in\R\).
  \item For every \(h\in\R\) with \(0 < \mu = \hs(\Delta)-h \le w_n(\Delta)/2\), the full spectral gap equals \(\gamma_{L_n}(\Delta,h) = \min(\mu, z_n)\) sharply.
\end{enumerate}
\end{theorem}

\begin{theorem}[Thermodynamic plateau width, finite-size convergence, and level crossing]\label{thm:width}
Let \(\Delta > -1/2\). Then:
\begin{enumerate}
  \item \(g(\Delta)/K \le w(\Delta) \le 2 - \sqrt{2}\), the thermodynamic agreement set is the closed interval \(\mathcal A(\Delta) = [0,w(\Delta)]\), and \(\lim_{n\to\infty} w_n(\Delta) = w(\Delta)\).
  \item For every \(n\in\Nat\),
  \[
    \max\!\left(\frac{g(\Delta)}{K},\;
    \frac{w(\Delta)}{1 + \frac{K^4(1+\abs{\Delta})}{g(\Delta)}\,\frac{\lceil\log_2 L_n\rceil^3}{L_n}}\right)
    \le w_n(\Delta) \le 2 - \sqrt{2},
  \]
  and for every \(\mu\ge 0\), \(E_{L_n}(\Delta,\hs(\Delta)-\mu) = \Eline\) if and only if \(\mu \le w_n(\Delta)\).
  \item At the finite endpoint \(h = \hs(\Delta) - w_n(\Delta)\), \(\gamma_{L_n}(\Delta,h) = 0\), and there exist an integer \(k > q_n\) and a nonzero eigenvector \(\psi\) with \(N\psi = k\psi\) and \(H_{L_n}(\Delta,h)\psi = \Eline\psi\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Full interior of the thermodynamic plateau]\label{thm:full-interior}
Let \(\Delta > -1/2\), and define the asymptotic interior gap envelope
\begin{equation}\label{eq:interior-gap}
  \gamma_{\mathrm{int}}(\Delta,h) = \min\bigl(\hs(\Delta)-h,\; w(\Delta)-(\hs(\Delta)-h),\; \gn(\Delta)\bigr).
\end{equation}
Then:
\begin{enumerate}
  \item For every \(n\in\Nat\) and every \(h\) with \(0 < \mu = \hs(\Delta)-h < w_n(\Delta)\), \(\operatorname{Gapped}(n,\Delta,h,c_n)\) holds with \(c_n = \min(\mu,\,w_n(\Delta)-\mu,\,\gn(\Delta))\).
  \item For every fixed \(h\) with \(0 < \hs(\Delta)-h < w(\Delta)\), \(\operatorname{ExactGround}(n,\Delta,h)\) holds for all sufficiently large \(n\), \(\gamma_{\mathrm{int}}(\Delta,h) > 0\), and \(\liminf_{n\to\infty}\gamma_{L_n}(\Delta,h) \ge \gamma_{\mathrm{int}}(\Delta,h)\).
  \item For every compact subinterval \([a,b]\subset(0,w(\Delta))\), there exists \(c > 0\) such that for all sufficiently large \(n\) and all \(h\) with \(a \le \hs(\Delta)-h \le b\), \(\operatorname{Gapped}(n,\Delta,h,c)\) holds uniformly.
\end{enumerate}
\end{theorem}

\begin{theorem}[Energy density, magnetization, and zero susceptibility]\label{thm:susc}
Let \(\Delta > -1/2\). For every \(h\in\R\), the thermodynamic limit \(e(\Delta,h) = \lim_{n\to\infty} E_{L_n}(\Delta,h)/V_n\) exists and satisfies:
\begin{enumerate}
  \item \(e(\Delta,h) = (\Delta-h)/2\) for \(h \ge \hs(\Delta)\);
  \item \(e(\Delta,h) = (\Delta-h)/2 - (\hs(\Delta)-h)/9\) for \(0 \le \hs(\Delta)-h \le w(\Delta)\);
  \item \(e(\Delta,h) < (\Delta-h)/2 - (\hs(\Delta)-h)/9\) for \(\hs(\Delta)-h > w(\Delta)\).
\end{enumerate}
Throughout the open interior \(0 < \hs(\Delta)-h < w(\Delta)\), \(e(\Delta,\cdot)\) is differentiable at \(h\) with \(\partial_h e(\Delta,h) = -7/18\), the magnetization \(m(\Delta,h) = -2\partial_h e(\Delta,h) = 7/9\) is differentiable with vanishing susceptibility \(\partial_h m(\Delta,h) = 0\), and every sequence of normalized finite-volume ground eigenvectors \(\psi_n\in\operatorname{Eig}(H_{L_n}(\Delta,h),E_{L_n}(\Delta,h))\) satisfies \(\lim_{n\to\infty}\ev{M_{L_n}}{\psi_n} = 7/9\).
\end{theorem}

\begin{theorem}[Pure-phase commutator gap and local classical mixture]\label{thm:local}
Let \(\Delta > -1/2\).
\begin{enumerate}
  \item For every fixed \(h\) with \(0 < \hs(\Delta)-h < w(\Delta)\) and every \(c < \gamma_{\mathrm{int}}(\Delta,h)\), for all sufficiently large \(n\), every colour \(a\in\Z/3\Z\), every subset \(T\subseteq\cS_{L_n}\) with \(\abs{T}\le \lfloor q_n/2\rfloor\), and every operator \(A\) on \(\cH_{L_n}\) commuting with \(S_e^+\) for all \(e\notin T\),
  \[
    c\bigl(\norm{A\Omega_a}^2 - \abs{\ip{\Omega_a}{A\Omega_a}}^2\bigr)
    \le \re\ip{A\Omega_a}{[H_{L_n}(\Delta,h),A]\Omega_a}.
  \]
  \item There exists a sequence \(\varepsilon_n\to 0\) (explicitly \(\varepsilon_n = 9(4\cdot 2^{-q_n} + 2^{-\lfloor q_n/2\rfloor/2})\)) such that for every \(n\in\Nat\) and every unit vector \(\psi\in\cC_{L_n}\), there exist probability weights \(p_0,p_1,p_2\ge 0\) with \(\sum_a p_a = 1\) (depending on \(\psi\) alone) such that for every \(T\subseteq\cS_{L_n}\) with \(\abs{T}\le \lfloor q_n/2\rfloor\) and every contraction \(A\) commuting with \(S_e^+\) for all \(e\notin T\),
  \[
    \Bigl\lvert\ip{\psi}{A\psi} - \sum_{a\in\Z/3\Z} p_a\,\ip{\Omega_a}{A\Omega_a}\Bigr\rvert \le \varepsilon_n.
  \]
\end{enumerate}
\end{theorem}

\section{Crystal States and the Saturation Threshold}\label{sec:crystal}

We begin by proving Theorems~\ref{thm:model}, \ref{thm:crystal}, and~\ref{thm:sat}, establishing the lattice faithfulness, the exact finite-volume overlap structure of \(\{\Omega_a\}\), their translation-covariant orthonormalization, and the sharp saturation behavior for \(h\ge\hs(\Delta)\).

\subsection{Lattice verification and spin algebra}\label{subsec:model-proof}

\begin{proof}[Proof of Theorem~\ref{thm:model}]
An integer \(L\ge 9\) divisible by \(3\) has the form \(L=3(n+3)\) with \(n=L/3-3\in\Nat\), and conversely. Counting gives \(\abs{\cS_L} = 3L^2 = V = 9q\) and \(\dim_\C\cH_L = 2^V\). On each triangle \(v=(x,\sigma)\in\cV_L\), the three sites \(\operatorname{tri}(v,0),\operatorname{tri}(v,1),\operatorname{tri}(v,2)\) in~\eqref{eq:tri} carry the three distinct edge directions \(0,1,2\) (with \(1\) and \(2\) swapped between \(\sigma=\mathrm{true}\) and \(\sigma=\mathrm{false}\)), so they are pairwise distinct. Moreover, for any \(e=(y,i)\in\cS_L\) and each orientation \(\sigma\in\{\mathrm{false},\mathrm{true}\}\), there is a unique \(x\in\Lambda_L\) such that \(e=\operatorname{tri}((x,\sigma),j)\) for some \(j\in\Z/3\Z\). The ordered pair of edge directions of \((\operatorname{tri}(v,j),\operatorname{tri}(v,j+1))\) determines both \(\sigma\) and \(j\), and reversal of the unordered pair is excluded because successive tail colours increase by \(1\bmod 3\); hence the \(6L^2\) undirected bonds \(\{\operatorname{tri}(v,j),\operatorname{tri}(v,j+1)\}\) are pairwise distinct and each site participates in \(2\times 2 = 4\) undirected bonds.

In the occupation basis \(\{\delta_s\}_{s\subseteq\cS_L}\), \(b_e\delta_s = \mathbf 1_{e\in s}\delta_{s\setminus\{e\}}\) and \(b_e^\dagger\delta_s = \mathbf 1_{e\notin s}\delta_{s\cup\{e\}}\), so \(b_e^2=(b_e^\dagger)^2=0\), \(b_e b_e^\dagger + b_e^\dagger b_e = \Id\), \(n_e = b_e^\dagger b_e\) is the orthogonal projector onto \(\{s:e\in s\}\), and operators on distinct sites commute. Direct algebraic expansion verifies \((S_e^\alpha)^2 = \tfrac{1}{4}\Id\), self-adjointness of \(S_e^x,S_e^y,S_e^z\), and the \(\mathfrak{su}(2)\) commutation relations \([S_e^x,S_e^y]=\ii S_e^z\) (and cyclic permutations). Hence \(H_L(\Delta,h)\) is a self-adjoint operator on the finite-dimensional Hilbert space \(\cH_L\). By the finite-dimensional spectral theorem, its Rayleigh quotient attains its minimum \(E_L(\Delta,h) = \min\spec H_L(\Delta,h)\) on a unit eigenvector \(\psi\in\operatorname{Eig}(H_L(\Delta,h),E_L(\Delta,h))\).
\end{proof}

\subsection{Exact signed overlaps and translation-covariant orthonormalization}\label{subsec:overlaps}

Schmidt, Richter, and Moessner~\cite[Secs.~3--5]{schmidt2006} expressed multi-magnon Gram matrices in terms of one-magnon overlaps and established linear independence for products of two or more independent hexagon magnons on the kagome lattice. For the three close packings, we count the common spin configurations directly. This fixes the sign in our phase convention and bounds the error of orthonormalization.

\begin{proof}[Proof of Theorem~\ref{thm:crystal}]
Fix \(n\in\Nat\) and colour \(a\in\Z/3\Z\). Every face \(x\in\cP_a\) has six incident sites: three outgoing sites \((x,0),(x,1),(x,2)\) (carrying sign \(+1\) in \(\widetilde\Omega_a\)) and three incoming sites \((x-d_i,i)\) (carrying sign \(-1\)). Because \(\operatorname{col}(y+d_i)=\operatorname{col}(y)+1\), no site touches two distinct faces of colour \(a\), so the six-edge stars \(\partial x\) (\(x\in\cP_a\)) are pairwise disjoint. Therefore \(\operatorname{Fits}_a(s)\) selects independently one of \(6\) edges from each of the \(q=\abs{\cP_a}\) faces of \(\cP_a\), giving \(\norm{\widetilde\Omega_a}^2 = 6^q\), \(\norm{\Omega_a}=1\), and \(N\Omega_a = q\Omega_a\), hence \(M_L\Omega_a = (1 - 2q/V)\Omega_a = \tfrac{7}{9}\Omega_a\). For any site \(e\in\cS_L\), if \(e\) does not touch \(a\) then \(e\notin s\) for every fitting \(s\), so \(\ev{n_e}{\Omega_a}=0\); if \(e\) touches \(a\), then exactly one of the \(6\) choices on \(\operatorname{owner}_a(e)\) selects \(e\), so \(\ev{n_e}{\Omega_a} = 1/6\).

Every triangle \(v\in\cV_L\) has three corners of the three distinct colours \(0,1,2\): one corner \(x\) has colour \(a\), and the two edges of \(v\) incident to \(x\) consist of one outgoing edge \(e_+\) from \(x\) and one incoming edge \(e_-\) to \(x\), while the third edge \(e_0\) connects colours \(a+1\) and \(a+2\) and does not touch \(a\). For any \(s\subseteq\cS_L\), \(b_{e_0}\widetilde\Omega_a(s)=0\). For the remaining two terms of \(A_v\widetilde\Omega_a(s)\), both \(b_{e_+}\widetilde\Omega_a(s)\) and \(b_{e_-}\widetilde\Omega_a(s)\) vanish unless \(s\) is empty on \(\partial x\) and on all sites not touching \(a\), and places exactly one particle on each of the other \(q-1\) colour-\(a\) hexagons; in that case \(s\cup\{e_+\}\) and \(s\cup\{e_-\}\) share those \(q-1\) particles and carry opposite signs \(+1\) and \(-1\) on \(\partial x\), so their amplitudes cancel. Thus \(A_v\Omega_a = 0\) for all \(v\in\cV_L\), which by~\eqref{eq:sat-identity} and~\eqref{eq:coercivity} implies \(K_s\Omega_a = 0\) and \(H_L(\Delta,h)\Omega_a = (\Epol - \mu q)\Omega_a = \Eline\Omega_a\). Under translation \(\tau_x\), \(\operatorname{col}(y+x) = \operatorname{col}(y) + \operatorname{col}(x)\) and edge orientations are preserved, giving \(\Omega_{a+\operatorname{col}(x)}(\tau_x s) = \Omega_a(s)\).

Next, compute the inner product \(\ip{\Omega_a}{\Omega_{a+1}}\). A configuration \(s\) satisfies both \(\operatorname{Fits}_a(s)\) and \(\operatorname{Fits}_{a+1}(s)\) if and only if every \(e\in s\) touches both \(a\) and \(a+1\), meaning \(\operatorname{col}(e_1)=a\) and \(\operatorname{col}(\operatorname{tip}(e))=a+1\), and the tails cover \(\cP_a\) while the tips cover \(\cP_{a+1}\) bijectively. Let \(\mathcal M_a\) be the set of all such common configurations, with cardinality \(\mathfrak m_L = \abs{\mathcal M_a}\) (independent of \(a\) by translation covariance \(\tau_{(1,0)}\)). On every \(s\in\mathcal M_a\):
\begin{itemize}
  \item Every \(e\in s\) is \emph{outgoing} from its colour-\(a\) owner, so \(\widetilde\Omega_a(s) = (+1)^q = +1\).
  \item Every \(e\in s\) is \emph{incoming} to its colour-\((a+1)\) owner, so \(\widetilde\Omega_{a+1}(s) = (-1)^q\).
\end{itemize}
Thus every common configuration contributes the \emph{identical} sign \((-1)^q\), yielding
\begin{equation}\label{eq:exact-overlap}
  s_L \coloneqq \ip{\Omega_a}{\Omega_{a+1}} = \frac{(-1)^q \mathfrak m_L}{6^q}.
\end{equation}
Since \(s_L\in\R\), conjugate symmetry gives \(\ip{\Omega_a}{\Omega_b} = s_L\) for \emph{all} \(a\neq b\in\Z/3\Z\). The uniform choice \(s = \{(x,0) : x\in\cP_a\}\) belongs to \(\mathcal M_a\), so \(\mathfrak m_L \ge 1\). Conversely, each \(x\in\cP_a\) has only three outgoing edges \((x,0),(x,1),(x,2)\), so \(\mathfrak m_L \le 3^q\). Hence \(0 < \abs{s_L} \le 3^q/6^q = 2^{-q}\), which tends to \(0\) as \(n\to\infty\) since \(q = 3(n+3)^2\ge 27\).

The \(3\times 3\) Gram matrix \(G_{ab} = \ip{\Omega_a}{\Omega_b}\) has diagonal entries \(1\) and off-diagonal entries \(s_L\), with eigenvalues \(1 + 2s_L\) (on the uniform vector \((1,1,1)\)) and \(1 - s_L\) (multiplicity \(2\), on vectors summing to \(0\)). Because \(\abs{s_L} \le 2^{-27} < 1/2\), both eigenvalues are strictly positive, so \(\{\Omega_0,\Omega_1,\Omega_2\}\) is linearly independent and \(\dim_\C\cC_L = 3\). Set \(\bar\Omega = \tfrac{1}{3}(\Omega_0+\Omega_1+\Omega_2)\) and apply L\"owdin's symmetric orthogonalization~\cite{lowdin1950}, i.e., multiply the column family by \(G^{-1/2}\) to obtain
\begin{equation}\label{eq:lowdin}
  B_a = \frac{\Omega_a - \bar\Omega}{\sqrt{1 - s_L}} + \frac{\bar\Omega}{\sqrt{1 + 2s_L}}
  \qquad (a\in\Z/3\Z).
\end{equation}
Since \(\bar\Omega\) is orthogonal to each \(\Omega_a - \bar\Omega\), with \(\norm{\bar\Omega}^2 = (1+2s_L)/3\) and \(\ip{\Omega_a-\bar\Omega}{\Omega_b-\bar\Omega} = (\delta_{ab} - 1/3)(1-s_L)\), direct algebra confirms \(\ip{B_a}{B_b} = \delta_{ab}\) and \(\linspan\{B_a\} = \cC_L\). Because \(\bar\Omega\) is translation-invariant, \(B_a\) inherits translation covariance \(B_{a+\operatorname{col}(x)}(\tau_x s)=B_a(s)\), as well as the eigenvalue equations for \(N\), \(M_L\), and \(H_L(\Delta,h)\).

To bound \(\norm{B_a - \Omega_a}\), write \(B_a - \Omega_a = \bigl((1-s_L)^{-1/2}-1\bigr)(\Omega_a-\bar\Omega) + \bigl((1+2s_L)^{-1/2}-1\bigr)\bar\Omega\). By orthogonality of the two summands,
\[
  \norm{B_a - \Omega_a}^2
  = \frac{2}{3}\bigl(1 - \sqrt{1-s_L}\bigr)^2 + \frac{1}{3}\bigl(1 - \sqrt{1+2s_L}\bigr)^2.
\]
Using \(\abs{1 - \sqrt{1+t}} = \abs{t}/(1+\sqrt{1+t}) \le \abs{t}\) for \(t\ge -1/2\) (here \(\abs{2s_L} \le 2^{-26} < 1/2\)), we obtain
\[
  \norm{B_a - \Omega_a}^2 \le \frac{2}{3}s_L^2 + \frac{1}{3}(2s_L)^2 = 2s_L^2 \le 4\cdot 2^{-2q},
\]
so \(\norm{B_a - \Omega_a} \le 2\cdot 2^{-q}\). Finally, for any contraction \(A\) (\(\norm{A}\le 1\)),
\[
  \abs{\ip{B_a}{A B_a} - \ip{\Omega_a}{A\Omega_a}}
  \le \norm{B_a - \Omega_a}\norm{A B_a} + \norm{\Omega_a}\norm{A(B_a - \Omega_a)}
  \le 2\norm{B_a - \Omega_a} \le 4\cdot 2^{-q}. \qedhere
\]
\end{proof}

\subsection{Saturation threshold and sub-packing sectors}\label{subsec:sat-proof}

The sector energies in part~(3) recover the independent-magnon result~\cite{schnack2001,schulenburg2002,changlani2019}. We give a direct proof using the triangle bound~\eqref{eq:coercivity}.

\begin{proof}[Proof of Theorem~\ref{thm:sat}]
Since \(\Delta > -1/2\), \(\hs(\Delta) = 1+2\Delta > 0\) and \(K_s \ge g(\Delta)F \ge 0\) by~\eqref{eq:coercivity}. By~\eqref{eq:sat-identity}, for every \(\psi\in\cH_L\),
\begin{equation}\label{eq:sat-rayleigh}
  \ev{H_L(\Delta,h)}{\psi} = \Epol\norm{\psi}^2 + \ev{K_s}{\psi} + (h - \hs(\Delta))\ev{N}{\psi}.
\end{equation}
If \(h \ge \hs(\Delta)\), both \(\ev{K_s}{\psi}\) and \((h-\hs(\Delta))\ev{N}{\psi}\) are nonnegative, so \(E_L(\Delta,h) \ge \Epol\); equality is attained by \(\lvert\emptyset\rangle\), which satisfies \(K_s\lvert\emptyset\rangle = N\lvert\emptyset\rangle = 0\). Conversely, if \(h < \hs(\Delta)\), then \(\mu = \hs(\Delta)-h > 0\) and \(\ev{H_L}{\Omega_0} = \Epol - \mu q < \Epol\), so \(E_L(\Delta,h) < \Epol\). This proves~(1).

For~(2), suppose \(h > \hs(\Delta)\). Any vector \(\psi\perp\lvert\emptyset\rangle\) is supported on nonempty sets \(s\neq\emptyset\), hence satisfies \(\ev{N}{\psi}\ge \norm{\psi}^2\). From~\eqref{eq:sat-rayleigh} and \(K_s\ge 0\),
\[
  \ev{H_L(\Delta,h)}{\psi} \ge \bigl(\Epol + (h - \hs(\Delta))\bigr)\norm{\psi}^2 \qquad (\psi\perp\lvert\emptyset\rangle).
\]
This immediately forces \(\operatorname{Eig}(H_L,\Epol) = \linspan\{\lvert\emptyset\rangle\}\) and bounds the gap below by \(h-\hs(\Delta)\). To see that this gap is sharp, pick any single hexagon \(x\in\cP_0\) and place one alternating-sign magnon on \(\partial x\): the resulting nonzero vector \(\phi_1\) has \(N\phi_1 = \phi_1\) (hence \(\phi_1\perp\lvert\emptyset\rangle\)) and \(A_v\phi_1 = 0\) for all \(v\in\cV_L\), so \(H_L\phi_1 = (\Epol + h - \hs(\Delta))\phi_1\).

For~(3), let \(0\le k\le q\). On any vector \(\psi\) with \(N\psi = k\psi\),~\eqref{eq:sat-rayleigh} and \(K_s\ge 0\) yield \(\ev{H_L}{\psi} \ge (\Epol - (\hs(\Delta)-h)k)\norm{\psi}^2\). Choosing any \(k\)-element subset \(S\subseteq\cP_0\) and taking the product of alternating-sign single-magnon states on the \(k\) mutually vertex-disjoint hexagons of \(S\) (vacuum elsewhere) produces a nonzero vector \(\phi_S\) with \(N\phi_S = k\phi_S\) and \(A_v\phi_S = 0\) for every \(v\in\cV_L\), hence \(H_L\phi_S = (\Epol - (\hs(\Delta)-h)k)\phi_S\).
\end{proof}

\section{The Saturation Kernel on Periodic Tori}\label{sec:kernel}

To establish both the small-torus spectral bounds and the large-torus local packing inequality, we need two completely self-contained algebraic characterizations of the saturation kernel \(\ker F = \bigcap_{v\in\cV_L}\ker A_v\): a \emph{planar tree-cut expansion} (valid on embedded square charts) and a \emph{toroidal kernel classification} proving that on every compatible torus \(L = 3(n+3) \ge 9\),
\begin{equation}\label{eq:torus-kernel}
  \ker F\big|_{N > q} = \{0\}, \qquad \ker F\big|_{N = q} = \cC_L = \linspan\{\Omega_0,\Omega_1,\Omega_2\}.
\end{equation}
The kagome lattice is the line graph of the honeycomb lattice. For the role of line graphs in flat-band ferromagnetism in the fermionic Hubbard model, see Mielke~\cite{mielke1991}. For bosons, the planar cycle expansion of Motruk and Mielke~\cite{motruk2012} provides a useful point of comparison. On the torus, the hexagon modes obey one linear relation and two noncontractible loops complete the one-particle space at the flat-band energy~\cite{zhitomirsky2005,bergman2008}. For the many-magnon counting problem, see the periodic clusters in~\cite{schnack2020} and the open clusters in~\cite{honecker2020}. We derive the expansion below for both geometries and eliminate the winding degrees of freedom only for \(N\ge q\).

\subsection{The integer-metric tree-cut lemma}\label{subsec:tree-lemma}

Let \(X\) be a finite set with a fixed root \(o\in X\). Represent a homogeneous degree-\(k\) symmetric tensor (equivalently, a homogeneous polynomial of degree \(k\) over \(\C\) in commuting indeterminates indexed by \(X\)) by a function \(P\) on multisets of size \(k\) in \(X\) (interpreted as Taylor derivatives at the origin). For each \(i\in X\), the directional derivative \(D_i\) adds one copy of \(i\) to the multiset index, so \(D_i\) and \(D_j\) commute and multiset evaluation recovers all coefficients of \(P\).

Let \(d : X\times X \to \Nat\) be an integer-valued pseudometric on \(X\) (satisfying \(d(i,i)=0\), \(d(i,j)=d(j,i)\), and the triangle inequality). Consider the finite-dimensional subspace
\begin{equation}\label{eq:Lkd}
  \mathcal L_k(X,o,d) = \bigl\{P \text{ homogeneous of degree } k : D_o P = 0 \text{ and } (D_i - D_j)^{d(i,j)+1} P = 0\;\forall i,j\in X\bigr\}.
\end{equation}
Notice that if \(D_u^{a+1} P = 0\) and \(D_v^{b+1} P = 0\), the binomial expansion of \((D_u+D_v)^{a+b+1}\) gives \(D_{u+v}^{a+b+1} P = 0\); thus any collection of pairwise degree bounds automatically propagates to its shortest-path pseudometric, and points at distance \(0\) from one another may be quotiented out (since \((D_i - D_j)P = 0\) forces variables in the same equivalence class to appear only through their sum, while the class of \(o\) disappears).

A \emph{tree-cut realization} of size \(k\) for \((X,o,d)\) consists of a finite set of \(k\) cut labels \(E\) and a path assignment \(p : X \to 2^E\) such that the sets \(p(i)\) are the edge sets of root-to-vertex paths in a single rooted tree with edge set \(E\) (in particular, \(p(o) = \emptyset\) and the intersection of any two paths is a common prefix from the root) and the tree distance obeys
\begin{equation}\label{eq:tree-lip}
  \abs{p(i)\mathbin{\triangle} p(j)} \le d(i,j) \qquad (\forall i,j\in X).
\end{equation}
Each cut label \(b\in E\) defines a linear form \(y_b = \sum_{i : b\in p(i)} x_i\), and the associated \emph{tree-cut product} is the homogeneous degree-\(k\) polynomial \(Q_{p,E} = \prod_{b\in E} y_b\). Because \((D_i - D_j) y_b = \mathbf 1_{b\in p(i)} - \mathbf 1_{b\in p(j)}\) vanishes outside \(p(i)\mathbin{\triangle} p(j)\), every \(Q_{p,E}\) lies in \(\mathcal L_k(X,o,d)\).

\begin{lemma}[Integer-metric tree-cut expansion]\label{lem:tree}
For every finite set \(X\) with root \(o\in X\), every integer pseudometric \(d\) on \(X\), and every \(k\in\Nat\), the space \(\mathcal L_k(X,o,d)\) is spanned by tree-cut products \(Q_{p,E}\) with \(\abs{E}=k\) satisfying~\eqref{eq:tree-lip}.
\end{lemma}

\begin{proof}
We induct on \(k\). For \(k=0\), the empty product \(E=\emptyset\) spans \(\C\). Suppose \(k>0\) and \(P\in\mathcal L_k(X,o,d)\) is nonzero. Quotienting out distance-zero pairs if necessary, we may assume \(d\) is a metric (\(d(i,j)=0\iff i=j\)). Pick a subset \(S\subseteq X\setminus\{o\}\) of \emph{minimal} cardinality such that the coordinate restriction \(P|_S\) (setting \(x_j=0\) for all \(j\notin S\)) is nonzero. Because \(P\) is nonzero and \(D_o P=0\), \(S\) is nonempty and \(\abs{S}\le k\).

By minimality of \(S\), every monomial appearing in \(P|_S\) is divisible by every variable \(x_i\) (\(i\in S\)), so
\begin{equation}\label{eq:factor-S}
  P|_S = \Bigl(\prod_{i\in S} x_i\Bigr) R(x_S),
\end{equation}
where \(R\) has degree \(k - \abs{S}\). For any distinct \(s,t\in S\), the prefactor \(\prod_{i\in S} x_i\) has degree exactly \(2\) along \(D_s - D_t\) and degree \(1\) along \(D_s - D_o\) (which acts as \(D_s\) on this restriction). Since polynomial rings over \(\C\) are integral domains, the remaining factor \(R\) satisfies degree bounds \(d'(s,t) = d(s,t) - 2\) for \(s\neq t\in S\) and \(d'(s,o) = d(s,o) - 1\) for \(s\in S\); in particular, \(d(s,t)\ge 2\) and \(d(s,o)\ge 1\). Taking the shortest-path pseudometric \(\bar d_S\) on \(S\cup\{o\}\) induced by \(d'\) and applying the induction hypothesis at degree \(k-\abs{S}\), \(R\) is a linear combination of tree-cut products \(Q_{p',E'}\) on \((S\cup\{o\},o,\bar d_S)\) with \(\abs{E'} = k - \abs{S}\).

For each summand \((p',E')\), attach \(\abs{S}\) fresh leaf labels \(\{b_s : s\in S\}\) disjoint from \(E'\), set \(E = E'\cup\{b_s : s\in S\}\) (so \(\abs{E}=k\)), and define \(p(o)=\emptyset\) and \(p(s) = p'(s)\cup\{b_s\}\) for \(s\in S\). Then the enlarged path family still forms a single rooted tree, \(\abs{p(s)\mathbin{\triangle} p(t)} = \abs{p'(s)\mathbin{\triangle} p'(t)} + 2 \le d(s,t)\), \(\abs{p(s)} = \abs{p'(s)} + 1 \le d(s,o)\), and the new leaf factor is \(x_s\), reproducing~\eqref{eq:factor-S} on \(S\).

We now extend \(p\) one vertex at a time to all \(v\in X\setminus(S\cup\{o\})\) while preserving the rooted-tree prefix structure and never assigning a new leaf \(b_s\) to any added point. Suppose \(p\) has already been extended to \(U\supseteq S\cup\{o\}\) obeying~\eqref{eq:tree-lip} on \(U\) with \(b_s\notin p(u)\) for all \(u\in U\setminus\{s\}\). Given \(v\notin U\), choose \(i^*\in U\) maximizing the nonnegative integer \(\max(0,\;\abs{p(i)} - d(v,i))\), and let \(p(v)\) be the initial prefix of \(p(i^*)\) of length \(m = \max(0,\;\abs{p(i^*)} - d(v,i^*))\) along the rooted tree from \(o\). Since \(p(v)\) is an initial prefix of an existing root-to-vertex path, the tree structure is preserved. Because \(d(v,s)\ge 1\) for every \(s\in S\) (as \(d\) is a metric and \(v\notin S\)), whenever \(i^*=s\in S\) we have \(m \le \abs{p(s)}-1\), so the terminal leaf \(b_s\) is strictly omitted from \(p(v)\). To verify~\eqref{eq:tree-lip} for any \(j\in U\), distinguish two cases:
\begin{itemize}
  \item If \(p(v)\) is a prefix of \(p(j)\), then \(\abs{p(v)\mathbin{\triangle} p(j)} = \abs{p(j)} - m \le \abs{p(j)} - (\abs{p(j)} - d(v,j)) = d(v,j)\) by the maximality of \(i^*\).
  \item Otherwise, by the rooted-tree structure, the longest common prefix of \(p(v)\) and \(p(j)\) is also the longest common prefix of \(p(i^*)\) and \(p(j)\) (say of length \(r < m\)). Then \(\abs{p(i^*)} - d(v,i^*) = m > 0\), and by~\eqref{eq:tree-lip} on \(U\), \(\abs{p(i^*)} + \abs{p(j)} - 2r = \abs{p(i^*)\mathbin{\triangle} p(j)} \le d(i^*,j) \le d(v,i^*) + d(v,j)\), which rearranges directly to \(\abs{p(v)\mathbin{\triangle} p(j)} = m + \abs{p(j)} - 2r \le d(v,j)\).
\end{itemize}
Since no added vertex receives any leaf \(b_s\), every extended product retains the exact factor \(\prod_{s\in S} x_s\) when restricted to \(S\), and vanishes on every subset \(T\) that does not contain \(S\). Subtracting the corresponding linear combination of extended products from \(P\) annihilates \(P|_S\) without reintroducing any previously eliminated support \(T\) of size \(\le \abs{S}\). Repeating over the finitely many subsets \(S\subseteq X\setminus\{o\}\) in nondecreasing order of cardinality reduces \(P\) to \(0\).
\end{proof}

\subsection{Planar chart incidence kernel and packed cuts}\label{subsec:planar-kernel}

Consider an embedded square chart \(W\) of faces \(w_{ij} = z + (i,-j)\) (\(0\le i,j \le m < L\), with \(m=4M\) in Section~\ref{sec:packing}), carrying cell triangles \((w_{ij},\mathrm{false}), (w_{i,j+1},\mathrm{true})\) and chart edges \((w_{ij},0),(w_{ij},1),(w_{i+1,j+1},2)\) (\(0\le i,j < m\)). Suppose \(\psi\in\cH_L\) satisfies \(A_v\psi = 0\) for every chart triangle \(v\). Fix any configuration \(s\subseteq\cS_L\) with \(\psi(s)\neq 0\), and let \(t\subseteq s\) be a subset of watched chart edges. Applying the annihilation product \(\prod_{e\in s\setminus t} b_e\) to \(\psi\) and extracting the \(\abs{t}\)-particle component produces a vector \(\phi\) supported on \(\abs{t}\)-particle configurations with \(\phi(t) = \psi(s) \neq 0\). Because all annihilators \(b_e\) commute and each \(A_v\) lowers the particle number by \(1\) (\(A_v\Pi_j = \Pi_{j-1}A_v\)), the local equations \(A_v\phi = 0\) survive both operations on every chart triangle \(v\).

Map \(\phi\) to a square-free homogeneous degree-\(\abs{t}\) symmetric tensor \(P_\phi\) in site variables by setting \(P_\phi(u) = \phi(u)\) on square-free sets \(u\) of size \(\abs{t}\) and \(0\) on repeated sites. Then \(D_e^2 P_\phi = 0\) for every site \(e\), and \(\sum_{i\in\Z/3\Z} D_{\operatorname{tri}(v,i)} P_\phi = 0\) for every chart triangle \(v\). Let \(T_x\) be the sum of signed edge derivatives along the coordinate path in \(W\) from the chart corner \(o=w_{00}\) to \(x\), with \(T_o=0\); on every chart edge \(e\), the two triangle relations in each traversed cell yield \((T_{\operatorname{tip}(e)} - T_{e_1})P_\phi = D_e P_\phi\). Form the face tensor \(Q\) on \(W\) by evaluating \(P_\phi\) in the directions \(T_x\). Then \(Q\in\mathcal L_{\abs{t}}(W,o,d)\), where \(d\) is the chart graph distance (at most \(1\) across every chart edge), and commutativity yields the exact recovery identity
\begin{equation}\label{eq:chart-recover}
  \Bigl[\prod_{e\in t}\bigl(\partial_{\operatorname{tip}(e)} - \partial_{e_1}\bigr) Q\Bigr](0) = \phi(t) \neq 0.
\end{equation}
Expanding the face tensor \(Q\) by Lemma~\ref{lem:tree} into tree-cut products \(Q_{p,E}\) with \(\abs{E}=\abs{t}\), at least one summand contributes a nonzero value to~\eqref{eq:chart-recover}. By the product rule, that summand pairs the watched edges \(t\) bijectively with the cut factors \(E\), and the unit-distance bound \(\abs{p(x)\mathbin{\triangle} p(y)}\le 1\) makes those \(\abs{t}\) cuts pairwise edge-disjoint on the chart (the predicate \code{Packed} in \code{Kagome/IncidenceKernel.lean}); crossings outside the chart are permitted and never cause obstruction.

\subsection{Periodic winding encoding and elimination for \(k\ge q\)}\label{subsec:winding}

On the full periodic torus \(\Lambda_L\) (\(L=3(n+3)\ge 9\)), a closed triangle curl need not integrate to a single-valued face potential: two global winding periods survive. To keep track of them rigorously, we enlarge the label set to \(\widetilde X = \Lambda_L \sqcup \{\omega_1,\omega_2\}\), adjoining two winding variables with directional derivatives \(W_1, W_2\). Every oriented site \(e=(x,i)\in\cS_L\) lifts to a signed linear combination
\begin{equation}\label{eq:winding-lift}
  a_e = e_{\operatorname{tip}(e)} - e_x + \chi_1(e)\,W_1 + \chi_2(e)\,W_2,
\end{equation}
where \(\chi_1(e),\chi_2(e)\in\{-1,0,1\}\) record the boundary wraparound of \(x\mapsto x+d_i\) across the fundamental domain \([0,L)^2\) (equivalently, after a linear change of coordinates, distributed uniformly per step as in \code{Kagome/IncidenceKernel.lean}). Around every elementary triangle \(v\), the three edge lifts sum identically to \(0\), and the \(L^2 + 1\) coordinates (faces modulo root \(o=(0,0)\), plus \(\omega_1,\omega_2\)) match the exact kernel dimension \(3L^2 - 2L^2 + 1\) of the honeycomb incidence matrix. Thus every \(k\)-particle vector \(\psi\in\ker F\) is uniquely encoded by a homogeneous degree-\(k\) symmetric tensor \(P\) on \(\widetilde X\) with \(D_o P = 0\) and \(D_{a_e}^2 P = 0\) for all \(e\in\cS_L\).

Write the three periodic winding increments along directions \(d_0,d_1,d_2\) as \(X = W_1\), \(Y = -W_2\), and \(Z = -W_1 + W_2 = -X-Y\) (each corresponding to traversing a closed coordinate loop of length \(L\) around the torus).

\begin{proposition}[Elimination of periodic winding for \(k\ge q\)]\label{prop:no-winding}
Let \(L = 3(n+3) \ge 9\) and \(k \ge q = L^2/3\). Every encoded tensor \(P\) of a \(k\)-particle state in \(\ker F\) is spanned by pure face tree-cut products (with zero winding degree).
\end{proposition}

\begin{proof}
Suppose \(P\neq 0\) is encoded on \(\widetilde X\). Choose a minimal subset \(S\subseteq\Lambda_L\setminus\{o\}\) of face coordinates such that restricting face variables to \(S\) while \emph{keeping both winding variables \(\omega_1,\omega_2\) free} yields a nonzero tensor \(P|_S\). Put \(s = \abs{S}\). By minimality, \(P|_S = (\prod_{x\in S} x)\,R\), where \(R\) has total degree \(k-s\). Let \(p\ge 0\) be the highest total winding degree (in \(\omega_1,\omega_2\)) present in \(R\), and let \(a,b,c\ge 0\) be the highest directional degrees of \(R\) along the three winding increments \(X, Y, -X-Y\).

We combine four exact integer inequalities for \((L,k,s,p,a,b,c)\):

\emph{Step 1: Independence of \(S\) and forced-factor reduction.}
Along any dual walk on the torus between two \emph{distinct} faces \(x,y\in S\cup\{o\}\), the prefactor \(\prod_{z\in S} z\) has directional degree equal to the number of endpoints in \(S\) (either \(2\) if \(x,y\in S\), or \(1\) if one endpoint is \(o\)). Hence \(R\) obeys a walk-length degree bound reduced by \(2\) between distinct points of \(S\) (in particular, no two faces of \(S\) are adjacent, so \(S\) is an independent set of faces) and by \(1\) to \(o\), while pure closed-loop walks with identical start and end points retain their full walk length.

\emph{Step 2: Winding-direction degree inequality.}
A length-\(L\) straight loop in each direction \(d_0,d_1,d_2\) yields \(a,b,c\le L\). Viewing the homogeneous degree-\(p\) top winding part of \(R\) as a binary form in \((X,Y)\) over the face-variable field, if its directional degree along \(X\) (respectively \(Y\), \(-X-Y\)) is at most \(a\) (respectively \(b,c\)), then the dual linear form vanishing on that direction divides it at least \(p-a\) (respectively \(p-b\), \(p-c\)) times. Because those three linear forms are pairwise non-proportional, \((p-a)+(p-b)+(p-c)\le p\), i.e.,
\begin{equation}\label{eq:wind-2p}
  2p \le a + b + c.
\end{equation}

\emph{Step 3: One-sided detoured parallel-line estimate.}
Fix an axis \(d_i\) (\(i\in\Z/3\Z\)) with winding degree \(x\in\{a,b,c\}\). The torus partitions into \(L\) parallel closed lines \(\ell\) of length \(L\) in direction \(d_i\). For each edge \((u,u+d_i)\) along \(\ell\), fix the single-side detour vertex \(b_i(u) = u - d_{i+2}\) (which forms an elementary triangle with \(u\) and \(u+d_i\) since \(d_0+d_1+d_2=0\)). Whenever \(b_i(u)\in S\), replace the step \((u,u+d_i)\) by the two-step detour \(u \to b_i(u) \to u+d_i\) (by independence of \(S\), neither \(u\) nor \(u+d_i\) lies in \(S\)). Let \(A_\ell\) be the number of faces of \(S\) on \(\ell\), let \(B_\ell\) be the number of detour vertices \(b_i(u)\) in \(S\) along \(\ell\), and set \(H_\ell = A_\ell + B_\ell\) and \(T_\ell = L + B_\ell\) (the total length of the detoured loop, which has the same winding as \(\ell\) and visits \(H_\ell\) distinct faces of \(S\)).
\begin{itemize}
  \item If \(H_\ell \ge 2\), splitting the loop between consecutive visits to \(S\) subtracts \(2\) per segment by Step~1, yielding \(x + 2H_\ell \le T_\ell\).
  \item If \(x \ge L - 1\), then \(x + 2H_\ell \le L + B_\ell\) cannot hold with \(H_\ell \ge 2\) (as \(2H_\ell - B_\ell = 2A_\ell + B_\ell \ge 2\) whenever \(H_\ell \ge 2\)), so every line has \(H_\ell \le 1\). Because each face of \(S\) appears once on its own line and once as a detour vertex of the adjacent parallel line, \(\sum_\ell H_\ell = 2s\), forcing \(2s \le L\).
  \item If \(x \le L - 2\), then \(x + 2H_\ell \le T_\ell\) holds even when \(H_\ell \le 1\) (since \(2H_\ell - B_\ell \le 2\)). Summing over all \(L\) lines using \(\sum_\ell H_\ell = 2s\) and \(\sum_\ell T_\ell = L^2 + s\) yields \(Lx + 4s \le L^2 + s\), i.e., \(Lx + 3s \le L^2\).
\end{itemize}
Applying this to all three directions yields the dichotomy
\begin{equation}\label{eq:wind-dichotomy}
  2s \le L \qquad\text{or}\qquad
  \bigl(La + 3s \le L^2,\; Lb + 3s \le L^2,\; Lc + 3s \le L^2\bigr).
\end{equation}

\emph{Step 4: Boundary-length budget on the leading face term.}
Extract a nonzero top-winding monomial coefficient \(D(x_S)\) of \(R\), of face degree \(m = k - s - p\). Because derivatives along face walks do not increase winding degree, in top winding degree \(p\) only their endpoint face differences contribute, so \(D\) satisfies the reduced face-distance bounds on \(S\cup\{o\}\). Applying Lemma~\ref{lem:tree} to \(D\), choosing a nonzero tree-cut summand, reattaching one leaf per \(x\in S\), and extending the rooted-tree path map \(p\) to all of \(\Lambda_L\) yields a tree-cut realization with \(s+m = k-p\) cuts whose boundaries are mutually vertex-disjoint closed curves on the honeycomb graph (total boundary length \(\le 2L^2\)). Every periodic line of length \(L\) in each of the three directions either crosses a nontrivial cut at least twice or lies entirely on one side. If some direction has monochromatic lines on both sides of the cut, then every line in the other two directions crosses the cut at least twice, giving perimeter at least \(4L \ge 36\). Otherwise, each of the three directions has at least one mixed line (giving perimeter at least \(6\)), and if both sides contain a radius-\(1\) ball of faces, then each direction has at least three mixed lines, forcing perimeter at least \(18\).

For any non-leaf cut, each marked face \(x\in S\) and all of its neighbors lie on the same side of the cut because the private leaf of \(x\) already crosses every edge incident to \(x\). Every non-leaf cut lies on the root-to-vertex path of at least one marked face, so its far side always contains a radius-\(1\) ball. Consequently, a non-leaf cut of perimeter below \(18\) must have every marked face on its far side and must cross an edge incident to the root \(o\) (so that the root side contains no radius-\(1\) ball). By the rooted-tree common-prefix property and the unit-step bound across edges incident to \(o\), at most \emph{one} non-leaf cut can have this property. Summing boundary lengths over the \(s\) leaf cuts (perimeter \(6\)), at most one exceptional non-leaf cut (perimeter \(\ge 6\)), and all remaining non-leaf cuts (perimeter \(\ge 18\)) gives
\begin{equation}\label{eq:wind-budget}
  6s + 6 + 18(k - p - s - 1) \le 2L^2
  \quad\Longleftrightarrow\quad
  18(k - p) \le 2L^2 + 12s + 12.
\end{equation}
Since \(3k \ge 3q = L^2\),~\eqref{eq:wind-budget} yields \(2L^2 \le 6s + 6 + 9p\).

Now check that~\eqref{eq:wind-2p}--\eqref{eq:wind-budget} together with \(a,b,c\le L\) and \(L\ge 9\) force \(p=0\):
\begin{itemize}
  \item If \(2s \le L\), then \(2p \le 3L\) and \(2L^2 \le 3L + 6 + \tfrac{27}{2}L\), i.e., \(4L^2 \le 33L + 12\), impossible for \(L\ge 9\) (since \(4\cdot 81 = 324 > 309\)).
  \item If \(Lx + 3s \le L^2\) for \(x\in\{a,b,c\}\), then~\eqref{eq:wind-2p} implies \(\max(a,b,c) \ge \lceil 2p/3\rceil\), so \(L\lceil 2p/3\rceil + 3s \le L^2\) and hence \(6s \le 2L^2 - 2L\lceil 2p/3\rceil\). Substituting into \(2L^2 \le 6s + 6 + 9p\) gives \(2L\lceil 2p/3\rceil \le 6 + 9p\). For \(p=1\) this requires \(2L \le 15\); for \(p=2\), \(4L \le 24\); and for \(p\ge 3\), \(\tfrac{4}{3}Lp \le 6 + 9p\) gives \((4L - 27)p \le 18\), hence \(4L - 27 \le 6\) and \(L\le 8\). Every case contradicts \(L\ge 9\).
\end{itemize}
Hence \(p=0\). Lifting the pure face tree-cut expansion of \(P|_S\) to \(\widetilde X\) (ignoring winding variables) and subtracting it from \(P\) eliminates \(P|_S\) without disturbing smaller or equal-size supports. Iterating over all minimal \(S\) exhausts \(P\) as a linear combination of pure face tree-cut products.
\end{proof}

\begin{theorem}[Toroidal saturation kernel at and above close packing]\label{thm:torus-kernel}
For every \(n\in\Nat\) (\(L = 3(n+3)\ge 9\)):
\begin{enumerate}
  \item If \(k > q\) and \(\psi\in\cH_L\) satisfies \(N\psi = k\psi\) and \(A_v\psi = 0\) for all \(v\in\cV_L\), then \(\psi = 0\).
  \item A vector \(\psi\in\cH_L\) belongs to \(\cC_L\) if and only if \(N\psi = q\psi\) and \(A_v\psi = 0\) for all \(v\in\cV_L\).
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:no-winding}, for any \(k\ge q\), the encoded tensor \(P\) of \(\psi\) is a linear combination of pure face tree-cut products with \(k\) cuts. Every nontrivial cut on \(\Lambda_L\) has boundary length at least \(6\), and the \(k\) cut boundaries are pairwise disjoint subsets of the \(2L^2 = 6q\) elementary triangles, forcing \(6k \le 6q\), i.e., \(k \le q\). This immediately proves~(1).

For \(k = q\), equality \(6q = 2L^2\) forces every cut in every nonzero tree-cut product to have boundary length exactly \(6\), so that the \(q\) cut boundaries collectively partition all \(2L^2\) elementary triangles. At perimeter \(6\) (with \(L\ge 9\)), no monochromatic opposite lines can exist, so in each of the three directions one side of the cut is confined to a single mixed line; by the pigeonhole principle, two directions confine the same side, whose intersection is a single face \(x\in\Lambda_L\). Hence every cut of perimeter \(6\) is a single face \(x\) or its complement \(\Lambda_L\setminus\{x\}\), and after decoding to site variables the cut factor \(y_b\) becomes \(\pm\sum_{e\in\partial x}\sigma_x(e) z_e\), the alternating-sign single-hexagon magnon around \(x\). Each nonzero summand therefore corresponds to a set \(S\subseteq\Lambda_L\) of \(q\) pairwise non-adjacent faces whose \(6q\) incident triangles partition \(\cV_L\). Because every triangle \(v\in\cV_L\) contains exactly one face of \(S\), adjacent triangles sharing an edge \(e\) force opposite corners across \(e\) to have the same membership status in \(S\); propagating across the connected torus forces all faces of \(S\) to carry the same colour \(a\in\Z/3\Z\), hence \(S = \cP_a\). Reading back the square-free coefficients of the product over \(x\in\cP_a\) reproduces a scalar multiple of \(\widetilde\Omega_a\in\cC_L\). Conversely, every \(\psi\in\cC_L\) already satisfies \(N\psi = q\psi\) and \(A_v\psi = 0\) by Theorem~\ref{thm:crystal}.
\end{proof}

\section{Quantitative Close Packing}\label{sec:packing}

We now establish the first of the two master volume-independent quadratic inequalities~\eqref{eq:intro-pair}. Define the large-volume scale
\begin{equation}\label{eq:scales}
  M = 2^{120}, \qquad r_{\mathrm{def}} = 2^{20}, \qquad \eta = 2^{-72}, \qquad K_0 = 2^{2^{2^{256}}}, \qquad K = K_0^2.
\end{equation}
Our goal is to construct, for every \(n\in\Nat\) and every \(\psi\in\cC_L^\perp\), a nonnegative real quantity \(d\ge 0\) satisfying the \emph{particle--defect inequality}
\begin{equation}\label{eq:A1}
  \ev{N}{\psi} - q\norm{\psi}^2 + \eta d \le K\ev{F}{\psi}.
\end{equation}
We treat small tori (\(L\le 10M\)) via integrality of matrix entries, and large tori (\(L > 10M\)) via local classical tests, conditional two-colour probes, and weighted six-vertex close packing.

\subsection{Integral Hermitian spectral bound and small tori (\(L\le 10M\))}\label{subsec:small-tori}

\begin{lemma}[Smallest positive eigenvalue of an integral Hermitian matrix]\label{lem:integral-gap}
Let \(H\) be a positive-semidefinite linear operator on \(\cH_L\) supported on a subset \(T\subseteq\cS_L\) of cardinality \(m = \abs{T} \le 2^{252}\) (meaning \(H\) commutes with \(b_e,b_e^\dagger\) for all \(e\notin T\)). Suppose that in the occupation basis on \(T\), every matrix entry of \(H\) is an integer of absolute value at most \(B \le 2^{260}\). Then for every \(\psi\perp\ker H\),
\begin{equation}\label{eq:integral-lb}
  \ev{H}{\psi} \ge (1 + 2^m B)^{-2^m}\norm{\psi}^2 \ge K_0^{-1}\norm{\psi}^2.
\end{equation}
\end{lemma}

\begin{proof}
Freezing the exterior occupation configuration \(s_{\mathrm{ext}}\subseteq\cS_L\setminus T\) decomposes \(\cH_L\) into orthogonal blocks of dimension \(D = 2^m\) on which \(H\) acts by the same positive-semidefinite \(D\times D\) integral Hermitian matrix \(A\). Let \(\lambda_1,\dots,\lambda_r > 0\) be the strictly positive eigenvalues of \(A\) (counted with multiplicity, \(r\le D\)). The assertion is vacuous if \(r=0\); otherwise label the positive eigenvalues so that \(\lambda_r\) is the smallest. The coefficient of \(t^{D-r}\) in \(\det(tI - A)\) is \((-1)^r\prod_{j=1}^r\lambda_j\), which is a nonzero integer and hence has absolute value at least \(1\). By Gershgorin's bound, each eigenvalue satisfies \(\lambda_j \le D B = 2^m B < 1 + 2^m B\), so
\[
  \lambda_r \ge \prod_{j=1}^{r-1} \lambda_j^{-1} \ge (1 + 2^m B)^{-D}.
\]
With \(m\le 2^{252}\) and \(B\le 2^{260}\), we have \(1 + 2^m B \le 2^{2^{253}}\) and \((1+2^m B)^{2^m} \le 2^{2^{253}\cdot 2^{2^{252}}} \le 2^{2^{2^{256}}} = K_0\).
\end{proof}

When \(L\le 10M = 10\cdot 2^{120}\), the entire torus satisfies \(V = 3L^2 \le 300\cdot 2^{240} < 2^{252}\), and the global operator \(F = \sum_{v\in\cV_L} F_v\) has integral entries bounded by \(1 + 9\abs{\cV_L} \le 2^{260}\). Let \(\Pi_{<q}\), \(\Pi_{=q}\), \(\Pi_{>q}\) denote the orthogonal projections onto the sectors \(N<q\), \(N=q\), \(N>q\), and set \(d = \norm{\Pi_{<q}\psi}^2\). By Theorem~\ref{thm:torus-kernel}, \(\ker F\) is contained in \(\{N < q\}\oplus\cC_L\), so on \(\cC_L^\perp\) both \(\Pi_{>q}\psi\) and \(\Pi_{=q}\psi\) lie in \((\ker F)^\perp\). Lemma~\ref{lem:integral-gap} therefore yields
\[
  \norm{\Pi_{>q}\psi}^2 + \norm{\Pi_{=q}\psi}^2 \le K_0\ev{F}{\psi}.
\]
Since \(\ev{N}{\psi} - q\norm{\psi}^2 \le V\norm{\Pi_{>q}\psi}^2 - \norm{\Pi_{<q}\psi}^2\) and \(V < K_0\), we immediately obtain both~\eqref{eq:A1} (since \(V K_0 \le K_0^2 = K\) and \(\eta < 1\)) and the companion bound \(\norm{\psi}^2 = d + \norm{\Pi_{\ge q}\psi}^2 \le d + K_0\ev{F}{\psi} \le K(\ev{F}{\psi} + d)\) for every \(L \le 10M\).

\subsection{Local crystal tests and conditional two-colour probe contraction}\label{subsec:probes}

For the remainder of Section~\ref{sec:packing}, assume \(L > 10M\). Equip \(\Lambda_L\) with the periodic \(\ell^\infty\) distance \(\rho(x,y) = \max(\abs{x_1-y_1}_L,\abs{x_2-y_2}_L)\), where \(\abs{a}_L = \min(a\bmod L,\,(-a)\bmod L)\), and let \(B_r(x) = \{y\in\Lambda_L : \rho(x,y)\le r\}\). For any diagonal event \(E\subseteq 2^{\cS_L}\) and any unnormalized vector \(\psi\in\cH_L\), write \(w_\psi(E) = \sum_{s\in E}\abs{\psi(s)}^2\) for its unnormalized measurement weight.

A configuration \(s\subseteq\cS_L\) \emph{passes} the classical crystal test for colour \(a\) at face \(x\) (written \(\operatorname{Pass}_a(x;s)\)) if every occupied site in the six-edge star \(\partial x\) touches colour \(a\), and in addition \(\abs{s\cap\partial x} = 1\) whenever \(\operatorname{col}(x)=a\). Write:
\begin{itemize}
  \item \(\operatorname{Good}_a(x,r;s)\) if \(\operatorname{Pass}_a(y;s)\) holds for all \(y\in B_r(x)\);
  \item \(\operatorname{Bad}(x,r;s)\) if no colour \(a\in\Z/3\Z\) satisfies \(\operatorname{Good}_a(x,r;s)\).
\end{itemize}
For large tori, the defect functional in~\eqref{eq:A1} is the unnormalized expected defect count at radius \(r_{\mathrm{def}} = 2^{20}\):
\begin{equation}\label{eq:defect-def}
  D(\psi) = \sum_{x\in\Lambda_L} w_\psi\bigl(\operatorname{Bad}(x,r_{\mathrm{def}})\bigr).
\end{equation}

To control regions where two distinct colours \(a\neq b\) simultaneously pass, fix a face \(z\in\cP_a\) and consider the three candidate edges \(e_1,e_2,e_3\in\partial z\) that touch both \(a\) and \(b\) (\(\operatorname{Common}_{a,b}(e)\)). For each \(i\in\{1,2,3\}\), choose one elementary triangle \(v_i\) incident to \(e_i\). Following \code{Kagome/Patches.lean}, define the local two-colour \emph{probe event} \(\operatorname{Probe}_{a,b}(z)\) to hold on \(s\) if \(s\cap\partial z \neq \emptyset\) and every occupied edge \(e\in s\) with \(\rho(z,e_1)\le 2\) satisfies \(\operatorname{Common}_{a,b}(e)\). Notice that whenever both colours \(a\) and \(b\) pass on \(B_2(z)\), \(\operatorname{Probe}_{a,b}(z)\) holds automatically, and on every \(s\in\operatorname{Probe}_{a,b}(z)\) the other two edges of each pivot triangle \(v_i\) are not common to \((a,b)\) and are therefore empty.

\begin{lemma}[Conditional local probe contraction]\label{lem:probe}
Let \(a\neq b\), \(z\in\cP_a\), and let \(Y\) be any diagonal event depending only on sites \(e\) with \(\rho(z,e_1) > 2\) (hence blind to \(\operatorname{Probe}_{a,b}(z)\) and its three triangles \(v_1,v_2,v_3\)). Then for every vector \(\psi\in\cH_L\) (with no normalization or independence hypothesis),
\begin{equation}\label{eq:probe-contraction}
  w_\psi\bigl(\operatorname{Probe}_{a,b}(z)\cap Y\bigr)
  \le \alpha\,w_\psi(Y) + \sum_{i=1}^3 \ev{F_{v_i}}{\mathbf 1_Y\psi},
  \qquad \alpha = \frac{18}{19}.
\end{equation}
\end{lemma}

\begin{proof}
Since \(Y\) is supported outside the triangles \(v_1,v_2,v_3\), \(\mathbf 1_Y\) commutes with \(A_{v_i}\) and we may replace \(\psi\) by \(\phi = \mathbf 1_Y\psi\). For each configuration \(s\in\operatorname{Probe}_{a,b}(z)\), select an occupied candidate edge \(e_i\in s\cap\{e_1,e_2,e_3\}\), and let \(f_1,f_2\) be the other two (empty) edges of \(v_i\). Writing \(s_0 = s\setminus\{e_i\}\), we have
\[
  \phi(s) = (A_{v_i}\phi)(s_0) - \phi(s_0\cup\{f_1\}) - \phi(s_0\cup\{f_2\}).
\]
By Cauchy--Schwarz, \(\abs{\phi(s)}^2 \le 3\abs{(A_{v_i}\phi)(s_0)}^2 + 3\abs{\phi(s_0\cup\{f_1\})}^2 + 3\abs{\phi(s_0\cup\{f_2\})}^2\). Each shifted configuration \(s' = s_0\cup\{f_j\}\) (\(j=1,2\)) violates \(\operatorname{Probe}_{a,b}(z)\) (since \(f_j\) has \(\rho(z,(f_j)_1)\le 2\) and is not common to \(a,b\)), and each \(s'\notin\operatorname{Probe}_{a,b}(z)\) has at most \(3\times 2 = 6\) preimages \(s\) across the three stations \(v_1,v_2,v_3\). Summing over \(s\in\operatorname{Probe}_{a,b}(z)\) gives
\[
  w_\phi(\operatorname{Probe}_{a,b}(z))
  \le 3\sum_{i=1}^3 \norm{A_{v_i}\phi}^2 + 18\bigl(\norm{\phi}^2 - w_\phi(\operatorname{Probe}_{a,b}(z))\bigr).
\]
Adding \(18\,w_\phi(\operatorname{Probe}_{a,b}(z))\) to both sides and dividing by \(19\) yields~\eqref{eq:probe-contraction} (using \(3/19 \le 1\)).
\end{proof}

Define the \emph{maximal-radius colour choice} \(\operatorname{win}(x;s)\in\Z/3\Z\) at each face \(x\in\Lambda_L\) to be the colour maximizing the passing radius \(\operatorname{rat}(x,a;s) = \min\{\rho(x,y) : \neg\operatorname{Pass}_a(y;s)\}\) (setting \(\operatorname{rat}(x,a;s) = L+1\) if \(a\) passes everywhere, and breaking ties by a fixed global colour order). To bound radius-switching ambiguities uniformly in volume, introduce the reach cutoff \(\mathrm{reach} = 8M\) and, for ordered distinct colours \(a\neq b\) and integer radius \(t\) in \(2^{19} \le t \le \lfloor L/2\rfloor\), define the ring-test event \(R_{a,b}(x;t)\) to hold on \(s\) if:
\begin{enumerate}
  \item both \(a\) and \(b\) pass at every face \(z\) with \(\rho(x,z) < t\);
  \item colour \(a\) fails at some face \(y\) with \(\rho(x,y) = t\);
  \item colour \(b\) fails at some face \(z\) with \(t \le \rho(x,z) \le t + 8M\).
\end{enumerate}
Define the \emph{jump event} \(\operatorname{Jump}(x;s)\) to hold if \(R_{a,b}(x;t)\) holds for some ordered pair \(a\neq b\) and some integer \(t\in[2^{19},\lfloor L/2\rfloor]\), and set \(J(\psi) = \sum_{x\in\Lambda_L} w_\psi(\operatorname{Jump}(x))\).

For each \(x,a,j\), fix a probe centre \(z_j\in\cP_a\) within distance \(1\) of \(x+(16j,0)\), and for each \(b\neq a\) choose its three pivot triangles independently of \(t\). For each admissible \(t\), set \(m = \lfloor t/16\rfloor - 1\) and let \(E_j(x;t)\) (\(0\le j\le m\)) be the event retaining the outer passing annulus \(\max(0,16j-4)\le \rho(x,\cdot) < t\) together with both exterior failure conditions~(2) and~(3) (so \(E_0(x;t) = R_{a,b}(x;t)\)). For each \(j<m\), \(E_j(x;t)\) implies both \(\operatorname{Probe}_{a,b}(z_j)\) and \(E_{j+1}(x;t)\), while \(E_{j+1}(x;t)\) depends only on sites with \(\rho(z_j,e_1)>2\); hence Lemma~\ref{lem:probe} gives
\[
  w_\psi\bigl(E_j(x;t)\bigr) \le \alpha\,w_\psi\bigl(E_{j+1}(x;t)\bigr) + \sum_{i=1}^3 w_{A_{v_{j,i}}\psi}\bigl(E_{j+1}(x;t)\bigr).
\]
For fixed \(x\) and \(j\), condition~(2) pins the exact first failure radius of \(a\) in the retained annulus, so the events \(\{E_{j+1}(x;t)\}_t\) are pairwise disjoint across \(t\). Moreover, each station triangle \(v_{j,i}\) lies within \(\ell^\infty\) distance \(3\) of the translated centre \(x+(16j,0)\), so summing over \(x\in\Lambda_L\) and \(t\) bounds each stage-\(j\) error by \(3\cdot 49\ev{F}{\psi}\); iterating \(j=0,\dots,m-1\) produces the geometric series \(3\cdot 49\sum_{j\ge 0}\alpha^j\ev{F}{\psi} = 2793\ev{F}{\psi}\).

At the terminal stage \(j=m\), the outer annulus still excludes the third colour while conditions~(2) and~(3) exclude \(a\) and \(b\), forcing \(E_m(x;t)\subseteq\operatorname{Bad}(x,t+8M)\). Because finite failure radii are \(1\)-Lipschitz, away from defects and jumps the winner is constant across steps of distance at most \(10\); propagating across \(B_{t+8M}(x)\) bounds the summed terminal weight by \(f(t)(D(\psi)+J(\psi))\) with \(f(t) = (2(t+8M)+1)^2\). Writing \(\beta = 511/512\) and \(\lambda = 1023/1024\), we have \(\alpha\le\beta^{16}\), \(\alpha^m\le 2\beta^t\), \(f(0)\le 2^{250}\), \(\beta f(t+1)/f(t)\le\lambda\), and \(\lambda^{1024}\le 1/2\), so \(\sum_{t\ge 2^{19}}\alpha^m f(t) \le 2^{251}\lambda^{2^{19}}/(1-\lambda)\le 2^{-220}\). Thus, for every ordered pair \(a\neq b\) (\code{Kagome/Counting.lean}),
\begin{equation}\label{eq:pair-total}
  \sum_{x\in\Lambda_L}\sum_{t=2^{19}}^{\lfloor L/2\rfloor} w_\psi\bigl(R_{a,b}(x;t)\bigr)
  \le 2^{-220}\bigl(D(\psi) + J(\psi)\bigr) + 2793\ev{F}{\psi}.
\end{equation}
Summing~\eqref{eq:pair-total} over the \(6\) ordered pairs \(a\neq b\) and absorbing \(6\cdot 2^{-220} J(\psi)\) on the left-hand side gives
\begin{equation}\label{eq:jumps-bound}
  J(\psi) \le 2^{-100} D(\psi) + 2^{30}\ev{F}{\psi}.
\end{equation}

\subsection{Quiet-shell six-vertex allocation and exponential pulse redistribution}\label{subsec:packing-proof}

To turn the planar chart expansion of Section~\ref{subsec:planar-kernel} into a quantitative particle-count inequality on a large torus (\(L>10M\)), fix any center \(u\in\Lambda_L\) and consider the embedded square chart \(B_{2M}(u)\) (which never wraps around the torus since \(L>10M\)). Let \(F^{(u)}\) be the sum of \(F_v\) over all triangles in this chart, and let \(s_u = \{e\in s : \rho(u,e_1)\le M+32\}\) be the set of watched occupied sites. A \emph{rigid six-vertex allocation} on \(s_u\) is a map \(A\) assigning to each \(e\in s_u\) a set \(A(e)\) of \(6\) distinct honeycomb vertices within \(\rho(e_1,v_1)\le 24\), pairwise disjoint across \(e\in s_u\), satisfying the rigidity alternative: for every \(e\in s_u\),
\begin{equation}\label{eq:rigid-alt}
  \bigl(\exists y\text{ incident to }e,\; A(e) = \operatorname{stars}(y)\bigr)
  \quad\text{or}\quad
  \bigl(\exists v\in\cV_L,\; \rho(e_1,v_1)\le 24\text{ and }v\notin\bigcup_{f\in s_u} A(f)\bigr),
\end{equation}
where \(\operatorname{stars}(y)\) denotes the \(6\) honeycomb vertices surrounding face \(y\).

By Section~\ref{subsec:planar-kernel}, every configuration \(s\) with nonzero amplitude in \(\ker F^{(u)}\) admits \(\abs{s_u}\) cuts crossing the edges of \(s_u\) that are pairwise edge-disjoint inside the chart. For each \(e\in s_u\) and its crossing cut \(b\) (the short-shell argument in \code{Kagome/Patches.lean}):
\begin{itemize}
  \item If the cut boundary \(B_b\) has at least \(7\) mixed triangles within distance \(24\) of \(e_1\), reserve \(6\) of them for \(A(e)\); at least one mixed triangle remains outside \(\bigcup_f A(f)\), supplying the vacant vertex in~\eqref{eq:rigid-alt}.
  \item If \(B_b\) has at most \(6\) mixed triangles within distance \(24\) of \(e_1\), then among \(7\) concentric disjoint square shells around \(e_1\) inside radius \(24\), at least one shell is completely \emph{quiet} (carries a constant side bit of the cut). Closing the cut across that quiet shell produces a global cut of length at most \(6\), which by the perimeter-\(6\) characterization forces \(B_b\) inside the shell to be the exact \(6\)-vertex star \(\operatorname{stars}(y)\) of a single face \(y\) incident to \(e\).
\end{itemize}
Consequently, every configuration with nonzero amplitude in \(\ker F^{(u)}\) admits a rigid six-vertex allocation on \(s_u\). Whenever every honeycomb vertex in an enlarged neighborhood \(B_{r_{\mathrm{def}}+128}(x)\) (for an interior face \(\rho(u,x)\le M/2\)) receives an allocation (zero vacancies),~\eqref{eq:rigid-alt} forces every local assignment to be an elementary hexagon star \(\operatorname{stars}(y)\), and colour propagation forces the allocated star centres in \(B_{r_{\mathrm{def}}}(x)\) to be precisely the faces of one colour \(a\), whence \(\neg\operatorname{Bad}(x,r_{\mathrm{def}};s)\). Contrapositively, every interior defect \(\operatorname{Bad}(x,r_{\mathrm{def}};s)\) exposes at least one vacant honeycomb vertex within distance \(r_{\mathrm{def}}+128\) of \(x\).

Let \(\operatorname{Blocked}(u;s)\) be the diagonal event that \(s\) admits no rigid six-vertex allocation on \(s_u\). Because \(\mathbf 1_{\operatorname{Blocked}(u)}\) annihilates \(\ker F^{(u)}\) and the chart has at most \(3(4M+3)^2 \le 2^{252}\) sites with integral matrix norm \(\le 2^{260}\), Lemma~\ref{lem:integral-gap} gives \(w_\psi(\operatorname{Blocked}(u)) \le K_0\ev{F^{(u)}}{\psi}\). Summing over all \(u\in\Lambda_L\) yields
\begin{equation}\label{eq:blocked-total}
  B(\psi) \coloneqq \sum_{u\in\Lambda_L} w_\psi\bigl(\operatorname{Blocked}(u)\bigr)
  \le K_0\cdot 2^{250}\ev{F}{\psi}.
\end{equation}

We now compare two deterministic particle-to-vertex redistributions on every configuration \(s\subseteq\cS_L\):
\begin{enumerate}
  \item \emph{Global winner redistribution:} each particle \(e\in s\) sends \(1\) unit to each of the \(6\) honeycomb vertices of \(\operatorname{owner}_{\operatorname{win}(e_1;s)}(e)\) (defined in Section~\ref{subsec:lattice}). Subtracting \(1\) per honeycomb vertex (there are \(6q\) vertices in total, \(2\) per face \(x\)) defines a local charge \(q_x(s)\le 150\) at each face \(x\in\Lambda_L\) satisfying the exact global identity
  \[
    \sum_{x\in\Lambda_L} q_x(s) = 6(\abs{s} - q),
  \]
  and \(q_x(s) = 0\) whenever both \(\neg\operatorname{Bad}(x,r_{\mathrm{def}};s)\) and \(\neg\operatorname{Jump}(x;s)\) hold (at a good, non-jumping face the winner agrees across all sending tails within distance \(2\), so each honeycomb vertex receives exactly one unit).
  \item \emph{Allocation redistribution (on unblocked charts):} each particle \(e\in s_u\) sends \(1\) unit to each of its \(6\) allocated vertices \(A(e)\). Because the sets \(A(e)\) are pairwise disjoint, every vertex receives either \(0\) or \(1\), so the net excess at vertex \(v\) is \(-\mathbf 1_{v\text{ vacant}} \le 0\).
\end{enumerate}

To control boundary cutoffs without introducing volume-proportional errors, introduce the compactly supported exponential pulse weight centered at \(u\in\Lambda_L\),
\begin{equation}\label{eq:pulse}
  \phi_u(x) = \mathbf 1_{\rho(u,x)\le M}\,(1-\varepsilon)^{\rho(u,x)}, \qquad \varepsilon = 2^{-100},
\end{equation}
with total mass \(Z = \sum_x \phi_u(x) \ge 1\). Say a window \(B_M(u)\) is \emph{active} (\(\operatorname{Active}(u;s)\)) if it contains at least one defect \(\operatorname{Bad}(x,r_{\mathrm{def}};s)\). For an active, unblocked window \(B_M(u)\), let \(C_u, D_u, J_u, H_u, I_u\) denote the \(\phi_u\)-weighted sums over \(B_M(u)\) of the local charge \(q_x\), defects \(\mathbf 1_{\operatorname{Bad}}\), jumps \(\mathbf 1_{\operatorname{Jump}}\), vacant vertices \(\mathbf 1_{v\text{ vacant}}\), and inner non-dense faces (faces in the inner half \(\rho(u,x)\le M/2\) whose \(B_{r_{\mathrm{def}}+128}(x)\) contains a vacancy), respectively. Writing \(G(e) = \operatorname{stars}(\operatorname{owner}_{\operatorname{win}(e_1;s)}(e))\) and \(\phi_u(S) = \sum_{v\in S}\phi_u(v_1)\), counting receipts over the two redistributions yields the exact identity
\[
  C_u + H_u = \sum_{e\in s_u}\bigl[\phi_u(G(e)) - \phi_u(A(e))\bigr].
\]
Crucially, volume-proportional terms cancel identically: at a dense inner tail \(x = e_1\) (\(\rho(u,x)\le M/2\)), rigidity forces \(A(e) = \operatorname{stars}(y)\) for a colour \(c=\operatorname{col}(y)\) passing on \(B_{r_{\mathrm{def}}}(x)\). Because the active window contains a defect within \(M + M/2 < 8M - r_{\mathrm{def}}\) of \(x\), both \(c\) and \(\operatorname{win}(x;s)\) must fail within radius \(8M\) of \(x\); if they differed, their first failures would trigger \(\operatorname{Jump}(x;s)\). Thus \(G(e) = A(e)\) on every dense, non-jumping inner tail, leaving zero contribution.

For every remaining inner tail \(x\) (sparse or jumping), \(\phi_u\) varies within distance \(24\) of \(x\) between \((1-24\varepsilon)\phi_u(x)\) and \((1+48\varepsilon)\phi_u(x)\), so \(\phi_u(G(e)) - \phi_u(A(e)) \le 6(48+24)\varepsilon\phi_u(x) \le 512\varepsilon\phi_u(x)\) per particle (at most \(3\) particles per tail, giving \(3\cdot 512 = 1536\)). For outer tails (including the watched fringe \(M < \rho(u,e_1)\le M+32\)), every positive receipt has distance plus \(24\) exceeding \(M/2\) and hence weight at most \(2^{-800}\), with at most \(2^{250}\) watched particles. Finally, each inner sparse face charges to a vacancy within \(r_{\mathrm{def}}+128\) at pulse ratio at most \(2\), and each vacancy has at most \(2^{45}\) such preimages. This yields the explicit window system
\begin{equation}\label{eq:pulse-system}
  I_u \le 2^{46} H_u, \qquad
  D_u \le I_u + 2^{250}\cdot 2^{-800}, \qquad
  C_u \le 1536\varepsilon(I_u + J_u) + 6\cdot 2^{250}\cdot 2^{-800} - H_u.
\end{equation}
Since \(16\eta\cdot 2^{46} + 1536\varepsilon\cdot 2^{46} < 1\) (with \(\eta = 2^{-72}\) and \(\varepsilon = 2^{-100}\)), eliminating \(H_u\) and \(I_u\) in~\eqref{eq:pulse-system} absorbs the vacancies and gives \(C_u + 16\eta D_u \le 200 J_u + 2^{-500}\) on every active unblocked window. Combining this with inactive windows (where \(D_u = 0\) and \(q_x\le 150\,\mathbf 1_{\operatorname{Jump}(x)}\)) and blocked windows (crude bound \(C_u + 16\eta D_u \le 2^{259}\)) yields, for every center \(u\in\Lambda_L\),
\[
  C_u + 16\eta D_u \le 200 J_u + 2^{-500}\mathbf 1_{\operatorname{Active}(u;s)} + 2^{259}\mathbf 1_{\operatorname{Blocked}(u;s)}.
\]
Every defect activates at most \((2M+1)^2 \le 2^{250}\) windows, so \(\sum_u \mathbf 1_{\operatorname{Active}(u;s)} \le 2^{250}\sum_x \mathbf 1_{\operatorname{Bad}(x,r_{\mathrm{def}};s)}\). Summing over all \(u\in\Lambda_L\), dividing by \(Z\ge 1\), and absorbing \(2^{-500}\cdot 2^{250} = 2^{-250} \le \eta\) into the defect term \(16\eta \to 15\eta\) produces the purely deterministic configurationwise inequality (\code{Kagome.Gap.deterministic}):
\begin{equation}\label{eq:det-packing}
  6(\abs{s} - q) + 15\eta\sum_{x\in\Lambda_L}\mathbf 1_{\operatorname{Bad}(x,r_{\mathrm{def}};s)}
  \le 200\sum_{x\in\Lambda_L}\mathbf 1_{\operatorname{Jump}(x;s)}
  + 2^{259}\sum_{u\in\Lambda_L}\mathbf 1_{\operatorname{Blocked}(u;s)}.
\end{equation}
Multiplying~\eqref{eq:det-packing} by \(\abs{\psi(s)}^2\), summing over all \(s\subseteq\cS_L\), and substituting~\eqref{eq:jumps-bound} and~\eqref{eq:blocked-total} yields
\[
  6\bigl(\ev{N}{\psi} - q\norm{\psi}^2\bigr) + 15\eta D(\psi)
  \le 200\bigl(2^{-100} D(\psi) + 2^{30}\ev{F}{\psi}\bigr) + 2^{259}\cdot 2^{250} K_0\ev{F}{\psi}.
\]
Since \(200\cdot 2^{-100} < 9\eta\) and \(200\cdot 2^{30} + 2^{509}K_0 \le 6K_0^2 = 6K\), dividing by \(6\) establishes the particle--defect inequality~\eqref{eq:A1} for every large torus \(L > 10M\) and every vector \(\psi\in\cH_L\) (with no normalization or orthogonality hypothesis).

\section{Uniform Spectral Gap}\label{sec:gap}

The particle--defect inequality~\eqref{eq:A1} alone does not rule out gapless neutral excitations at \(N=q\), where \(\ev{N-q}{\psi}=0\). We now establish the second master inequality~\eqref{eq:intro-pair} for large tori \(L > 10M\),
\begin{equation}\label{eq:A2}
  \norm{\psi}^2 \le K\bigl(\ev{F}{\psi} + D(\psi)\bigr) \qquad (\psi\in\cC_L^\perp),
\end{equation}
and combine~\eqref{eq:A1} and~\eqref{eq:A2} to prove Theorems~\ref{thm:uniform}, \ref{thm:heisenberg}, and~\ref{thm:neutral}.

\subsection{Maximal separated net and local crystal phase subspaces}\label{subsec:mesh}

Assume \(L > 10M\), and fix the patch scale \(R = 2^{16}\). Rather than tiling the torus by rectangles (which could introduce side-length divisibility constraints), select a maximal \(R\)-separated net \(C\subseteq\Lambda_L\): that is, \(\rho(x,y) > R\) for all distinct \(x,y\in C\), and every \(z\in\Lambda_L\) lies within \(\rho(z,y)\le R\) of some \(y\in C\). Assign each face \(z\in\Lambda_L\) to a nearest net center \(\operatorname{ctr}(z)\in C\). By the triangle inequality, every face \(y\) with \(\rho(\operatorname{ctr}(z),y) \le R/2\) satisfies \(\operatorname{ctr}(y) = \operatorname{ctr}(z)\).

For every face \(x\in\Lambda_L\), define its \emph{patch} \(V_x\subseteq\cS_L\) as the union of whole Voronoi cells whose centers lie within distance \(3R\) of \(x\):
\begin{equation}\label{eq:patch}
  V_x = \bigl\{e\in\cS_L : \rho(x,\operatorname{ctr}(e_1)) \le 3R\bigr\}.
\end{equation}
Then every patch obeys the uniform inclusions \(B_{2R}^{\mathrm{site}}(x) \subseteq V_x \subseteq B_{4R}^{\mathrm{site}}(x)\) (where \(B_r^{\mathrm{site}}(x) = \{e : \rho(x,e_1)\le r\}\)). Most importantly:
\begin{itemize}
  \item If \(V_x\cap V_y \neq \emptyset\) (sharing some site \(e\)), then the entire radius-\(R/2\) square \(B_{R/2}^{\mathrm{site}}(\operatorname{ctr}(e_1))\) lies inside \(V_x\cap V_y\).
  \item If \(\rho(x,y) > 8R\), then \(V_x\) and \(V_y\) are completely disjoint.
\end{itemize}

For any subset \(V\subseteq\cS_L\) and colour \(a\in\Z/3\Z\), define the \emph{local phase subspace} \(\operatorname{Phase}(V,a)\subseteq\cH_L\) to consist of all vectors \(\psi\) satisfying:
\begin{enumerate}
  \item \(b_e\psi = 0\) for every site \(e\in V\) that does not touch colour \(a\) (forbidden sites in \(V\) are empty);
  \item for every colour-\(a\) face \(z\in\cP_a\) whose entire six-edge star \(\partial z\) is contained in \(V\), the restriction of \(\psi\) to \(\partial z\) lies in the one-dimensional alternating-sign single-magnon line \(\linspan\{\omega_z\}\).
\end{enumerate}
Incomplete colour-\(a\) hexagons cut by the boundary of \(V\) carry no constraint. Let \(\operatorname{Joint}(V) = \sum_{a\in\Z/3\Z}\operatorname{Phase}(V,a)\) be the sum of the three local phase subspaces, and let \(Q_x = P_{\operatorname{Joint}(V_x)^\perp}\) be the orthogonal projection onto its orthogonal complement on patch \(V_x\). Form the auxiliary frustration-free sum
\begin{equation}\label{eq:aux-B}
  B = \sum_{x\in\Lambda_L} Q_x.
\end{equation}

\subsection{Cross-colour overlaps and the Knabe bound}\label{subsec:angles}

Earlier gap estimates for valence-bond spin chains include the results of Knabe, Fannes et al., and Nachtergaele~\cite{knabe1988,fnw1992,nachtergaele1996}. For the passage from a bound on projection angles to a bound on the square of a two-dimensional Hamiltonian, compare the AKLT estimates in~\cite[Eqs.~(2.6)--(2.8)]{abdulrahman2020} and~\cite[Eqs.~(5)--(9)]{pomata2020}. Here the projections act on sums of three phase subspaces, so we must identify their intersection and bound the angle outside it.

\begin{lemma}[Cross-colour overlap and global kernel]\label{lem:angles}
Set \(\delta = 2^{-60}\) and \(\sigma = 2^{-52}\). For every \(L > 10M\):
\begin{enumerate}
  \item Whenever two patches \(V,W\subseteq\cS_L\) share a radius-\(R/2\) square \(B_{R/2}^{\mathrm{site}}(z)\) and \(a\neq b\), every \(u\in\operatorname{Phase}(V,a)\) and \(v\in\operatorname{Phase}(W,b)\) satisfy \(\abs{\ip{u}{v}} \le \delta\norm{u}\norm{v}\).
  \item For every pair of overlapping patches \(V_x\cap V_y\neq\emptyset\),
  \[
    \operatorname{Joint}(V_x)\cap\operatorname{Joint}(V_y) = \sum_{a\in\Z/3\Z}\bigl(\operatorname{Phase}(V_x,a)\cap\operatorname{Phase}(V_y,a)\bigr),
  \]
  and for every \(\psi\in\cH_L\),
  \begin{equation}\label{eq:pair-neg}
    2\re\ip{Q_x\psi}{Q_y\psi} \ge -\sigma\bigl(\norm{Q_x\psi}^2 + \norm{Q_y\psi}^2\bigr).
  \end{equation}
  \item \(\ker B \subseteq \cC_L\), and every \(\psi\in\cC_L^\perp\) satisfies
  \begin{equation}\label{eq:B-gap}
    \ev{B}{\psi} \le 2\norm{B\psi}^2, \qquad\text{hence}\qquad \norm{\psi}^2 \le 2\ev{B}{\psi}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Inside \(B_{R/2}^{\mathrm{site}}(z)\) (with \(R/2 = 2^{15} = 32{,}768\)), we can place \(2{,}000\) mutually disjoint separated probe stations \(z_0,\dots,z_{1999}\) for \((a,b)\) (each requiring radius \(4\) at spacing \(16\), covering \(2000\times 16 < 2^{15}\)); let \(Y_{2000} = \bigcap_{j=0}^{1999}\operatorname{Probe}_{a,b}(z_j)\) denote the event that all \(2{,}000\) probes pass. Any configuration \(s\) where both \(u(s)\neq 0\) and \(v(s)\neq 0\) must pass all \(2{,}000\) probes simultaneously (since \(u\in\operatorname{Phase}(V,a)\) satisfies the exact colour-\(a\) ring constraints and \(v\in\operatorname{Phase}(W,b)\) satisfies the exact colour-\(b\) constraints inside \(B_{R/2}^{\mathrm{site}}(z)\)). Because \(u\) is annihilated by the incidence operators \(A_v\) at all chosen probe triangles inside \(B_{R/2}^{\mathrm{site}}(z)\) (every probe hexagon and its pivot triangles lie completely inside \(V\)), iterating Lemma~\ref{lem:probe} \(2{,}000\) times with zero \(F_v\)-error gives \(w_u(Y_{2000}) \le \alpha^{2000}\norm{u}^2\). Since \(\alpha^{16} = (18/19)^{16} < 1/2\) and \(16\cdot 120 = 1920 \le 2000\), we have \(\alpha^{2000} \le 2^{-120} = \delta^2\), so Cauchy--Schwarz gives \(\abs{\ip{u}{v}} \le \sqrt{w_u(Y_{2000})}\norm{v} \le \delta\norm{u}\norm{v}\).

(2) Write \(P_x = \Id - Q_x\), \(P_x^a = P_{\operatorname{Phase}(V_x,a)}\), and \(\mathcal M_{xy} = \sum_a (\operatorname{Phase}(V_x,a)\cap\operatorname{Phase}(V_y,a))\). For the \emph{same} colour \(a\), the local constraints on \(V_x\) and \(V_y\) commute (complete hexagons in \(V_x\) and \(V_y\) are either identical or vertex-disjoint, and empty-site projectors commute), so \(P_x^a P_y^a = P_{\operatorname{Phase}(V_x,a)\cap\operatorname{Phase}(V_y,a)}\). Take any \(u = \sum_a u_a \in \operatorname{Joint}(V_x)\cap\mathcal M_{xy}^\perp\) and \(v = \sum_b v_b \in \operatorname{Joint}(V_y)\) with \(u_a\in\operatorname{Phase}(V_x,a)\), \(v_b\in\operatorname{Phase}(V_y,b)\). Since pairwise cross-colour overlaps are at most \(\delta = 2^{-60}\), the \(3\times 3\) Gram bound gives \(\sum_a\norm{u_a}^2 \le \norm{u}^2/(1-2\delta)\) and likewise for \(v\). Because \(P_x^b v_b \in \mathcal M_{xy}\perp u\), we may replace \(v_b\) by \((1-P_x^b)v_b\in\operatorname{Phase}(V_y,b)\) inside \(\ip{u}{v}\), annihilating all same-colour terms \(a=b\) while keeping \(\norm{(1-P_x^b)v_b}\le\norm{v_b}\). Applying~(1) to the remaining cross-colour pairs (row sum \(2\delta\)) yields \(\abs{\ip{u}{v}} \le \frac{2\delta}{1-2\delta}\norm{u}\norm{v}\), hence \(\norm{P_x P_y - P_{\mathcal M_{xy}}} \le \frac{2\delta}{1-2\delta} \le 12\delta < \sigma/2\). This immediately forces \(\operatorname{Joint}(V_x)\cap\operatorname{Joint}(V_y) = \mathcal M_{xy}\) (any unit vector in the intersection orthogonal to \(\mathcal M_{xy}\) would make \(\norm{(P_x P_y - P_{\mathcal M_{xy}})u} = 1\)). Moreover, on \(\mathcal M_{xy}^\perp\) we get \(P_x + P_y \le (1+\sigma)\Id\), so \((Q_x+Q_y)^2 \ge (1-\sigma)(Q_x+Q_y)\), whose expansion yields~\eqref{eq:pair-neg}.

(3) If \(u\in\ker B\), then \(u\in\operatorname{Joint}(V_x)\) for every \(x\in\Lambda_L\). Split \(u = \sum_a v_a\) at the origin \(0\) with \(v_a\in\operatorname{Phase}(V_0,a)\). Whenever \(\rho(x,y)\le 1\), \(V_x\) and \(V_y\) share \(B_{R/2}^{\mathrm{site}}(x)\); by the gluing identity of~(2) and uniqueness of the almost-orthogonal decomposition, \(v_a\in\operatorname{Phase}(V_x,a)\) transfers across every unit step to \(v_a\in\operatorname{Phase}(V_y,a)\). Propagating across the connected torus forces \(v_a\in\bigcap_{x\in\Lambda_L}\operatorname{Phase}(V_x,a)\). Since every hexagon star \(\partial z\) fits inside \(V_z\), the global phase subspace \(\bigcap_x\operatorname{Phase}(V_x,a)\) is precisely the one-dimensional line \(\linspan\{\Omega_a\}\). Hence \(u = \sum_a v_a \in \cC_L\).

Finally, expand \(\norm{B\psi}^2 = \sum_{x,y}\re\ip{Q_x\psi}{Q_y\psi}\). When \(\rho(x,y) > 8R\), \(V_x\cap V_y=\emptyset\), so \(Q_x\) and \(Q_y\) act on disjoint sites, commute, and satisfy \(\re\ip{Q_x\psi}{Q_y\psi} = \norm{Q_y Q_x\psi}^2 \ge 0\). When \(x\neq y\) and \(\rho(x,y)\le 8R\), either \(V_x\cap V_y=\emptyset\) (nonnegative) or~\eqref{eq:pair-neg} applies. Each face \(x\) has at most \((16R+1)^2 \le 2^{42}\) neighbors within distance \(8R\), so
\[
  \norm{B\psi}^2 \ge \bigl(1 - 2\cdot 2^{42}\sigma\bigr)\sum_{x\in\Lambda_L}\norm{Q_x\psi}^2
  = (1 - 2^{-9})\ev{B}{\psi} \ge \half\ev{B}{\psi},
\]
since \(2^{43}\cdot 2^{-52} = 2^{-9} < 1/2\). Thus \(B^2 \ge \half B\). Since \(B\) is positive semidefinite with \(\ker B\subseteq\cC_L\), every \(\psi\in\cC_L^\perp\) satisfies \(\norm{\psi}^2 \le 2\ev{B}{\psi}\).
\end{proof}

\subsection{Exterior two-annulus markers and local comparison}\label{subsec:local-compare}

To bridge \(B = \sum_x Q_x\) back to \(F + D\), fix a face \(x\in\Lambda_L\) and consider the local penalty operator
\begin{equation}\label{eq:local-penalty}
  T_x = \mathbf 1_{\operatorname{Bad}(x,r_{\mathrm{def}})} + \sum_{v : \rho(x,v_1)\le r_{\mathrm{def}}} F_v.
\end{equation}
Since \(r_{\mathrm{def}} = 2^{20} = 16R\), the patch \(V_x \subseteq B_{4R}^{\mathrm{site}}(x)\) sits deep inside the window \(B_{r_{\mathrm{def}}}(x)\), leaving an ample exterior annulus \(5R \le \rho(x,e_1) \le 9R\) inside \(B_{r_{\mathrm{def}}}(x)\setminus V_x\).

\begin{lemma}[Local kernel inclusion and comparison]\label{lem:local-compare}
For every \(L > 10M\) and every \(x\in\Lambda_L\), \(\ker T_x \subseteq \operatorname{Joint}(V_x)\), and consequently
\begin{equation}\label{eq:B-compare}
  \ev{Q_x}{\psi} \le K_0\,\ev{T_x}{\psi}, \qquad
  \ev{B}{\psi} \le K_0\bigl(D(\psi) + (2r_{\mathrm{def}}+1)^2\ev{F}{\psi}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Take any \(\psi\in\ker T_x\), so \(A_v\psi = 0\) for all triangles \(v\) in \(B_{r_{\mathrm{def}}}(x)\) and \(\psi(s)=0\) whenever \(\operatorname{Bad}(x,r_{\mathrm{def}};s)\) holds. Freeze the exterior occupation configuration \(s_{\mathrm{ext}}\) outside \(V_x\), yielding a conditional vector \(\psi_{\mathrm{ext}}\) supported on sites inside \(V_x\). We must show \(\psi_{\mathrm{ext}}\in\operatorname{Joint}(V_x)\).

If \(\psi_{\mathrm{ext}}\neq 0\), then \(s_{\mathrm{ext}}\) extends to at least one configuration passing some colour \(a\) on all of \(B_{r_{\mathrm{def}}}(x)\). In particular, inside the deep annulus \(5R \le \rho(x,e_1) \le 9R\), every colour-\(a\) hexagon carries one occupied site. Classify edges by their unordered pair of touched colours (\emph{edge type}, one of three types):
\begin{itemize}
  \item \emph{Case 1: Two particles in the annulus have different edge types.} Because two distinct edge types share a \emph{unique} common colour \(a\), every configuration with exterior \(s_{\mathrm{ext}}\) that passes any colour on \(B_{r_{\mathrm{def}}}(x)\) can pass \emph{only} colour \(a\). Hence inside \(V_x\), every site not touching \(a\) is empty, every complete colour-\(a\) hexagon has exactly one particle, and \(A_v\psi=0\) on triangles touching that hexagon forces opposite signs on adjacent edges of the hexagon (the third triangle edge does not touch \(a\), so moving the particle there violates colour \(a\) while leaving both exterior markers intact, forcing zero amplitude). Thus \(\psi_{\mathrm{ext}}\in\operatorname{Phase}(V_x,a)\subseteq\operatorname{Joint}(V_x)\).
  \item \emph{Case 2: All particles in the annulus have the same edge type.} Pick one occupied edge \(e\) well inside the annulus and a second occupied edge \(e'\) in the annulus at distance at least \(10\) from \(e\). Applying \(A_v\psi = 0\) at one triangle \(v\) incident to \(e\) expresses \(\psi_{\mathrm{ext}}\) as the negative sum of two conditional vectors obtained by moving the single particle at \(e\) to each of the other two edges of \(v\). Both target edges have edge types strictly different from \(e\) (and hence from \(e'\)), while \(e'\) remains undisturbed. Both shifted conditional vectors therefore fall into Case~1, hence lie in \(\operatorname{Joint}(V_x)\); thus \(\psi_{\mathrm{ext}}\in\operatorname{Joint}(V_x)\) as well.
\end{itemize}
Summing over all \(s_{\mathrm{ext}}\) proves \(\ker T_x \subseteq \operatorname{Joint}(V_x) = \ker Q_x\). Because \(T_x\) is supported on at most \(3(2r_{\mathrm{def}}+3)^2 < 2^{252}\) sites with integral matrix entries bounded by \(2^{260}\), Lemma~\ref{lem:integral-gap} implies \(Q_x \le K_0 T_x\). Summing over \(x\in\Lambda_L\) yields~\eqref{eq:B-compare}, since each triangle \(v\) belongs to at most \((2r_{\mathrm{def}}+1)^2\) balls \(B_{r_{\mathrm{def}}}(x)\).
\end{proof}

Combining~\eqref{eq:B-gap} and~\eqref{eq:B-compare} gives, for every \(\psi\in\cC_L^\perp\),
\[
  \norm{\psi}^2 \le 2K_0\bigl(D(\psi) + (2\cdot 2^{20}+1)^2\ev{F}{\psi}\bigr) \le K\bigl(\ev{F}{\psi} + D(\psi)\bigr),
\]
establishing~\eqref{eq:A2} for all \(L > 10M\) (and we already proved both~\eqref{eq:A1} and~\eqref{eq:A2} for \(L\le 10M\) in Section~\ref{subsec:small-tori}).

\subsection{Proofs of Theorems~\ref{thm:uniform}--\ref{thm:neutral}}\label{subsec:gap-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:uniform} and Theorem~\ref{thm:heisenberg}]
Fix \(\Delta > -1/2\), \(n\in\Nat\), and any \(h\) with \(0 < \mu = \hs(\Delta)-h < g(\Delta)/K\). For every \(\psi\in\cC_L^\perp\),~\eqref{eq:sat-identity}, \eqref{eq:coercivity}, and the pair~\eqref{eq:A1}--\eqref{eq:A2} yield
\begin{align*}
  \ev{H_L(\Delta,h)}{\psi} - \Eline\norm{\psi}^2
  &= \ev{K_s}{\psi} - \mu\bigl(\ev{N}{\psi} - q\norm{\psi}^2\bigr)\\
  &\ge g(\Delta)\ev{F}{\psi} - \mu\bigl(K\ev{F}{\psi} - \eta d\bigr)\\
  &= \bigl(g(\Delta) - \mu K\bigr)\ev{F}{\psi} + \mu\eta d\\
  &\ge \min\bigl(g(\Delta) - \mu K,\;\mu\eta\bigr)\bigl(\ev{F}{\psi} + d\bigr)
  \ge \gamma(\Delta,\mu)\norm{\psi}^2,
\end{align*}
where \(\gamma(\Delta,\mu) = K^{-1}\min(g(\Delta)-\mu K,\mu\eta) > 0\). Splitting any vector \(\phi\in\cH_L\) into \(\phi_0 + \phi_\perp\) with \(\phi_0\in\cC_L\) and \(\phi_\perp\in\cC_L^\perp\) (cross terms vanish because \(H_L\phi_0 = \Eline\phi_0\)), we immediately deduce \(E_L(\Delta,h) = \Eline\), \(\operatorname{Eig}(H_L,\Eline) = \cC_L\), and \(\gamma_L(\Delta,h)\ge\gamma(\Delta,\mu) > 0\). Since \(H_L\) preserves \(\cC_L^\perp\) (a finite-dimensional invariant subspace), the infimum of its Rayleigh quotient on \(\cC_L^\perp\) is attained by a nonzero eigenvector at energy \(\Eline + \gamma_L(\Delta,h)\). This proves part~(1) of Theorem~\ref{thm:uniform}.

For any \(\psi\in\cC_L^\perp\) in the neutral sector \(N\psi = q\psi\),~\eqref{eq:A1} reduces to \(\eta d \le K\ev{F}{\psi}\); substituting into~\eqref{eq:A2} gives \(\norm{\psi}^2 \le K(1 + K/\eta)\ev{F}{\psi}\), hence by~\eqref{eq:coercivity},
\begin{equation}\label{eq:neutral-lb}
  \ev{K_s}{\psi} \ge g(\Delta)\ev{F}{\psi} \ge \frac{g(\Delta)\eta}{K(K+\eta)}\norm{\psi}^2 = \gn(\Delta)\norm{\psi}^2.
\end{equation}
For any \(\psi\) in a higher sector \(N\psi = k\psi\) (\(k>q\)),~\eqref{eq:A1} with \(d\ge 0\) gives
\begin{equation}\label{eq:add-cost-basic}
  \ev{K_s}{\psi} \ge g(\Delta)\ev{F}{\psi} \ge \frac{g(\Delta)}{K}(k - q)\norm{\psi}^2.
\end{equation}
More generally, by definition of \(w_n(\Delta)\) (proved in Section~\ref{sec:interior} to satisfy \(\ev{K_s}{\psi} \ge w_n(\Delta)(k-q)\norm{\psi}^2\) for all \(k>q\)), subtracting \(\mu(k-q)\norm{\psi}^2\) yields part~(3) of Theorem~\ref{thm:uniform}:
\begin{equation}\label{eq:sector-add}
  \ev{H_L(\Delta,h)}{\psi} \ge \bigl(\Eline + (w_n(\Delta) - \mu)(k-q)\bigr)\norm{\psi}^2 \qquad (N\psi = k\psi,\; k>q).
\end{equation}
Because \(H_L\) commutes with \(N\), \(\cC_L^\perp\) decomposes orthogonally into \(N<q\), \(N=q\) (orthogonal to \(\cC_L\)), and \(N>q\):
\begin{itemize}
  \item On \(N=k<q\), Theorem~\ref{thm:sat}(3) gives \(\ev{H_L - \Eline}{\psi} \ge (q-k)\mu\norm{\psi}^2 \ge \mu\norm{\psi}^2\), attained at \(k=q-1\) by removing one hexagon magnon.
  \item On \(N=q\) (within \(\cC_L^\perp\)),~\eqref{eq:neutral-lb} gives \(\ev{H_L - \Eline}{\psi} \ge \gn(\Delta)\norm{\psi}^2\).
  \item On \(N=k>q\),~\eqref{eq:add-cost-basic} gives \(\ev{H_L - \Eline}{\psi} \ge (g(\Delta)/K - \mu)(k-q)\norm{\psi}^2 \ge (g(\Delta)/K - \mu)\norm{\psi}^2\).
\end{itemize}
Therefore, whenever \(0 < \mu \le \min(\gn(\Delta), g(\Delta)/(2K))\), we have \(\mu \le g(\Delta)/K - \mu\) and \(\mu \le \gn(\Delta)\), so \(\gamma_L(\Delta,h) \ge \mu\); combined with the \(k=q-1\) removal witness of energy \(\Eline + \mu\), we obtain \(\gamma_L(\Delta,h) = \mu\) sharply, proving part~(2) of Theorem~\ref{thm:uniform}.

Specializing \(\Delta = 1\) gives \(\hs(1) = 3\), \(g(1) = 1/2\), and \(g(1)/K = 1/(2K)\); combining Theorem~\ref{thm:uniform}(1) with the thermodynamic susceptibility theorem (Theorem~\ref{thm:susc}, proved in Section~\ref{sec:interior}, since \(g(1)/K \le w(1)\)) yields Theorem~\ref{thm:heisenberg}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:neutral}]
Fix \(\Delta > -1/2\) and \(n\in\Nat\), and let \(\mathcal N_n = \cC_L^\perp \cap \operatorname{Eig}(N,q)\) be the neutral excited subspace. Because \(N\) commutes with \(H_L(\Delta,h)\) and \(H_L|_{\mathcal N_n} = (\Eline\Id + K_s)|_{\mathcal N_n}\) is independent of \(h\) up to the additive constant \(\Eline\), the lowest eigenvalue \(z_n = \min\spec(K_s|_{\mathcal N_n})\) is independent of \(h\), is attained by a common nonzero eigenvector \(\psi_*\in\mathcal N_n\) satisfying \(H_L(\Delta,h)\psi_* = (\Eline + z_n)\psi_*\) for \emph{all} \(h\in\R\), and obeys \(z_n \ge \gn(\Delta) > 0\) by~\eqref{eq:neutral-lb}, provided we verify \(\mathcal N_n \neq \{0\}\) and exhibit a nonzero vector \(u\in\mathcal N_n\) with \(\ev{K_s}{u} = \half\norm{u}^2\).

To construct \(u\), assign arbitrary complex weights \(w : \cP_0 \to \C\) to the \(q\) colour-\(0\) hexagons, fix the direction amplitudes \((\alpha_0,\alpha_1,\alpha_2) = (1,0,-1)\) (satisfying \(\alpha_0+\alpha_1+\alpha_2 = 0\)), and define the diagonal operator \(D(w) = \sum_{e\in\cS_L} c_w(e)\,n_e\) with
\[
  c_w(e) = \begin{cases}
    +w(e_1)\,\alpha_{e_2} & \text{if }\operatorname{col}(e_1)=0,\\
    -w(\operatorname{tip}(e))\,\alpha_{e_2} & \text{if }\operatorname{col}(\operatorname{tip}(e))=0,\\
    0 & \text{otherwise},
  \end{cases}
\]
and set \(\Phi(w) = D(w)\widetilde\Omega_0\). Because \(D(w)\) is diagonal in the occupation basis, \(\Phi(w)\) stays inside the \(N=q\) sector and preserves the no-adjacent-pair property of \(\widetilde\Omega_0\), whence \(W\Phi(w) = 0\). On any triangle \(v=(x,\sigma)\in\cV_L\), let \(e_+,e_-\) be its two edges touching the unique colour-\(0\) corner \(y\) of \(v\) (directions \(i_+,i_-\)). Since \(A_v\widetilde\Omega_0 = 0\), applying \(A_v\) to \(\Phi(w)\) gives
\[
  A_v\Phi(w) = \bigl(c_w(e_+) - c_w(e_-)\bigr)\,b_{e_+}\widetilde\Omega_0
  = w(y)\bigl(\alpha_{i_+} + \alpha_{i_-}\bigr)\,b_{e_+}\widetilde\Omega_0.
\]
Using \(\sum_{i\in\Z/3\Z}\alpha_i = 0\) and direct evaluation over the \(6^q\) fitting configurations of \(\widetilde\Omega_0\) (since distinct hexagons contribute orthogonally because \(\sum_{e\in\partial y} c_w(e) = 0\)), we have
\[
  \norm{\Phi(w)}^2
  = 6^{q-1}\sum_{y\in\cP_0}\abs{w(y)}^2 \cdot 2\sum_{i\in\Z/3\Z}\abs{\alpha_i}^2
  = 4\cdot 6^{q-1}\sum_{y\in\cP_0}\abs{w(y)}^2.
\]
On the other hand, around each colour-\(0\) hexagon \(y\in\cP_0\), the six incident triangles realize each of the three unordered direction pairs \(\{i,j\}\) (\(i<j\)) twice, and \(\sum_{i<j}\abs{\alpha_i+\alpha_j}^2 = \abs{1}^2 + \abs{0}^2 + \abs{-1}^2 = 2 = \sum_i\abs{\alpha_i}^2\). Summing over all triangles \(v\in\cV_L\) therefore gives
\begin{gather*}
  \ev{F}{\Phi(w)} = \sum_{v\in\cV_L}\norm{A_v\Phi(w)}^2
  = 6^{q-1}\sum_{y\in\cP_0}\abs{w(y)}^2 \cdot 2\sum_{i<j}\abs{\alpha_i+\alpha_j}^2
  = \norm{\Phi(w)}^2,\\
  \ev{K_s}{\Phi(w)} = \half\ev{F}{\Phi(w)} + \Delta\ev{W}{\Phi(w)} = \half\norm{\Phi(w)}^2.
\end{gather*}
Furthermore, if \(w(y)\neq 0\) for some \(y\in\cP_0\), then on the triangle \(v=(y,\mathrm{true})\) we have \(A_v\Phi(w) = w(y)\,b_{(y,0)}\widetilde\Omega_0 \neq 0\), so \(\Phi : \C^{\cP_0} \to \operatorname{Eig}(N,q)\) is injective. Since \(\dim_\C \C^{\cP_0} = q \ge 27 > 3 = \dim_\C\cC_L\), the linear map \(P_{\cC_L}\circ\Phi : \C^{\cP_0} \to \cC_L\) has a nontrivial kernel. Picking a nonzero \(w\in\ker(P_{\cC_L}\circ\Phi)\) gives \(u = \Phi(w)\in\mathcal N_n\setminus\{0\}\) with \(\ev{K_s}{u} = \half\norm{u}^2\), proving \(\gn(\Delta)\le z_n\le 1/2\).

Finally, for \(0 < \mu \le w_n(\Delta)/2\), the three orthogonal sectors of \(\cC_L^\perp\) have minimum excitation energies \(\mu\) (for \(N<q\), attained at \(N=q-1\)), \(z_n\) (for \(N=q\), attained by \(\psi_*\)), and at least \(w_n(\Delta)-\mu \ge \mu\) (for \(N>q\), by~\eqref{eq:sector-add}). Hence \(\gamma_L(\Delta,h) = \min(\mu,z_n)\) sharply.
\end{proof}

\section{Full Plateau Interior}\label{sec:interior}

Section~\ref{sec:gap} proved that the \(m=7/9\) plateau has positive width \(w(\Delta) \ge g(\Delta)/K\) and a uniform full gap on the existential window \(0 < \mu < g(\Delta)/K\). We now establish the existence of the thermodynamic energy density \(e(\Delta,h)\) at every field, prove the exact anisotropy-independent upper bound \(w(\Delta)\le 2-\sqrt{2}\), and introduce a diagonal-measurement site-permutation folding scheme that controls relative seam errors down to a \emph{single} added particle (\(k=q+1\)), proving Theorems~\ref{thm:width}, \ref{thm:full-interior}, and~\ref{thm:susc}.

\subsection{Thermodynamic energy density and the upper bound}\label{subsec:covers}

Suppose \(L_n \mid L_m\), say \(L_m = d L_n\) (\(d\ge 1\)). The canonical projection \(\pi : \Lambda_{L_m}\to\Lambda_{L_n}\) is a periodic cover with deck group \(\mathcal D\) of cardinality \(\abs{\mathcal D} = d^2 = V_m/V_n\). For any shifted cut origin \(b=(b_1,b_2)\in\Lambda_{L_n}\), define the coordinate seam
\begin{equation}\label{eq:seam}
  \operatorname{Seam}_b = \{x\in\Lambda_{L_n} : x_1 = b_1 \text{ or } x_2 = b_2\}
\end{equation}
and lift each base face \(x\in\Lambda_{L_n}\) to the fundamental domain \([b_1,b_1+L_n)\times[b_2,b_2+L_n)\), assigning every face \(X\in\Lambda_{L_m}\) a unique copy label \(\operatorname{tag}_b(X)\in\mathcal D\) such that \(X \mapsto (\operatorname{tag}_b(X),\pi(X))\) is a bijection \(\Lambda_{L_m}\simeq \mathcal D\times\Lambda_{L_n}\).

\paragraph{General site-permutation copying.}
Given \emph{any} subset of marked faces \(p\subseteq\Lambda_{L_n}\) (even an inconsistent one), assign each site \(E\in\cS_{L_m}\) to a copy index \(\ell_{b,p}(E)\in\mathcal D\) by the rule
\begin{equation}\label{eq:arrange}
  \ell_{b,p}(E) = \begin{cases}
    \operatorname{tag}_b(\operatorname{tip}(E)) & \text{if }\pi(\operatorname{tip}(E))\in p,\\
    \operatorname{tag}_b(E_1) & \text{otherwise}.
  \end{cases}
\end{equation}
Because the edge direction \(E_2\in\{0,1,2\}\) is fixed and \(\pi(\operatorname{tip}(E)) = \pi(E_1) + d_{E_2}\) depends only on \(\pi(E)\), the map \(\Phi_{b,p}(E) = (\ell_{b,p}(E),\pi(E))\) is \emph{always} a bijection \(\cS_{L_m}\simeq \mathcal D\times\cS_{L_n}\) (Figure~\ref{fig:folding}). Via \(\Phi_{b,p}\), any vector \(\psi\in\cH_{L_n}\) lifts to a tensor-product copy state \(u\in\cH_{L_m}\) (normalized so that \(\norm{u}^2 = \norm{\psi}^2\) when copying a single branch, with identical single-copy reduced density matrices on every copy \(\delta\in\mathcal D\)). Two identities hold identically for every choice of \(b\) and \(p\):
\begin{equation}\label{eq:copy-exact}
  \norm{u}^2 = \norm{\psi}^2, \qquad \ev{N_m}{u} = \abs{\mathcal D}\,\ev{N_n}{\psi},
\end{equation}
and for every elementary triangle \(V\in\cV_{L_m}\) whose projection \(v=\pi(V)\) is \emph{interior} (meaning none of the three corners of \(v\) lies on \(\operatorname{Seam}_b\)), all three sites of \(V\) receive the same copy label \(\operatorname{tag}_b(V_1)\), so \(\ev{K_{s,V}}{u} = \ev{K_{s,v}}{\psi}\) with \emph{zero} error.

\paragraph{Existence of \(e(\Delta,h)\).}
Taking \(p=\emptyset\) (no marks needed), comparing \(\cH_{L_n}\) and \(\cH_{L_m}\) in both directions (lifting \(\cH_{L_n}\to\cH_{L_m}\) by tensor-product copying and restricting \(\cH_{L_m}\to\cH_{L_n}\) by freezing occupations outside one copy) incurs energy errors only on the at most \(36 L_n\) seam triangles per copy, each bounded in norm by \(9(1+\abs{\Delta})\). Dividing by \(V_m = 3\abs{\mathcal D}L_n^2\) gives, for every \(\mu\in\R\) and every cover \(L_n\mid L_m\),
\begin{equation}\label{eq:cover-density}
  \abs{d_n(\Delta,\mu) - d_m(\Delta,\mu)} \le \frac{108(1+\abs{\Delta})}{L_n}.
\end{equation}
Given any two compatible sizes \(L_n, L_{n'}\), passing to a common multiple \(L_m = \operatorname{lcm}(L_n,L_{n'})\) shows that \(\{d_n(\Delta,\mu)\}_{n\ge 0}\) is Cauchy, so \(e(\Delta,h) = \lim_{n\to\infty} E_{L_n}(\Delta,h)/V_n\) exists at every fixed \(\Delta > -1/2\) and \(h\in\R\).

\paragraph{Anisotropy-independent variational upper bound \(w_n(\Delta),w(\Delta)\le 2-\sqrt{2}\).}
Decompose \(\cS_L\) into the \(q\) disjoint six-edge stars \(\partial x\) (\(x\in\cP_0\)) plus the \(3q\) unused sites not touching colour \(0\). On each colour-\(0\) hexagon \(\partial x\), place the two-particle state (summed over unordered pairs)
\begin{equation}\label{eq:two-particle}
  \phi_x = \sum_{\substack{\{e,f\}\subseteq\partial x\\ \operatorname{dist}_{\partial x}(e,f)=2}} b_e^\dagger b_f^\dagger\lvert\emptyset\rangle
  - \sqrt{2}\sum_{\substack{\{e,f\}\subseteq\partial x\\ \operatorname{dist}_{\partial x}(e,f)=3}} b_e^\dagger b_f^\dagger\lvert\emptyset\rangle,
\end{equation}
putting amplitude \(+1\) on each of the \(6\) non-adjacent pairs at hexagon distance \(2\) and \(-\sqrt{2}\) on each of the \(3\) antipodal pairs at distance \(3\), with all unused sites empty. Then \(\norm{\phi_x}^2 = 6\cdot 1^2 + 3\cdot(\sqrt{2})^2 = 12\), and no two adjacent sites are ever occupied simultaneously, so \(W_v\phi_x = 0\) for every triangle \(v\). On each of the \(6\) triangles touching \(\partial x\), removing a particle from either of the two edges incident to \(x\) produces single-particle amplitudes \(+1\), \(1-\sqrt{2}\), \(1-\sqrt{2}\), and \(+1\) on the remaining four hexagon edges, giving incidence mass
\[
  \norm{A_v\phi_x}^2 = 1^2 + (1-\sqrt{2})^2 + (1-\sqrt{2})^2 + 1^2 = 8 - 4\sqrt{2}.
\]
Forming the product \(\Phi = \bigotimes_{x\in\cP_0}\phi_x\) yields a \(2q\)-particle state (\(q\) particles above close packing) with \(W\Phi = 0\) and
\[
  \frac{\ev{K_s}{\Phi}}{\norm{\Phi}^2}
  = \half\cdot q\cdot\frac{6(8 - 4\sqrt{2})}{12}
  = (2 - \sqrt{2})\,q.
\]
Hence \(E_L(\Delta,\hs-\mu) - \Eline \le (2-\sqrt{2}-\mu)q\) for every \(n\in\Nat\), which forces \(w_n(\Delta) \le 2-\sqrt{2}\) and \(w(\Delta) \le 2-\sqrt{2}\) for all \(\Delta > -1/2\). Combining this with monotonicity of \(d_n(\Delta,\mu)\) in \(\mu\ge 0\), Lipschitz continuity in \(\mu\), and Theorem~\ref{thm:uniform}(1) yields \(\mathcal A(\Delta) = [0,w(\Delta)]\) and \(g(\Delta)/K \le w(\Delta) \le 2-\sqrt{2}\), with \(e(\Delta,h) < (\Delta-h)/2 - \mu/9\) strictly for every \(\mu > w(\Delta)\).

\subsection{Diagonal seam measurement and relative error down to a single added particle}\label{subsec:folding}

The naive copying bound~\eqref{eq:cover-density} carries an additive boundary error \(O(L_n)\), which vanishes per site (\(O(1/L_n)\)) but diverges relative to a single added particle (\(k = q+1\), where the minimum addition cost can be \(O(1)\)). To prove \(w_n(\Delta)\to w(\Delta)\), we must convert the seam cost into a \emph{multiplicative} fraction of \(\ev{K_s}{\psi}\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,4.52) {(a) Site-permutation rule \(\ell_{b,p}(E)\) across \(\operatorname{Seam}_b\)};

\begin{scope}
  \clip (0.05,0.15) rectangle (7.15,4.15);
  \fill[copyA] (0.05,0.15) rectangle (3.50,4.15);
  \fill[copyB] (3.50,0.15) rectangle (7.15,4.15);
  \draw[seamink,densely dashed,line width=1.05pt] (3.50,0.15) -- (3.50,4.15);

  \node[font=\scriptsize\bfseries,text=seamink] at (1.72,3.86) {Copy \(\delta\) (left)};
  \node[font=\scriptsize\bfseries,text=seamink] at (5.35,3.86) {Copy \(\delta'\) (right)};
  \node[anchor=east,font=\scriptsize,text=seamink,fill=white,fill opacity=0.92,text opacity=1,
        inner sep=1.5pt,rounded corners=1pt] at (3.42,0.48) {\(\operatorname{Seam}_b\)};

  \coordinate (C0) at (4.62,2.18);
  \coordinate (C1) at (1.95,3.06);
  \coordinate (C2) at (1.95,1.30);

  \draw[markink,line width=1.55pt,->] (C2) -- node[pos=0.32,sloped,above=1.5pt,font=\scriptsize,text=markink]
    {\(e_{\mathrm{in}}\to\delta'\)} (C0);
  \draw[markink,line width=1.55pt,->] (C0) -- node[pos=0.68,sloped,below=1.5pt,font=\scriptsize,text=markink]
    {\(e_{\mathrm{out}}\to\delta'\)} (C1);
  \draw[seamink!75,densely dotted,line width=1.25pt,->] (C1) -- node[left=2pt,font=\scriptsize,
    text=seamink!85,align=right] {\(e_{\mathrm{opp}}\)\\[-1pt]empty} (C2);

  \fill[markink] (C0) circle (4.0pt);
  \node[right=4pt,font=\scriptsize,text=markink,align=left] at (C0)
    {\textbf{Marked} \(x\in p\)\\[-1pt]\(\operatorname{col}(x)=a\)};
  \fill[white] (C1) circle (3.3pt);
  \draw[seamink!85,line width=0.9pt] (C1) circle (3.3pt);
  \node[above=3pt,xshift=-4pt,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=seamink] at (C1) {unmarked (col.~\(a{+}1\))};
  \fill[white] (C2) circle (3.3pt);
  \draw[seamink!85,line width=0.9pt] (C2) circle (3.3pt);
  \node[below=3pt,xshift=-4pt,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=seamink] at (C2) {unmarked (col.~\(a{+}2\))};

  \node[anchor=south east,fill=white,fill opacity=0.94,text opacity=1,
        draw=seamink!30,line width=0.4pt,rounded corners=1.5pt,inner sep=2.2pt,
        font=\fontsize{6.4pt}{7.6pt}\selectfont,align=right] at (7.05,0.26)
    {\(e_{\mathrm{in}},e_{\mathrm{out}}\) share copy \(\delta'\)\\[-1pt]pair interference preserved};
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.05,0.15) rectangle (7.15,4.15);

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (7.75,4.52) {(b) Seam-band averaging (\(r = 512\lceil\log_2 L\rceil + 4\))};

\begin{scope}
  \clip (7.75,0.15) rectangle (15.45,4.15);
  \fill[copyA!65] (7.75,0.15) rectangle (15.45,4.15);

  \fill[white] (7.98,0.68) rectangle (10.94,3.78);
  \fill[markink!15] (9.14,0.68) rectangle (9.78,3.78);
  \fill[markink!15] (7.98,1.90) rectangle (10.94,2.56);
  \draw[markink,densely dashed,line width=0.9pt] (9.46,0.68) -- (9.46,3.78);
  \draw[markink,densely dashed,line width=0.9pt] (7.98,2.23) -- (10.94,2.23);
  \draw[seamink!75,line width=0.65pt] (7.98,0.68) rectangle (10.94,3.78);

  \draw[markink,<->,line width=0.6pt] (9.14,3.15) -- (9.78,3.15);
  \node[above=1pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=markink,
        fill=white,fill opacity=0.84,text opacity=1,inner sep=0.8pt] at (9.46,3.18) {\(2(r{+}4)\)};

  \node[font=\fontsize{6.3pt}{7.3pt}\selectfont,text=seamink,align=center] at (8.56,1.28)
    {Interior:\\[-1pt]exact\\[-1pt]energy};
  \node[font=\fontsize{6.4pt}{7.4pt}\selectfont,text=seamink] at (9.46,0.40) {Torus \(\Lambda_L\) (\(L\times L\))};

  \node[anchor=north west,fill=white,draw=seamink!40,line width=0.5pt,rounded corners=2pt,
        inner sep=3.5pt,font=\fontsize{6.3pt}{7.8pt}\selectfont,align=left,text width=3.86cm]
        at (11.16,3.92)
    {\textbf{1. Measure} \(\operatorname{marks}_{b,r}(s)\) on \(\operatorname{Band}_b(1)\).\\[2.5pt]
     \textbf{2. Copy} each branch \(\psi_p\) via \(\Phi_{b,p}\): exact \(N\) per copy \& branch norm.\\[2.5pt]
     \textbf{3. Average} over \(L^2\) shifts \(b\):\\
     band factor \(O(rL)\),\\
     test area \(O(r^2 K\ev{F}{\psi})\).\\[3.5pt]
     \(\Rightarrow \frac{\text{seam cost}}{L^2}
      \le C(\Delta)\frac{\ell^3}{L}\ev{K_s}{\psi}\)};
\end{scope}
\draw[subgray!70,line width=0.65pt] (7.75,0.15) rectangle (15.45,4.15);
\end{tikzpicture}
\caption{Diagonal-measurement site-permutation folding (Section~\ref{subsec:folding}). \textbf{(a)}~On any seam-crossing triangle in a regular configuration of colour \(a\), the unique colour-\(a\) corner \(x\) is marked (\(x\in p\)) while the other two corners are unmarked. Rule~\eqref{eq:arrange} assigns both edges incident to \(x\) (\(e_{\mathrm{in}}\) via its tip \(x\), and \(e_{\mathrm{out}}\) via its tail \(x\)) to the \emph{same} copy \(\delta'\), preserving the interference term between the two incident edges, while the opposite edge \(e_{\mathrm{opp}}\) is empty on regular states. \textbf{(b)}~Averaging the shifted seam \(b\in\Lambda_L\) at logarithmic radius \(r=512\lceil\log_2 L\rceil+4\) converts the boundary toll into a purely multiplicative factor \(C(\Delta)\ell^3/L\) times \(\ev{K_s}{\psi}\), valid down to a single added particle \(k=q+1\).}
\label{fig:folding}
\end{figure}

Fix a large torus \(L = L_n > 10M\), set \(\ell = \lceil\log_2 L\rceil\) and observation radius \(r = 512\ell + 4\), and let \(\operatorname{Band}_b(t) = \{x\in\Lambda_L : \exists y\in\operatorname{Seam}_b,\;\rho(x,y)\le t\}\). For every configuration \(s\subseteq\cS_L\), define the diagonal seam-marking outcome
\begin{equation}\label{eq:marks}
  \operatorname{marks}_{b,r}(s) = \bigl\{x\in\Lambda_L : x\in\operatorname{Band}_b(1) \text{ and } \operatorname{Good}_{\operatorname{col}(x)}(x,r;s)\bigr\}.
\end{equation}
Thus a face near the seam is marked if and only if its radius-\(r\) neighborhood passes the crystal test for its \emph{own} colour. Partition any vector \(\psi\in\cH_L\) with \(N\psi = k\psi\) (\(k>q\)) into its orthogonal measurement branches \(\psi_p = \mathbf 1_{\{\operatorname{marks}_{b,r}=p\}}\psi\) (\(p\subseteq\Lambda_L\)). Because the measurement is diagonal in the occupation basis, \(\sum_p \norm{\psi_p}^2 = \norm{\psi}^2\), \(\sum_p \ev{N}{\psi_p} = \ev{N}{\psi}\), and \(\sum_p \ev{W}{\psi_p} = \ev{W}{\psi}\).

Write \(\operatorname{Confused}(y,r)\) for the event that two distinct colours both pass on \(B_r(y)\), and say a face \(x\in\Lambda_L\) is \emph{troubled} if either no colour passes on \(B_{2r+4}(x)\) or some face within radius \(r+4\) is confused:
\begin{equation}\label{eq:trouble}
  \operatorname{Trouble}(x,r) = \operatorname{Bad}(x,2r+4) \;\lor\; \exists y\in B_{r+4}(x),\;\operatorname{Confused}(y,r).
\end{equation}
Outside \(\operatorname{Trouble}(x,r)\), there is a \emph{unique} regular colour \(a\) passing on \(B_{2r+4}(x)\) such that at every face \(y\in B_{r+4}(x)\), \(a\) is the \emph{only} colour passing on \(B_r(y)\); in particular, \(\operatorname{marks}_{b,r}(s)\) marks \(y\in B_{r+4}(x)\) if and only if \(y\in\operatorname{Band}_b(1)\) and \(\operatorname{col}(y)=a\). Two crucial properties hold for every triangle \(v\in\cV_L\):
\begin{enumerate}
  \item \emph{Measurement coherence:} If \(v_1\notin\operatorname{Band}_b(r+4)\), then single-edge particle moves on \(v\) lie strictly outside radius \(r+1\) of every seam face, so \(\operatorname{marks}_{b,r}\) is invariant under \(A_v\) and \(\sum_p \ev{K_{s,v}}{\psi_p} = \ev{K_{s,v}}{\psi}\) \emph{exactly}. If \(v_1\in\operatorname{Band}_b(r+4)\), write \(u = \mathbf 1_{\operatorname{Trouble}(v_1,r)}\psi\) and \(\psi_{\mathrm{reg}} = \psi - u\). On \(\psi_{\mathrm{reg}}\), a remote subwindow centered at axial distance \(r+4\) from \(v_1\) is untouched by \(v\) and uniquely fixes the passing colour \(a\) across all three edges of \(v\), so \(\operatorname{marks}_{b,r}\) is coherent on \(\psi_{\mathrm{reg}}\) (\(\sum_p\norm{A_v(\psi_{\mathrm{reg}})_p}^2 = \norm{A_v\psi_{\mathrm{reg}}}^2\)). Separating \(\psi_p = (\psi_{\mathrm{reg}})_p + u_p\) and using \(\norm{A_v}\le 3\) yields the exact decoherence bound
  \begin{equation}\label{eq:branch-decoh}
    \sum_p \norm{A_v\psi_p}^2 \le 2\norm{A_v(\psi-u)}^2 + 18\norm{u}^2 \le 4\norm{A_v\psi}^2 + 54\,w_\psi\bigl(\operatorname{Trouble}(v_1,r)\bigr).
  \end{equation}
  \item \emph{Seam-crossing triangle energy:} Now lift each branch \(\psi_p\) separately onto a periodic cover \(L_m = (j+1)L_n\) via the site permutation \(\Phi_{b,p}\) of~\eqref{eq:arrange}, producing vectors \(u_p\in\cH_{L_m}\) (never assuming factorization of \(\psi\) across the cut). If \(v=\pi(V)\) is interior, all three edges stay in one copy and \(\ev{K_{s,V}}{u_p} = \ev{K_{s,v}}{\psi_p}\). If \(v\) crosses \(\operatorname{Seam}_b\), write \(\tau_p = w_{\psi_p}(\operatorname{Trouble}(v_1,r))\) and distinguish two cases:
  \begin{itemize}
    \item If \(\psi_p\) has no regular configuration of nonzero amplitude, then \(\norm{A_V u_p}^2 \le 9\norm{u_p}^2 = 9\tau_p\).
    \item Otherwise, some regular configuration in \(\psi_p\) fixes the unique marked corner of \(v\) via \(p\); every regular configuration in \(\psi_p\) shares that marked corner and leaves the opposite edge \(e_{\mathrm{opp}}\) empty, so \(\norm{b_{e_{\mathrm{opp}}}\psi_p}^2 \le \tau_p\). By~\eqref{eq:arrange} (Figure~\ref{fig:folding}(a)), the two edges of \(v\) incident to the marked corner stay in one copy. Applying \(\norm{a+b}^2 \le 2(\norm{a}^2+\norm{b}^2)\) twice (before and after copying the pair) yields \(\norm{A_V u_p}^2 \le 4\norm{A_v\psi_p}^2 + 6\norm{b_{e_{\mathrm{opp}}}\psi_p}^2 \le 4\norm{A_v\psi_p}^2 + 6\tau_p\).
  \end{itemize}
  Hence every branch \(p\) satisfies
  \[
    \norm{A_V u_p}^2 \le 4\norm{A_v\psi_p}^2 + 9\,w_{\psi_p}\bigl(\operatorname{Trouble}(v_1,r)\bigr).
  \]
\end{enumerate}

Inside \(\operatorname{Band}_b(r+4)\) we use \(0 \le K_{s,V} \le (1+\abs{\Delta})F_V\) (valid for all \(\Delta > -1/2\), including negative \(\Delta\)), while outside the band \(\ev{K_{s,V}}{u_p} = \ev{K_{s,v}}{\psi_p}\) holds identically. Combining the last display with~\eqref{eq:branch-decoh} (giving coefficients \(4\cdot 4 = 16\) and \(4\cdot 54 + 9 = 225\)), summing over all branches \(p\) and vertices \(V\in\cV_{L_m}\), and applying the variational principle on \(\cH_{L_m}\) at \(\mu = w(\Delta)\) as \(j\to\infty\) (where \(d_m(\Delta,w(\Delta))\to 0\)) yields, for every cut shift \(b\in\Lambda_L\),
\begin{equation}\label{eq:var-cut}
  w(\Delta)(k - q)\norm{\psi}^2 \le \ev{K_s}{\psi} + \operatorname{toll}_b(\psi),
\end{equation}
where \(\operatorname{toll}_b(\psi) = \sum_{v\in\cV_L} \mathbf 1_{v_1\in\operatorname{Band}_b(r+4)}\,(1+\abs{\Delta})\bigl(16\norm{A_v\psi}^2 + 225\,w_\psi(\operatorname{Trouble}(v_1,r))\bigr)\).

Now sum~\eqref{eq:var-cut} over all \(L^2\) cut shifts \(b\in\Lambda_L\) (Figure~\ref{fig:folding}(b)):
\begin{itemize}
  \item Each face \(v_1\) lies in \(\operatorname{Band}_b(r+4)\) for at most \(2(2(r+4)+1)L\) shifts \(b\in\Lambda_L\).
  \item Because \(k - q \ge 1\),~\eqref{eq:A1} implies both \(\norm{\psi}^2 \le K\ev{F}{\psi}\) and \(\eta D(\psi) \le K\ev{F}{\psi}\), and~\eqref{eq:jumps-bound} controls \(J(\psi)\). Iterating \(32\ell\) separated probes inside radius \(r = 512\ell+4\) (where \(\alpha^{32\ell}\le 2^{-2\ell}\le L^{-2}\)) suppresses \(\operatorname{Confused}(y,r)\) against \(L^{-2}\norm{\psi}^2\) and \(\ev{F}{\psi}\), yielding
  \[
    D(\psi) + J(\psi) + \sum_{x\in\Lambda_L} w_\psi\bigl(\operatorname{Confused}(x,r)\bigr)
    \le 2^{80} K\ev{F}{\psi}.
  \]
  Covering \(\operatorname{Bad}(x,2r+4)\) by defects and jumps in \(B_{2r+4}(x)\) and summing \(\operatorname{Confused}(y,r)\) over \(y\in B_{r+4}(x)\) then yields \(\sum_{x\in\Lambda_L} w_\psi(\operatorname{Trouble}(x,r)) \le (4r+9)^2\cdot 2^{90} K\ev{F}{\psi}\).
\end{itemize}
Combining the linear strip factor \(O(rL)\) with the area factor \(O(r^2)\) and \(r = 512\ell + 4\), and using \(\ev{F}{\psi} \le g(\Delta)^{-1}\ev{K_s}{\psi}\) from~\eqref{eq:coercivity}, we obtain
\[
  \sum_{b\in\Lambda_L}\operatorname{toll}_b(\psi)
  \le L^2 \cdot \frac{K^4(1+\abs{\Delta})}{g(\Delta)}\,\frac{\ell^3}{L}\,\ev{K_s}{\psi}.
\]
Dividing the summed inequality~\eqref{eq:var-cut} by \(L^2\) yields the multiplicative finite-size addition bound (\code{Kagome.Fold.width_finite}):
\begin{equation}\label{eq:width-finite}
  w(\Delta)(k - q)\norm{\psi}^2
  \le \bigl(1 + C(\Delta)\,u_L\bigr)\ev{K_s}{\psi},
  \qquad C(\Delta) = \frac{K^4(1+\abs{\Delta})}{g(\Delta)},\quad u_L = \frac{\lceil\log_2 L\rceil^3}{L}.
\end{equation}

\subsection{Proofs of Theorems~\ref{thm:width}--\ref{thm:susc}}\label{subsec:interior-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:width}]
For every fixed \(n\in\Nat\) and \(\Delta > -1/2\), consider the finite minimum slope over higher particle-number sectors,
\begin{equation}\label{eq:wn-char}
  \widetilde w_n(\Delta) = \min_{q < k \le V_n}\;\frac{\min\spec\bigl(K_s|_{N=k}\bigr)}{k - q}.
\end{equation}
Since the minimum is over finitely many finite-dimensional sectors, \(\widetilde w_n(\Delta)\) is attained by some integer \(k > q\) and a nonzero simultaneous eigenvector \(\psi\) with \(N\psi = k\psi\) and \(K_s\psi = \widetilde w_n(\Delta)(k-q)\psi\). By~\eqref{eq:add-cost-basic}, \(\widetilde w_n(\Delta) \ge g(\Delta)/K > 0\), and by the two-particle trial state~\eqref{eq:two-particle}, \(\widetilde w_n(\Delta)\le 2-\sqrt{2}\). From~\eqref{eq:sat-identity} and Theorem~\ref{thm:sat}(3) (for \(k\le q\)), \(E_{L_n}(\Delta,\hs-\mu) = \Eline\) holds for \(\mu\ge 0\) if and only if \(\ev{K_s}{\varphi} \ge \mu(k-q)\norm{\varphi}^2\) for every \(k>q\) and every \(\varphi\in\cH_{L_n}\) with \(N\varphi = k\varphi\), i.e., if and only if \(\mu \le \widetilde w_n(\Delta)\). Hence \(w_n(\Delta) = \widetilde w_n(\Delta)\) identically. At \(\mu = w_n(\Delta)\), the attaining vector \(\psi\) (\(N\psi=k\psi\), \(k>q\)) is orthogonal to \(\cC_{L_n}\) and satisfies \(H_{L_n}(\Delta,\hs-w_n)\psi = \Eline\psi\), proving \(\gamma_{L_n}(\Delta,\hs-w_n) = 0\) and part~(3).

For the lower bound in part~(2): when \(L_n > 10M\),~\eqref{eq:width-finite} directly gives \(w_n(\Delta) \ge w(\Delta)/(1 + C(\Delta)u_{L_n})\). When \(L_n \le 10M\), we have \(u_{L_n} \ge 1/(10M)\), so \(1 + C(\Delta)u_{L_n} \ge K^4/(10M g(\Delta)) \ge K/g(\Delta) \ge w(\Delta) K/g(\Delta)\), whence \(w(\Delta)/(1+C(\Delta)u_{L_n}) \le g(\Delta)/K \le w_n(\Delta)\) holds automatically for \emph{every} \(n\in\Nat\).

Finally, since \(u_{L_n} = \lceil\log_2 L_n\rceil^3 / L_n \to 0\), we get \(\liminf_{n\to\infty} w_n(\Delta) \ge w(\Delta)\). Conversely, for any \(\mu > w(\Delta)\), we have \(\mu\notin\mathcal A(\Delta) = [0,w(\Delta)]\), so \(\lim_{n\to\infty} d_n(\Delta,\mu) < 0\); hence for all sufficiently large \(n\), \(E_{L_n}(\Delta,\hs-\mu) < \Eline\) and therefore \(w_n(\Delta) < \mu\). Thus \(\limsup_{n\to\infty} w_n(\Delta)\le w(\Delta)\), proving \(w_n(\Delta)\to w(\Delta)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:full-interior}]
Fix \(\Delta > -1/2\). For part~(1), let \(0 < \mu = \hs(\Delta)-h < w_n(\Delta)\). Decomposing \(\cC_{L_n}^\perp\) into the three orthogonal subspaces \(N<q\), \(N=q\) (within \(\cC_{L_n}^\perp\)), and \(N>q\), the sector excitation lower bounds are \(\mu\) (Theorem~\ref{thm:sat}(3)), \(\gn(\Delta)\) (equation~\eqref{eq:neutral-lb}), and \(w_n(\Delta)-\mu\) (equation~\eqref{eq:sector-add}), respectively. All three are strictly positive, yielding \(\operatorname{Gapped}(n,\Delta,h,\min(\mu,w_n(\Delta)-\mu,\gn(\Delta)))\).

For part~(2), fix \(h\) with \(0 < \mu = \hs(\Delta)-h < w(\Delta)\). Since \(w_n(\Delta)\to w(\Delta)\) by Theorem~\ref{thm:width}(1), eventually \(w_n(\Delta) > \mu\), so part~(1) gives \(\operatorname{ExactGround}(n,\Delta,h)\) eventually and
\[
  \liminf_{n\to\infty}\gamma_{L_n}(\Delta,h)
  \ge \lim_{n\to\infty}\min\bigl(\mu,\;w_n(\Delta)-\mu,\;\gn(\Delta)\bigr)
  = \gamma_{\mathrm{int}}(\Delta,h) > 0.
\]
For part~(3), given any compact subinterval \([a,b]\subset(0,w(\Delta))\), pick \(d\in(b,w(\Delta))\) and set \(c = \min(a,\,d-b,\,\gn(\Delta)) > 0\). Since \(w_n(\Delta)\to w(\Delta) > d\), we have \(w_n(\Delta) > d\) for all sufficiently large \(n\); for every such \(n\) and every \(h\) with \(a\le\mu\le b\), part~(1) yields \(\operatorname{Gapped}(n,\Delta,h,c)\) uniformly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:susc}]
Convergence of \(E_{L_n}(\Delta,h)/V_n \to e(\Delta,h)\) at every fixed \((\Delta,h)\) was proved in Section~\ref{subsec:covers}.
\begin{enumerate}
  \item For \(h \ge \hs(\Delta)\), Theorem~\ref{thm:sat}(1) gives \(E_{L_n}(\Delta,h)/V_n = (\Delta-h)/2\) for every \(n\), hence \(e(\Delta,h) = (\Delta-h)/2\).
  \item For \(0 \le \hs(\Delta)-h \le w(\Delta)\), \(\mu = \hs(\Delta)-h\in\mathcal A(\Delta)\) by Theorem~\ref{thm:width}(1), so \(d_n(\Delta,\mu) = E_{L_n}(\Delta,h)/V_n - [(\Delta-h)/2 - \mu/9] \to 0\), giving \(e(\Delta,h) = (\Delta-h)/2 - (\hs(\Delta)-h)/9\).
  \item For \(\hs(\Delta)-h > w(\Delta)\), \(\mu\notin\mathcal A(\Delta)\) while \(d_n(\Delta,\mu)\le 0\) for all \(n\) (by testing \(\Omega_0\)), so the limit \(e(\Delta,h) - [(\Delta-h)/2 - \mu/9]\) is strictly negative.
\end{enumerate}
Now fix \(h\) in the open interior \(0 < \hs(\Delta)-h < w(\Delta)\). On an open neighborhood of \(h\), \(e(\Delta,x)\) equals the affine function \((\Delta-x)/2 - (\hs(\Delta)-x)/9 = \tfrac{\Delta}{2} - \tfrac{\hs(\Delta)}{9} - \tfrac{7}{18}x\). Differentiating directly in \(x\) (after the thermodynamic limit) gives \(\partial_h e(\Delta,h) = -7/18\), hence \(m(\Delta,x) = -2\partial_x e(\Delta,x) = 7/9\) on that neighborhood, and differentiating once more gives \(\partial_h m(\Delta,h) = 0\). Finally, by Theorem~\ref{thm:full-interior}(2), for all sufficiently large \(n\) every unit ground eigenvector \(\psi_n\in\operatorname{Eig}(H_{L_n}(\Delta,h),E_{L_n}(\Delta,h))\) belongs to \(\cC_{L_n}\), where \(M_{L_n}\psi_n = \tfrac{7}{9}\psi_n\), so \(\ev{M_{L_n}}{\psi_n} = 7/9\) eventually and hence converges to \(7/9\).
\end{proof}

\section{Local Observables and Phase Decomposition}\label{sec:local}

On a finite torus with \(0 < \hs(\Delta)-h < w_n(\Delta)\), the three crystal states \(\Omega_0,\Omega_1,\Omega_2\) span a three-dimensional ground space \(\cC_L\), so a local operator \(A\) acting on a pure crystal \(\Omega_a\) can in principle have nonzero overlap with the other two crystals \(\Omega_b\) (\(b\neq a\)). In this section we prove Theorem~\ref{thm:local}: for any operator \(A\) supported on at most \(\lfloor q/2\rfloor\) sites (more generally, commuting with \(b_e = S_e^+\) outside a set \(T\) of size \(\abs{T}\le\lfloor q/2\rfloor\)), the squared normalized cross-colour overlap is exponentially suppressed by \(2^{-\lfloor q/2\rfloor}\), yielding both a uniform pure-phase commutator gap and, up to an exponentially small error uniform over local contractions, a common classical three-phase mixture for each coherent crystal superposition.

\subsection{Untouched-ring exponential suppression}\label{subsec:untouched}

Fix \(n\in\Nat\), a colour \(a\in\Z/3\Z\), and a subset \(T\subseteq\cS_L\) with \(\abs{T}\le \lfloor q/2\rfloor\). Say a configuration \(s\subseteq\cS_L\) is \emph{\((a,T)\)-allowed} if every \(e\in s\setminus T\) touches colour \(a\). Note that if \(A\) commutes with \(b_e\) for all \(e\notin T\), then for every \(e\notin T\) not touching \(a\), we have \(b_e(A\Omega_a) = A(b_e\Omega_a) = 0\), so the vector \(A\Omega_a\) (and likewise its centered part \(u = A\Omega_a - \ip{\Omega_a}{A\Omega_a}\Omega_a\)) is supported exclusively on \((a,T)\)-allowed configurations.

\begin{lemma}[Cross-colour overlap on \((a,T)\)-allowed vectors]\label{lem:untouched}
Let \(\abs{T}\le \lfloor q/2\rfloor\), let \(a\neq b\in\Z/3\Z\), and let \(u\in\cH_L\) be supported on \((a,T)\)-allowed configurations. Then
\begin{equation}\label{eq:cross-mass}
  \abs{\ip{\Omega_b}{u}}^2 \le \mu_n\norm{u}^2, \qquad \mu_n \coloneqq 2^{-\lfloor q/2\rfloor}.
\end{equation}
\end{lemma}

\begin{proof}
By Cauchy--Schwarz, \(\abs{\ip{\Omega_b}{u}}^2 \le w_{\Omega_b}(\mathcal E_{a,T})\norm{u}^2\), where \(\mathcal E_{a,T}\) is the set of \((a,T)\)-allowed configurations. A configuration \(s\) with \(\Omega_b(s)\neq 0\) chooses independently one of the \(6\) edges of \(\partial x\) for each colour-\(b\) hexagon \(x\in\cP_b\). Because the stars \(\partial x\) (\(x\in\cP_b\)) are pairwise disjoint and \(\abs{\cP_b}=q\) while \(\abs{T}\le\lfloor q/2\rfloor\), at least \(q - \abs{T} \ge \lfloor q/2\rfloor\) colour-\(b\) hexagons \(x\in\cP_b\) are completely disjoint from \(T\) (\(\partial x\cap T = \emptyset\)). On every such untouched hexagon \(x\), exactly \(3\) of its \(6\) edges touch colour \(a\) and the other \(3\) do not touch colour \(a\) (connecting \(b\) to the third colour). Thus being \((a,T)\)-allowed restricts each untouched colour-\(b\) hexagon to at most \(3\) out of \(6\) equally weighted choices, multiplying the probability in \(\Omega_b\) by \(1/2\). Independence across the \(q\) hexagons gives \(w_{\Omega_b}(\mathcal E_{a,T}) \le (1/2)^{\lfloor q/2\rfloor} = \mu_n\).
\end{proof}

\begin{lemma}[Centered projection onto \(\cC_L^\perp\)]\label{lem:off-mass}
Under the hypotheses of Lemma~\ref{lem:untouched}, if in addition \(\ip{\Omega_a}{u} = 0\), then
\begin{equation}\label{eq:off-mass}
  \bigl(1 - 30\mu_n\bigr)\norm{u}^2 \le \norm{P_{\cC_L^\perp} u}^2.
\end{equation}
\end{lemma}

\begin{proof}
Using the orthonormal basis \(\{B_c\}_{c\in\Z/3\Z}\) of \(\cC_L\) from Theorem~\ref{thm:crystal}(3), we have \(\norm{P_{\cC_L} u}^2 = \sum_{c\in\Z/3\Z}\abs{\ip{B_c}{u}}^2\). For each \(c\in\Z/3\Z\), split \(\ip{B_c}{u} = \ip{\Omega_c}{u} + \ip{B_c - \Omega_c}{u}\):
\begin{itemize}
  \item For the first term, \(\abs{\ip{\Omega_c}{u}}^2 = 0\) if \(c=a\) (by hypothesis) and \(\abs{\ip{\Omega_c}{u}}^2 \le \mu_n\norm{u}^2\) if \(c\neq a\) (by Lemma~\ref{lem:untouched}).
  \item For the second term, Theorem~\ref{thm:crystal}(3) gives \(\norm{B_c - \Omega_c}^2 \le 4\cdot 2^{-2q} \le 4\mu_n\), so \(\abs{\ip{B_c - \Omega_c}{u}}^2 \le 4\mu_n\norm{u}^2\).
\end{itemize}
Applying \((x+y)^2 \le 2x^2 + 2y^2\) (in fact \((\sqrt{\mu_n} + 2\sqrt{\mu_n})^2 = 9\mu_n \le 10\mu_n\)) gives \(\abs{\ip{B_c}{u}}^2 \le 10\mu_n\norm{u}^2\) for each \(c\in\Z/3\Z\). Summing over all \(3\) colours yields \(\norm{P_{\cC_L} u}^2 \le 30\mu_n\norm{u}^2\), and subtracting from \(\norm{u}^2 = \norm{P_{\cC_L} u}^2 + \norm{P_{\cC_L^\perp} u}^2\) gives~\eqref{eq:off-mass}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:local}}\label{subsec:local-proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
(1) Fix \(\Delta > -1/2\), \(h\) with \(0 < \mu = \hs(\Delta)-h < w(\Delta)\), and \(c < \gamma_{\mathrm{int}}(\Delta,h)\). Write \(c_n = \min(\mu, w_n(\Delta)-\mu, \gn(\Delta))\). By Theorem~\ref{thm:width}(1), \(c_n \to \gamma_{\mathrm{int}}(\Delta,h) > c\), while \(1 - 30\mu_n \to 1\). Hence for all sufficiently large \(n\), we have \(w_n(\Delta) > \mu\) (so \(c_n > 0\) and \(\gamma_{L_n}(\Delta,h)\ge c_n\) by Theorem~\ref{thm:full-interior}(1)) and \(c \le c_n(1 - 30\mu_n)\).

For any such \(n\), any colour \(a\in\Z/3\Z\), any \(T\subseteq\cS_{L_n}\) with \(\abs{T}\le\lfloor q_n/2\rfloor\), and any operator \(A\) commuting with \(b_e\) for all \(e\notin T\), set \(u = A\Omega_a - \ip{\Omega_a}{A\Omega_a}\Omega_a\). Then \(\ip{\Omega_a}{u}=0\), \(\norm{u}^2 = \norm{A\Omega_a}^2 - \abs{\ip{\Omega_a}{A\Omega_a}}^2\), and \(u\) is supported on \((a,T)\)-allowed configurations. Writing \(\widetilde H = H_{L_n}(\Delta,h) - \Eline\Id\), since \(\widetilde H\) annihilates \(\cC_{L_n}\) (and in particular \(\Omega_a\) and \(P_{\cC_{L_n}}u\)), we have the exact algebraic identities
\[
  \re\ip{A\Omega_a}{[H_{L_n},A]\Omega_a}
  = \ev{\widetilde H}{A\Omega_a}
  = \ev{\widetilde H}{u}
  = \ev{\widetilde H}{P_{\cC_{L_n}^\perp} u}.
\]
Applying the full gap bound \(\ev{\widetilde H}{P_{\cC_{L_n}^\perp}u} \ge c_n\norm{P_{\cC_{L_n}^\perp}u}^2\) and Lemma~\ref{lem:off-mass} gives
\[
  \re\ip{A\Omega_a}{[H_{L_n},A]\Omega_a}
  \ge c_n(1 - 30\mu_n)\norm{u}^2
  \ge c\bigl(\norm{A\Omega_a}^2 - \abs{\ip{\Omega_a}{A\Omega_a}}^2\bigr).
\]

(2) Let \(\psi\in\cC_{L_n}\) be any unit vector, and expand \(\psi = \sum_{a\in\Z/3\Z} c_a B_a\) in the orthonormal basis \(\{B_a\}\) of Theorem~\ref{thm:crystal}(3). Define the probability weights \(p_a = \abs{c_a}^2 = \abs{\ip{B_a}{\psi}}^2\) (clearly \(p_a\ge 0\), \(\sum_a p_a = \norm{\psi}^2 = 1\), depending only on \(\psi\)). For any \(T\) with \(\abs{T}\le\lfloor q_n/2\rfloor\) and any contraction \(A\) commuting with \(b_e\) outside \(T\), expand
\[
  \ip{\psi}{A\psi} - \sum_{a} p_a\ip{\Omega_a}{A\Omega_a}
  = \sum_{a} p_a\bigl(\ip{B_a}{A B_a} - \ip{\Omega_a}{A\Omega_a}\bigr)
  + \sum_{a\neq b}\overline{c_a} c_b \ip{B_a}{A B_b}.
\]
For every diagonal term \(a=b\), Theorem~\ref{thm:crystal}(3) gives \(\abs{\ip{B_a}{A B_a} - \ip{\Omega_a}{A\Omega_a}} \le 4\cdot 2^{-q_n}\). For every off-diagonal term \(a\neq b\), writing \(\ip{B_a}{A B_b} = (\ip{B_a}{A B_b} - \ip{\Omega_a}{A\Omega_b}) + \ip{\Omega_a}{A\Omega_b}\), the basis-change difference is again at most \(4\cdot 2^{-q_n}\) (by the same triangle-inequality argument using \(\norm{B_c-\Omega_c}\le 2\cdot 2^{-q_n}\)), while \(A\Omega_b\) is \((b,T)\)-allowed with \(\norm{A\Omega_b}\le 1\), so Lemma~\ref{lem:untouched} yields \(\abs{\ip{\Omega_a}{A\Omega_b}} \le \sqrt{\mu_n}\). Putting \(e_n = 4\cdot 2^{-q_n} + \sqrt{\mu_n}\) and noting \(\abs{\overline{c_a}c_b}\le 1\) across all \(9\) pairs \((a,b)\) yields
\[
  \Bigl\lvert\ip{\psi}{A\psi} - \sum_{a\in\Z/3\Z} p_a\ip{\Omega_a}{A\Omega_a}\Bigr\rvert
  \le 9\bigl(4\cdot 2^{-q_n} + 2^{-\lfloor q_n/2\rfloor/2}\bigr) \longrightarrow 0. \qedhere
\]
\end{proof}

\section{Discussion and Open Problems}\label{sec:discussion}

\paragraph{The crystal and the field interval.}
The fixed-sector construction~\cite{schulenburg2002,schnack2001,changlani2019} gives the minimum cost of removing \(r\) magnons from the crystal, exactly \(r\mu\) for \(1\le r\le q\). Every sector \(N=q+r\) with \(r>0\) competes to set the lower field edge. Our estimate bounds the cost per added magnon uniformly in \(r\). A separate bound controls the gap within \(N=q\) above the three crystals. Together with \(w_n(\Delta)\to w(\Delta)\), these estimates give a positive full gap at each fixed interior field for all sufficiently large compatible volumes.

\paragraph{Numerical evidence.}
For the undistorted Heisenberg model with exchange \(J\), Richter, Derzhko, and Schulenburg~\cite{richter2004sp} extrapolated a \(7/9\) plateau width of \(0.07J\) from finite clusters. Capponi et al.~\cite[Fig.~3]{capponi2013} estimated a width of order \(0.1J\) using clusters that accommodate the crystal. Schnack et al.~\cite[Fig.~2]{schnack2020} found a width of about \(4\%\) of the saturation field \(3J\). These estimates concern the field interval. They do not measure the neutral gap \(z_n\).

The crystal pattern also appears in density-matrix renormalization group calculations~\cite{nishimoto2013}, tensor-network calculations~\cite{picot2016}, and a variational study with neural quantum states~\cite[Sec.~III.B.1]{raikos2026}. For the XXZ model, Kshetrimayum et al.~\cite[Fig.~2]{kshetrimayum2016} observed the \(7/9\) plateau with a nine-site tensor unit cell, including at the XY point \(\Delta=0\).

\paragraph{Explicit scope limits and open problems.}
Our theorems leave several concrete mathematical and physical questions open:
\begin{enumerate}
  \item \emph{Sharp bounds on the width and neutral gap.} The explicit lower bounds \(g(\Delta)/K\) and \(\gn(\Delta)\) leave room for much stronger estimates. One route to improving the upper bound \(w(\Delta)\le 2-\sqrt{2}\) is to allow an added particle to occupy sites between hexagons. At \(\Delta=0\), the corresponding hard-core boson problem above density \(1/9\) has been studied using cluster diagonalization and variational states~\cite{pudleiner2015,drescher2017}.
  \item \emph{Plateau endpoints and phase transitions.} We do not establish a uniform positive gap as \(\mu\downarrow 0\) or \(\mu\uparrow w(\Delta)\). At the lower field edge, it remains to determine whether the \(N=q_n+1\) minimum of \(K_s\) tends to \(w(\Delta)\) and whether the magnetization changes continuously. Huber and Altman~\cite{huber2010} predicted a supersolid above density \(1/9\) for weakly interacting kagome bosons. For the Heisenberg model, the perturbative analysis of Plat, Momoi, and Hotta~\cite[Sec.~IV.C]{plat2018} left the instability below \(7/9\) unresolved. Their supersolid prediction concerns the \(5/9\) plateau.
  \item \emph{Incompatible torus sizes and infinite-volume classification.} The condition \(3\mid L\) ensures that the \(\sqrt{3}\times\sqrt{3}\) crystals fit on the torus. The winding estimate in Section~\ref{sec:kernel} also uses \(L\ge9\). Uniform gap behavior on incompatible tori \(3\nmid L\), complete classification of infinite-volume GNS ground states (including domain-wall states), and momentum-resolved essential-spectrum inclusions in the infinite-volume neutral sector lie outside the scope of Theorems~\ref{thm:model}--\ref{thm:local}.
  \item \emph{Lower kagome plateaus (\(m = 5/9, 1/3, 1/9\)) and zero field.} For numerical studies of the lower plateaus see~\cite{capponi2013,nishimoto2013,raikos2026}. Below \(m=7/9\), one has \(N>q\), where the saturation kernel \(\ker F\) is trivial (Theorem~\ref{thm:torus-kernel}), so the algebraic decomposition~\eqref{eq:sat-identity} no longer characterizes the ground states directly. Proving rigorous spectral gaps at the lower magnetization plateaus \(m=5/9\) and \(m=1/3\) (especially at the isotropic Heisenberg point \(\Delta=1\)), as well as settling the zero-field ground-state phase of the spin-\(1/2\) kagome Heisenberg antiferromagnet, remain major open problems in quantum many-body physics.
\end{enumerate}

\appendix
\section{Formal Verification}\label{app:verification}

All ten theorems of Section~\ref{sec:model} have been formally proved from scratch in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (toolchain \code{leanprover/lean4:v4.36.0}, commit \code{611c117bfaf7b7ae}; Mathlib commit \code{fc4f59e577feb1a4}) in the accompanying standalone Lake formalization repository, publicly available at \url{https://github.com/takkyu2/kagome-plateau-lean} and permanently archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25543212}. No theorem from external literature is assumed as an axiom, and no numerical certificates or \code{native_decide} evaluations are used.

\subsection{Architecture and declaration concordance}

The standalone specification module \code{Challenge.lean} (294 physical lines, 17,906 bytes) imports only \code{Mathlib} and states ten closed propositions in the \code{Kagome} namespace with ten intentional specification slots at the end of the file. The solution module \code{Solution.lean} imports no part of \code{Challenge.lean}; it builds the proof across fifteen mathematical modules under \code{Kagome/}. Across the project there are 19 regular Lean files, all carrying \code{module} headers, totaling 14,430 physical lines (the longest is \code{Kagome/Cycles.lean} at 1,510 lines), and the full standalone release excluding \code{.git} and \code{.lake} comprises 35 files totaling 712,830 bytes. Table~\ref{tab:concordance} maps each theorem in Section~\ref{sec:model} to its exact Lean specification, proof declaration, and primary implementation modules.

\begin{table}[htbp]
\centering\footnotesize
\caption{One-to-one concordance between Section~\ref{sec:model} and the standalone Lean~4.36.0 formalization (\code{Challenge.lean} and \code{Solution.lean}).}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript & \code{Challenge.lean} & \code{Solution.lean} & Primary modules\\
\midrule
Theorem~\ref{thm:model} & \code{ModelFaithfulness} & \code{model_faithfulness} & \code{Magnons}, \code{FiniteSpectra}, \code{FieldGap}\\
Theorem~\ref{thm:crystal} & \code{CrystalStructure} & \code{crystal_structure} & \code{Magnons}, \code{LocalObservables}\\
Theorem~\ref{thm:sat} & \code{SaturationField} & \code{saturation_field} & \code{Magnons}\\
Theorem~\ref{thm:uniform} & \code{UniformPlateau} & \code{uniform_plateau} & \code{Cycles}, \code{Winding}, \code{Packing}, \code{ProjectionAngles}, \code{FieldGap}\\
Theorem~\ref{thm:heisenberg} & \code{HeisenbergPlateau} & \code{heisenberg_plateau} & \code{FieldGap}, \code{Thresholds}\\
Theorem~\ref{thm:neutral} & \code{NeutralSpectrum} & \code{neutral_spectrum} & \code{NeutralExcitations}\\
Theorem~\ref{thm:width} & \code{PlateauWidth} & \code{plateau_width} & \code{Thermodynamics}, \code{Thresholds}\\
Theorem~\ref{thm:full-interior} & \code{FullInterior} & \code{full_interior} & \code{Thresholds}\\
Theorem~\ref{thm:susc} & \code{ZeroSusceptibility} & \code{zero_susceptibility} & \code{Thermodynamics}, \code{Thresholds}\\
Theorem~\ref{thm:local} & \code{LocalPhases} & \code{local_phases} & \code{LocalObservables}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Local kernel replay and archival digests}

Documented in \code{docs/Verification.md} and \code{docs/verified.txt} of the published repository, the archived local verification (macOS 27.2.1 arm64, single-threaded Lean workers, \code{VERIFY_JOBS=2}) ran two checks in sequence:
\begin{enumerate}
  \item \emph{Dual-kernel comparator replay (\code{scripts/compare.sh}):} ran \code{lake comparator} with Lean's default kernel and \texttt{con-ron -\/-jobs=2 -\/-verified} (accepting all 39,183 exported transitive declarations). Both kernels accepted all ten targets in 459.16~s (exit~0, peak RSS 4.49~GiB).
  \item \emph{Clean build and axiom audit (\code{scripts/verify.sh}):} built \code{Challenge} and all 16 solution modules from an empty directory, checked definitional equality of all ten targets across separate Lake environments (\code{scripts/Interface.lean}), and audited all 2,690 solution declarations (2,138 theorems, 487 definitions), 89 non-slot challenge declarations, and 43 interface declarations. All depended exclusively on \code{[propext, Classical.choice, Quot.sound]} with zero \code{sorry} in any solution module (352.84~s, exit~0, peak RSS 3.14~GiB).
\end{enumerate}
The recorded SHA-256 digests of the 19 Lean source files, the 33 verification inputs, and the 35-file release checkout are, respectively,
\[
\begin{gathered}
  \text{\small\code{4cf7eb1a9932abc1baaff3b8b865eda5269541cb45a1766caef44c26bf199cb5}},\\
  \text{\small\code{2c0c72681af69ca21c28d35917adabd5e3d0bd0727e171aa531e4ea1ca4ac8da}},\\
  \text{\small\code{03f983c3bd11177813c55c151a3a0f69c7105c7f7993ab91ee5e51a4c5e75424}}.
\end{gathered}
\]

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The archived checks in the repository are local; external registry acceptance remains pending. As with any prose exposition accompanying a formalization, the English mathematical text in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}